\documentclass[12pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5>rsfs5<6.5-7.5>rsfs7<7.5->rsfs10}{}
\usepackage{booktabs,array,longtable}
\usepackage{tikz}
\usepackage{graphicx}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{imakeidx}%
\usepackage{environ}
\PassOptionsToPackage{hypertexnames=false}{hyperref}

\makeatletter

\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\usepackage{bm}
\usepackage{microtype}
\microtypesetup{stretch=15,shrink=15}

\usepackage{geometry}
\allowdisplaybreaks[2]

\usepackage{enumitem}
\setlist{topsep=4pt plus 2pt minus 1pt,itemsep=2pt plus 1pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.5em}
\setlist[enumerate]{leftmargin=2em}

\usepackage[newparttoc]{titlesec}
\usepackage{titletoc,fancyhdr}

\newcommand{\trilogy@spacedsc}[1]{{\scshape\textls[90]{\MakeLowercase{#1}}}}
\newcommand{\trilogy@headpar}{\rightskip=0pt plus 0.5\hsize\relax
  \parfillskip=0pt plus 0.5\hsize\relax\hyphenpenalty=10000\relax\exhyphenpenalty=10000\relax}

\titleformat{\part}[display]
  {\normalfont\centering}
  {\large\trilogy@spacedsc{\partname\ \thepart}}
  {22pt}
  {\fontsize{22}{28}\selectfont}
\assignpagestyle{\part}{empty}

\titleformat{\chapter}[display]
  {\normalfont\trilogy@headpar}
  {\trilogy@spacedsc{\chaptertitlename\ \thechapter}}
  {12pt}
  {\fontsize{20}{25}\selectfont}
\titleformat{name=\chapter,numberless}[display]
  {\normalfont\trilogy@headpar}
  {}
  {0pt}
  {\fontsize{20}{25}\selectfont\trilogy@starmark}
\titlespacing*{\chapter}{0pt}{12pt}{30pt}
\newcommand{\trilogy@starmark}[1]{#1\markboth{#1}{#1}}

\titleformat{\section}
  {\normalfont\fontsize{13.5}{17}\selectfont\bfseries\trilogy@headpar}{\thesection}{0.75em}{}
\titlespacing*{\section}{0pt}{22pt plus 4pt minus 2pt}{9pt plus 2pt}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries\trilogy@headpar}{\thesubsection}{0.75em}{}
\titlespacing*{\subsection}{0pt}{15pt plus 3pt minus 2pt}{6pt plus 1pt}
\titleformat{\paragraph}[runin]
  {\normalfont\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{9pt plus 2pt minus 1pt}{0.6em}

\newcommand{\shorthead}[2]{\expandafter\def\csname trilogy@sh@\detokenize{#1}\endcsname{#2}}
\newcommand{\trilogy@lookup}[1]{%
  \ifcsname trilogy@sh@\detokenize{#1}\endcsname
    \expandafter\let\expandafter\trilogy@headtext\csname trilogy@sh@\detokenize{#1}\endcsname
  \else
    \def\trilogy@headtext{#1}%
  \fi}
\newcommand{\trilogy@headfont}{\normalfont\small\itshape}
\DeclareRobustCommand{\trilogy@hd}[2]{%
  \ifx\relax#1\relax\else{\upshape#1}\hspace{0.8em}\fi#2}
\newsavebox{\trilogy@chapbox}
\newsavebox{\trilogy@secbox}
\newsavebox{\trilogy@cachedchapbox}
\newsavebox{\trilogy@cachedsecbox}
\newif\iftrilogy@headtoolong
\newif\iftrilogy@cachedheadtoolong
\let\trilogy@cachedheadkey\relax
\newcommand{\trilogy@computeheads}{%
  \trilogy@headtoolongfalse
  \sbox\trilogy@chapbox{\trilogy@headfont\nouppercase{\leftmark}}%
  \sbox\trilogy@secbox{}%
  \protected@edef\trilogy@l{\leftmark}%
  \protected@edef\trilogy@r{\rightmark}%
  \ifx\trilogy@r\@empty\else\ifx\trilogy@r\trilogy@l\else
    \sbox\trilogy@secbox{\trilogy@headfont\nouppercase{\rightmark}}%
  \fi\fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@ 4em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@chapbox{\trilogy@headfont\@chapapp\ \thechapter}%
    \trilogy@headtoolongtrue
  \fi
  \dimen@=\wd\trilogy@chapbox\advance\dimen@\wd\trilogy@secbox\advance\dimen@ 8em\relax
  \ifdim\dimen@>\headwidth
    \sbox\trilogy@secbox{\trilogy@headfont
      \expandafter\let\csname trilogy@hd \endcsname\trilogy@hdnum\nouppercase{\rightmark}}%
  \fi}
\newcommand{\trilogy@heads}[1]{%
  \protected@edef\trilogy@headkey{%
    {\leftmark}{\rightmark}{\the\headwidth}%
    {\fontname\font}{\the\dimexpr1em\relax}{\thechapter}{\@chapapp}}%
  \ifx\trilogy@headkey\trilogy@cachedheadkey\else
    \trilogy@computeheads
    \global\setbox\trilogy@cachedchapbox=\copy\trilogy@chapbox
    \global\setbox\trilogy@cachedsecbox=\copy\trilogy@secbox
    \global\let\trilogy@cachedheadkey\trilogy@headkey
    \iftrilogy@headtoolong
      \global\trilogy@cachedheadtoolongtrue
    \else
      \global\trilogy@cachedheadtoolongfalse
    \fi
  \fi
  \setbox\trilogy@chapbox=\copy\trilogy@cachedchapbox
  \setbox\trilogy@secbox=\copy\trilogy@cachedsecbox
  \iftrilogy@cachedheadtoolong
    \ifx\relax#1\relax\else\PackageWarningNoLine{trilogy-style}{Running head too long on
      page \thepage; give the chapter a \string\shorthead}\fi
  \fi}
\newcommand{\trilogy@hdnum}[2]{\ifx\relax#1\relax\else\S\,{\upshape#1}\fi}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\normalfont\small\thepage}%
  }
\renewcommand{\chaptermark}[1]{\trilogy@lookup{#1}%
  \markboth{\trilogy@hd{\ifnum\c@secnumdepth>\m@ne\if@mainmatter\thechapter\fi\fi}{\trilogy@headtext}}{}}
\renewcommand{\sectionmark}[1]{\trilogy@lookup{#1}%
  \markright{\trilogy@hd{\ifnum\c@secnumdepth>\z@\thesection\fi}{\trilogy@headtext}}}

\contentsmargin{2.2em}
\titlecontents{part}[0pt]
  {\addvspace{16pt plus 2pt}\normalfont}
  {\trilogy@spacedsc{\partname\ \thecontentslabel}\hspace{1em}}
  {}
  {\hfill\contentspage}
  [\addvspace{4pt}]
\titlecontents{chapter}[2.2em]
  {\addvspace{7pt plus 1pt}\normalfont}
  {\contentslabel{2.2em}}
  {\hspace*{-2.2em}}
  {\hfill\contentspage}
\titlecontents{section}[4.8em]
  {\normalfont\small}
  {\contentslabel{2.6em}}
  {\hspace*{-2.6em}}
  {\titlerule*[0.9em]{.}\contentspage}

\indexsetup{othercode={\small\raggedcolumns\maxbalancingoverflow=\z@}}
\@ifpackageloaded{natbib}{%
}{}

\newlength{\trilogyenvskip}
\newtheoremstyle{plain}{\trilogyenvskip}{\trilogyenvskip}
  {\itshape}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{definition}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\bfseries}{.}{0.5em}{}
\newtheoremstyle{remark}{\trilogyenvskip}{\trilogyenvskip}
  {\normalfont}{}{\itshape}{.}{0.5em}{}

\newcommand{\trilogyneedspace}[1]{\par\penalty-100\begingroup
  \setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\vfil\fi\break\fi\endgroup}

\usepackage[font=small,labelsep=period,skip=8pt]{caption}

\usepackage{etoolbox}
\patchcmd{\@footnotetext}{\footnotesize}{\small}{}{}

\newcommand{\trilogy@overhang}{0pt}
\newcommand{\widetablesetup}{%
  \setlength{\LTleft}{-\trilogy@overhang plus 1fill}%
  \setlength{\LTright}{-\trilogy@overhang plus 1fill}%
  \setlength{\linewidth}{\dimexpr\textwidth+2\dimexpr\trilogy@overhang\relax\relax}}

\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={},pdfpagemode=UseNone,pdfdisplaydoctitle=true,
  pdfstartview={FitH \hypercalcbp{\paperheight}}}

\makeatother
\usepackage{xurl}%
\usepackage{zref-clever}
\zcsetup{cap=true}
\zcRefTypeSetup{chapter}{Name-sg=Section, name-sg=section, Name-pl=Sections, name-pl=sections}
\hypersetup{pdftitle={Largest gaps between eigenvalues of the Gaussian orthogonal ensemble},pdfauthor={Patrick Lopatto}}

\numberwithin{equation}{chapter}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AddToHook{env/proposition/begin}{\zcsetup{countertype={theorem=proposition}}}
\AddToHook{env/lemma/begin}{\zcsetup{countertype={theorem=lemma}}}
\AddToHook{env/corollary/begin}{\zcsetup{countertype={theorem=corollary}}}
\AddToHook{env/definition/begin}{\zcsetup{countertype={theorem=definition}}}
\AddToHook{env/example/begin}{\zcsetup{countertype={theorem=example}}}
\AddToHook{env/remark/begin}{\zcsetup{countertype={theorem=remark}}}

\makeatletter
\newcommand{\npp@noteblock}[2]{%
  \ifx\relax#1\relax\else{\centering\trilogy@spacedsc{#1}\par}\vspace{6pt}\fi
  {\centering
   \begin{minipage}{0.84\textwidth}\small\normalfont\setlength{\parindent}{1.5em}%
     \noindent\ignorespaces#2\end{minipage}\par}}
\NewEnviron{authorsnote}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Author's note}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\NewEnviron{abstractpage}{%
  \clearpage\thispagestyle{empty}%
  \vspace*{\stretch{2}}%
  \npp@noteblock{Abstract}{\BODY}%
  \vspace*{\stretch{3}}%
  \clearpage}
\newcommand{\npptitlepage}[2]{%
  \hypersetup{pageanchor=false}%
  \begin{titlepage}
  \centering\normalfont
  \vspace*{\stretch{1}}
  {\fontsize{28}{35}\selectfont #1\par}
  \vspace{1.1in}
  {\Large\def\\{\par\vspace{10pt}}#2\par}
  \vspace*{\stretch{1.6}}
  \end{titlepage}%
  \hypersetup{pageanchor=true}}
\makeatother
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\dd}{\, \mathrm d}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\PPP}{\operatorname{PPP}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1, #2 \rangle}
\newcommand{\bulk}{\mathcal B}
\newcommand{\Pgoe}{\mathcal P}
\newcommand{\Dgue}{\mathcal D}
\newcommand{\Amat}{\mathcal A}
\newcommand{\Mmat}{\mathbf M}
\newcommand{\sine}{\mathrm{sine}}
\allowdisplaybreaks[2]

\patchcmd{\thebibliography}{\clubpenalty4000}{\clubpenalty10000}{}{}
\begin{document}
\frontmatter
\npptitlepage{Largest Gaps between Eigenvalues\\ of the Gaussian Orthogonal Ensemble}{Patrick Lopatto}
\begin{authorsnote}
With the exception of this note, the entire document is machine-written. I
have carefully supervised its preparation to ensure that the proofs are
readable and that previous literature is appropriately cited. I welcome
suggestions concerning mathematical corrections, omitted citations, and
attribution of ideas.

The author was partially supported by NSF grant DMS-2450004.
\end{authorsnote}
\begin{abstractpage}
We determine the asymptotic distribution of the largest gaps between consecutive eigenvalues of the Gaussian orthogonal ensemble (GOE) in the bulk of the spectrum. After an explicit centering and scaling, the largest gaps in a fixed interval converge to a Poisson point process with an exponential intensity, so the largest gap has a shifted Gumbel limit. The analogous result for the Gaussian unitary ensemble was proved by Feng and Wei. Our proof expresses the squared probability that the GOE has no eigenvalues in a union of intervals as the corresponding probability for the Gaussian unitary ensemble times a determinant of fixed size, for every matrix dimension. We control this determinant on intervals whose length in units of the local mean spacing grows with the dimension, using an uncertainty principle of Nazarov and exact identities for Hermite functions.
\end{abstractpage}
\tableofcontents
\mainmatter

\chapter{Introduction}\label{s:intro}

\section{Background}\label{s:background}

The gaps between consecutive eigenvalues are among the central objects of random matrix theory. In the bulk of the spectrum, the limiting distribution of an individual gap is known for a wide range of models \cite{ErdosYau2015,Zhang2025}. The smallest and largest gaps within a fixed interval in the bulk are understood for far fewer models. Unlike an individual gap, they are not determined by the local eigenvalue statistics on any fixed scale. The motivation for their study is discussed in the introduction of \cite{BenArousBourgade2013}, which includes a comparison with numerical data for the Riemann zeta function.

We first describe what is known about the largest gaps. For the Gaussian unitary ensemble (GUE) and the circular unitary ensemble (CUE) \cite{Dyson1962,Mehta2004}, Ben Arous and Bourgade found the first-order asymptotics of the largest gaps in the bulk, which are of order $\sqrt{\log N}/N$, and left their fluctuations open \cite{BenArousBourgade2013}. Feng and Wei identified these fluctuations \cite{FengWei2025}. They proved that the largest gaps of the CUE and the GUE, after centering and rescaling, converge to a Poisson point process with an exponential intensity, so that the largest gap has a Gumbel limit. Charlier recently extended this result to unitary-invariant ensembles for a broad class of regular analytic potentials \cite{Charlier2026}. Bourgade proved universality of the smallest gaps in both symmetry classes, and of the largest gaps in the complex Hermitian class, for generalized Wigner matrices satisfying a smoothness assumption \cite{Bourgade2022}. His proof combines new quantitative relaxation estimates for Dyson Brownian motion with reverse heat flow. Landon, Lopatto, and Marcinek proved comparison theorems for the largest gaps of real symmetric and complex Hermitian generalized Wigner matrices without a smoothness assumption \cite{LandonLopattoMarcinek2020}. In the complex Hermitian case, both works use the GUE result of Feng and Wei \cite{FengWei2025} to identify the limiting distribution. Both approaches also apply to the real symmetric largest-gap problem, but identifying its limiting distribution required the corresponding GOE result, which was not known.

The smallest gaps were studied earlier. Vinson's dissertation \cite{Vinson2001} was the first rigorous work on extremal gaps. It determined the limiting distribution of the smallest gap of the CUE and the GUE. Ben Arous and Bourgade found the joint limit of the smallest gaps of these two ensembles \cite{BenArousBourgade2013}, building on Soshnikov's work on determinantal point processes \cite{Soshnikov2005}. The limiting distribution of the smallest gaps is now also known for the Gaussian orthogonal ensemble (GOE) \cite{FengTianWei2019}, for the circular $\beta$-ensemble \cite{Forrester2010} with $\beta$ a positive integer \cite{FengWei2021}, for the Gaussian symplectic ensemble \cite{FengLiYao2024}, and for complex Wishart ensembles and one-cut unitary-invariant ensembles with real-analytic confining potentials \cite{ShiJiang2012}. Bourgade's universality theorem \cite{Bourgade2022} covers the smallest gaps of real symmetric and complex Hermitian generalized Wigner matrices with smooth entries, and Figalli and Guionnet proved limiting laws for the smallest gaps and first-order asymptotics for the largest gaps in perturbative several-matrix models with $\beta = 2$ \cite{FigalliGuionnet2016}. For Wigner matrices and related models, lower bounds for the smallest gaps were proved in \cite{NguyenTaoVu2017}, and for sparse random matrices in \cite{LopattoLuh2021}. Extremal gaps have also been studied for non-Hermitian matrices \cite{LopattoMeeker2026,LopattoOtto2025,Moreillon2026} and for the zeros of random functions \cite{FengGotzeYao2024,FengYao2026,FengMuirhead2026}.

The results above that identify limiting laws or first-order asymptotics for the largest eigenvalue gaps rest on a determinantal structure \cite{Soshnikov2000}, either of the ensemble itself or of the Gaussian ensemble with which it is compared. The GOE does not have this structure, and the limiting distribution of its largest gaps has remained open; the problem was raised in \cite{LandonLopattoMarcinek2020,Bourgade2022,LopattoMeeker2026}. For the circular orthogonal and symplectic ensembles (COE and CSE) \cite{Dyson1962,Mehta2004}, Feng and Wei noted that even the order of the largest gaps is unknown \cite{FengWei2025}. Our main result, \zcref{t:main}, determines the limiting distribution of the largest gaps in the bulk of the spectrum of the GOE.

The analysis of the largest gaps rests on precise asymptotics for the probability that a long interval contains no eigenvalue. For the sine process, which is the limit of the GUE eigenvalues after rescaling in the bulk \cite{AndersonGuionnetZeitouni2010}, this probability is a Fredholm determinant of the sine kernel, and its asymptotics were predicted by des Cloizeaux and Mehta \cite{DesCloizeauxMehta1973} and Dyson \cite{Dyson1976}. The leading term was proved by Widom \cite{Widom1994}, and the constant term, known as the Widom--Dyson constant, by Krasovsky \cite{Krasovsky2004}, Ehrhardt \cite{Ehrhardt2006}, and Deift, Its, Krasovsky, and Zhou \cite{DeiftItsKrasovskyZhou2007}. For $\beta = 1$ and $\beta = 4$, the corresponding asymptotics, including the constant terms, were proved by Ehrhardt \cite{Ehrhardt2007}. For general $\beta > 0$, the bulk scaling limit of the Gaussian $\beta$-ensemble is the $\operatorname{Sine}_\beta$ process \cite{ValkoVirag2009}, and the probability that it has no point in a long interval was determined up to a constant factor by Valk\'o and Vir\'ag \cite{ValkoVirag2010}.

The eigenvalues of the GOE form a Pfaffian point process rather than a determinantal one: the $k$-point correlation function is the Pfaffian of a $2k \times 2k$ matrix built from a $2 \times 2$ matrix kernel, and one entry of this kernel contains the sign function $\sgn(x - y)/2$ \cite{Mehta2004}. For even matrix dimensions, Tracy and Widom \cite{TracyWidom1996} expressed the square of the probability that the GOE has no eigenvalue in a union of intervals as the corresponding probability for the GUE, multiplied by the determinant of a matrix of fixed size; see also \cite{TracyWidom1998,Widom1999,AdlerForresterNagaoVanMoerbeke2000,ForresterMays2009,Sinclair2009,Forrester2010} for the correlation kernels of orthogonal and symplectic ensembles, and \cite{DeiftGioev2007a,DeiftGioev2007b,DeiftGioev2009} for their use in proving universality. Our proof builds on the identity of Tracy and Widom. However, we derive it differently, for even and odd matrix dimensions, and we analyze it on intervals whose length in units of the local mean spacing grows with $N$; see \zcref{s:overview}.

\section{Main results}\label{s:mainresults}

Let $H_N$ be an $N \times N$ matrix from the GOE, normalized so that its distribution has density proportional to $\exp(- N \Tr H^2 / 4)$ with respect to Lebesgue measure on real symmetric matrices. Equivalently, the entries $H_{ij}$ with $i \le j$ are independent centered Gaussian random variables, with variance $2/N$ if $i = j$ and $1/N$ if $i < j$. We let $\lambda_1 < \lambda_2 < \dots < \lambda_N$ denote the eigenvalues of $H_N$, and we let $Z_N$ denote the normalizing constant in their joint density, which is
\begin{equation}\label{e:goedensity}
\frac{1}{Z_N} \prod_{1 \le i < j \le N} |\lambda_j - \lambda_i| \prod_{i = 1}^N e^{- N \lambda_i^2 / 4}
\end{equation}
on $\{ \lambda_1 < \dots < \lambda_N \}$; see \cite{AndersonGuionnetZeitouni2010}. We define
\begin{equation}\label{e:sigmadef}
\sigma(y) = \sqrt{4 - y^2} , \qquad |y| \le 2 .
\end{equation}
With this normalization, the empirical eigenvalue distribution converges to the semicircle law. This is the probability measure on $[-2, 2]$ with density $\sigma(y)/(2\pi)$. The mean spacing between consecutive eigenvalues near $y \in (-2, 2)$ is approximately $2\pi/(N \sigma(y))$.

We define the constant $\kappa_1$ and the function $F$ by
\begin{equation}\label{e:kappa1def}
\kappa_1 = 2^{13/24} \exp \Big( \frac32 \zeta'(-1) \Big) , \qquad F(s) = \frac{s^2}{64} + \frac s8 , \quad s \ge 0 ,
\end{equation}
where $\zeta$ denotes the Riemann zeta function. Both come from the asymptotics of the probability that the $\operatorname{Sine}_1$ process has no point in a long interval, which we recall after \zcref{c:ordered}. For $N \ge 2$, we let $b_N > 0$ denote the solution of $F(b_N) = \log N$, and we define $a_N = F'(b_N)$. Solving the quadratic equation $F(b_N) = \log N$, we find
\begin{equation}\label{e:abdef}
b_N = 8 \sqrt{\log N + \frac14} - 4 , \qquad a_N = \frac{b_N + 4}{32} , \qquad a_N b_N = 2 \log N - \frac{b_N}{8} .
\end{equation}

We fix an interval $I = [y_-, y_+]$ with $-2 < y_- < y_+ < 2$, and we consider the gaps $\lambda_{i + 1} - \lambda_i$ with both endpoints in $I$. We define
\begin{equation}\label{e:sigmaIdef}
\sigma_I = \min_{y \in I} \sigma(y) , \qquad \partial_* I = \{ \xi \in \{ y_-, y_+ \} : \sigma(\xi) = \sigma_I \} .
\end{equation}
Observe that $\partial_* I$ is the set of endpoints of $I$ at which the semicircle density is smallest. It consists of the endpoint with the larger absolute value if $y_- \neq - y_+$, and of the two endpoints if $y_- = - y_+$. In particular, $\xi \neq 0$ for all $\xi \in \partial_* I$. We define
\begin{equation}\label{e:LambdaIdef}
\Lambda_I = \kappa_1 \sum_{\xi \in \partial_* I} \frac{\sigma_I^3}{|\xi|} .
\end{equation}
We let $\mathcal G_N(I)$ denote the set of indices $i \in \{1, \dots, N - 1\}$ such that $\lambda_i, \lambda_{i + 1} \in I$, and for $i \in \mathcal G_N(I)$ we define the \emph{rescaled gap}
\begin{equation}\label{e:taudef}
\tau_{i, N} = a_N \big( N \sigma_I (\lambda_{i + 1} - \lambda_i) - b_N \big) + \frac98 \log b_N .
\end{equation}
Finally, we let $\mathcal X_N$ denote the point process on $\R$ whose points are the numbers $\tau_{i, N}$, $i \in \mathcal G_N(I)$. For a Borel set $A \subset \R$, we let $\mathcal X_N(A)$ denote the number of points of $\mathcal X_N$ in $A$, which is the number of indices $i \in \mathcal G_N(I)$ such that $\tau_{i, N} \in A$. Our main result is the following theorem.

\begin{theorem}\label{t:main}
Let $m \ge 1$, and let $A_1, \dots, A_m \subset \R$ be disjoint intervals, each of the form $(a, b]$ with $a < b$ or $(a, \infty)$. Then, as $N \to \infty$, the vector $(\mathcal X_N(A_1), \dots, \mathcal X_N(A_m))$ converges in distribution to a vector of independent Poisson random variables with means $\Lambda_I \int_{A_l} e^{-x} \dd x$, $1 \le l \le m$. In particular, $\mathcal X_N$ converges in distribution to the Poisson point process on $\R$ with intensity $\Lambda_I e^{-x} \dd x$, with respect to the vague topology.
\end{theorem}

We let $\tau^\downarrow_{1, N} \ge \tau^\downarrow_{2, N} \ge \cdots$ denote the values $\tau_{i, N}$, $i \in \mathcal G_N(I)$, arranged in decreasing order, and we set $\tau^\downarrow_{k, N} = - \infty$ if $\mathcal G_N(I)$ has fewer than $k$ elements. We also let $m_{1, N}$ denote the largest gap $\lambda_{i + 1} - \lambda_i$ with $i \in \mathcal G_N(I)$ (and we set $m_{1, N} = 0$ if $\mathcal G_N(I)$ is empty). For random variables $Y_N$ and positive numbers $\theta_N$, we write $Y_N = O_\Prob(\theta_N)$ if the sequence $(Y_N / \theta_N)_N$ is tight.

\begin{corollary}\label{c:ordered}
For every $k \ge 1$ and $x \in \R$,
\begin{equation}\label{e:ordered}
\lim_{N \to \infty} \Prob\big( \tau^\downarrow_{k, N} \le x \big) = \exp\big( - \Lambda_I e^{-x} \big) \sum_{j = 0}^{k - 1} \frac{(\Lambda_I e^{-x})^j}{j!} .
\end{equation}
In particular, $\tau^\downarrow_{1, N} - \log \Lambda_I$ converges in distribution to the standard Gumbel distribution, which has the distribution function $x \mapsto \exp(-e^{-x})$:
\begin{equation}\label{e:gumbel}
\lim_{N \to \infty} \Prob\big( \tau^\downarrow_{1, N} - \log \Lambda_I \le x \big) = \exp\big( -e^{-x} \big) , \qquad x \in \R .
\end{equation}
Moreover,
\begin{equation}\label{e:firstorder}
N \sigma_I m_{1, N} = 8 \sqrt{\log N} - 4 - \frac94 \frac{\log \log N}{\sqrt{\log N}} + O_\Prob\big( (\log N)^{-1/2} \big) .
\end{equation}
\end{corollary}

We now explain where the constant $\kappa_1$ and the function $F$ come from. For a Borel set $A \subset \R$, we define the \emph{hole probability}
\begin{equation}\label{e:E1def}
E_{1, N}(A) = \Prob\big( \lambda_i \notin A \text{ for all } i \in \{1, \dots, N\} \big) .
\end{equation}
The limit of the hole probability of a short interval is expressed through the sine kernel. We define the \emph{sine kernel} $S$ by
\begin{equation}\label{e:sineintro}
S(u) = \frac{\sin u}{\pi u} , \quad u \neq 0 , \qquad S(0) = \frac1\pi .
\end{equation}
It is the kernel of the sine process, rescaled to have mean spacing $\pi$. For $t > 0$, we let $S_{+, t}$ and $S_{-, t}$ denote the integral operators on $L^2(0, t)$ with kernels $S(u - v) + S(u + v)$ and $S(u - v) - S(u + v)$, respectively, and we define the Fredholm determinants
\begin{equation}\label{e:Dpmintro}
D_+(t) = \det(\Id - S_{+, t}) , \qquad D_-(t) = \det(\Id - S_{-, t}) , \qquad q_1(s) = D_+(s/4) ,
\end{equation}
for $t, s > 0$. We will show in \zcref{c:onehole} that $q_1(s)$ is the limit of $E_{1, N}((y, y + s/(N \sigma(y))))$ as $N \to \infty$, for all $y \in (-2, 2)$ and $s > 0$. The interval $(y, y + s/(N \sigma(y)))$ has length $s/(2\pi)$ in units of the mean spacing near $y$. So $q_1(s)$ is the probability that the $\operatorname{Sine}_1$ process, normalized to have mean spacing $2\pi$, has no point in a given interval of length $s$; this expression for the gap probability is classical \cite{Mehta2004,TracyWidom1996}. The asymptotics of $D_\pm$ were determined by Ehrhardt \cite[Theorem~4.8]{Ehrhardt2007}, confirming predictions of Dyson \cite{Dyson1976}. Ehrhardt proved that
\begin{equation}\label{e:ehrhardtintro}
\log D_\pm(t) = - \frac{t^2}{4} \mp \frac t2 - \frac{\log t}{8} + \Big( \frac{1}{24} \pm \frac14 \Big) \log 2 + \frac32 \zeta'(-1) + o(1) , \qquad t \to \infty .
\end{equation}
Setting $t = s/4$ in \eqref{e:ehrhardtintro} (see \zcref{l:q1}), we have
\begin{equation}\label{e:q1asymp}
q_1(s) = \kappa_1 s^{-1/8} e^{-F(s)} \big( 1 + o(1) \big) , \qquad \frac{D_+(s/4)}{D_-(s/4)} = \sqrt 2 \, e^{-s/4} \big( 1 + o(1) \big) , \qquad s \to \infty ,
\end{equation}
with $\kappa_1$ and $F$ as in \eqref{e:kappa1def}.

\begin{remark}\label{r:constants}
We comment on the constants in \zcref{t:main} and \zcref{c:ordered}.
\begin{enumerate}[label=(\alph*)]
\item By \eqref{e:q1asymp}, the function $F$ is the exponent in the probability that the $\operatorname{Sine}_1$ process has no point in a long interval. Its quadratic term, its linear term, and the power $s^{-1/8}$ in \eqref{e:q1asymp} agree with the asymptotics of Valk\'o and Vir\'ag for the $\operatorname{Sine}_\beta$ process at $\beta = 1$ \cite{ValkoVirag2010}, which are stated for intervals of length $s$ in units in which the mean spacing is $2\pi$. The constant $\kappa_1$ is the constant of Ehrhardt \cite{Ehrhardt2007}, after the change of variables $t = s/4$.
\item The constant $-4$ in \eqref{e:firstorder} comes from the linear term $s/8$ in $F$. The coefficient $9/4$ of the third term comes from the power $s^{-1/8}$ in \eqref{e:q1asymp} and from the fact that the largest gaps are located within distance of order $(\log N)^{-1}$ of the points of $\partial_* I$; see \zcref{r:heuristic}.
\item We consider the GUE with eigenvalue density proportional to $\prod_{i < j} |\lambda_j - \lambda_i|^2 \prod_i e^{-N \lambda_i^2/2}$. Its empirical eigenvalue distribution also converges to the semicircle law on $[-2, 2]$. We let $m^{\mathrm{GUE}}_{1, N}$ denote the largest gap $\lambda_{i + 1} - \lambda_i$ of the GUE with $\lambda_i, \lambda_{i + 1} \in I$. It follows from \cite[Theorem~2]{FengWei2025} that
\begin{equation}
N \sigma_I m^{\mathrm{GUE}}_{1, N} = \sqrt{32 \log N} - \frac{5}{2 \sqrt 2} \frac{\log \log N}{\sqrt{\log N}} + O_\Prob\big( (\log N)^{-1/2} \big) .
\end{equation}
The leading term for the GOE is larger by a factor $\sqrt 2$. It agrees with the prediction $\sqrt{(64/\beta) \log N}$ at $\beta = 1$, which Feng and Wei formulated for the circular $\beta$-ensemble \cite{FengWei2025}.
\end{enumerate}
\end{remark}

The following remark records a consequence of \zcref{c:ordered} for real symmetric generalized Wigner matrices, which was anticipated in \cite{LandonLopattoMarcinek2020} and \cite{Bourgade2022}. We prove it in \zcref{s:factorial}.

\begin{remark}\label{r:universality}
Let $W_N$ be an $N \times N$ real symmetric generalized Wigner matrix satisfying \cite[Definition~1.1]{LandonLopattoMarcinek2020}; in particular, the entries of $\sqrt N W_N$ have finite moments of all orders. For $k \ge 1$, let $\widehat T_{k, N}$ denote the $k$-th largest of the gaps $\mu_{i + 1} - \mu_i$ between consecutive eigenvalues $\mu_1 \le \dots \le \mu_N$ of $W_N$ such that $\mu_i \in I$ (this is the convention of \cite{LandonLopattoMarcinek2020}), and let $\widehat T_{k, N} = 0$ if there are fewer than $k$ such gaps. We define
\begin{equation}
\widehat \tau_{k, N} = a_N \big( N \sigma_I \widehat T_{k, N} - b_N \big) + \frac98 \log b_N .
\end{equation}
Then \eqref{e:ordered} holds with $\widehat \tau_{k, N}$ in place of $\tau^\downarrow_{k, N}$. This follows from \zcref{c:ordered} and the comparison theorem \cite[Corollary~1.6]{LandonLopattoMarcinek2020}.
\end{remark}

\section{Notation}\label{s:notation}

We use the following notation throughout the paper. For a statement $P$, we let $\1_P$ denote $1$ if $P$ holds and $0$ otherwise, and for a set $A \subset \R$, we let $\1_A$ denote its indicator function. For a Borel set $A \subset \R$, we let $|A|$ denote its Lebesgue measure, and for $c > 0$, we write $c A = \{ c a : a \in A \}$. We write $\| \cdot \|_2$ for the norm of $L^2(A)$, and $\| T \|$ for the operator norm of a bounded operator $T$ on $L^2(A)$. We identify $L^2(A)$ with the space of functions in $L^2(\R)$ that vanish outside $A$. For $t \in \R$, we write $(t)_+ = \max(t, 0)$. For $t, y \in \R$, we let $\int_t^y$ denote the oriented integral, so that $\int_t^y = - \int_y^t$ if $y < t$. In \zcref{s:overview}, $C$ and $c$ denote positive constants that do not depend on $N$, and whose values may change from line to line. They may depend on the fixed parameters $\delta$, $\gamma$, $r_0$, $k$, and $x_1, \dots, x_k$ introduced there, and the implicit constants in $O(\cdot)$ have the same property. Limits are taken as $N \to \infty$.

\section{Overview of the proof}\label{s:overview}

We now describe the main steps of the proof. This overview can be read independently of the later sections; all objects in it are defined here, in \zcref{s:mainresults}, or in \zcref{s:notation}. The proof has two parts. The first part, which follows the strategy of Feng and Wei for the GUE \cite{FengWei2025}, reduces \zcref{t:main} to three estimates for hole probabilities. The second part proves these estimates in four steps, and Steps~1--3 are new compared with the proof for the GUE. Where the GUE proof uses that the hole probability is a Fredholm determinant, Step~1 uses an exact identity, valid for even and odd $N$, that writes the square of the GOE hole probability as the GUE hole probability times a determinant of fixed size. Step~2 replaces the sign function in this determinant, which does not decay, by functions that are concentrated near the endpoints of the intervals. Step~3 replaces the elementary bound on the inverse of the operator in the Fredholm determinant, which is a power of $N$ in our setting, by a bound that is exponential in the expected number of eigenvalues in the intervals. Step~4 uses these results and the asymptotics of Hermite functions to compare the GOE hole probability with its limit.

\paragraph{Reduction to hole probabilities.}
For the Poisson point process with intensity $\Lambda_I e^{-x} \dd x$, the sum of $\prod_{j = 1}^k (\tau_j - x_j)_+$ over all ordered $k$-tuples $(\tau_1, \dots, \tau_k)$ of distinct points has expectation
\begin{equation}
\prod_{j = 1}^k \int_\R (t - x_j)_+ \Lambda_I e^{-t} \dd t = \prod_{j = 1}^k \Lambda_I e^{-x_j} .
\end{equation}
By a criterion of the type used in \cite[Lemma~1]{FengWei2025}, which we state in \zcref{l:poisson}, it therefore suffices to show that for every $k \ge 1$ and all $x_1, \dots, x_k \in \R$,
\begin{equation}\label{e:overviewmoments}
\lim_{N \to \infty} \E \sum_{\substack{i_1, \dots, i_k \in \mathcal G_N(I) \\ \text{distinct}}} \prod_{j = 1}^k \big( \tau_{i_j, N} - x_j \big)_+ = \prod_{j = 1}^k \Lambda_I e^{-x_j} .
\end{equation}
The positive parts $(\tau - x)_+$ are used instead of the indicators $\1_{\tau > x}$ because the left side of \eqref{e:overviewmoments} can be expressed through hole probabilities, as follows. For $x \in \R$, we define
\begin{equation}\label{e:overviewell}
\ell_N(x) = \frac{1}{N \sigma_I} \Big( b_N + \frac{x - \frac98 \log b_N}{a_N} \Big) , \qquad \chi_N = a_N N \sigma_I .
\end{equation}
By \eqref{e:taudef}, we have $\tau_{i, N} - x = \chi_N (\lambda_{i + 1} - \lambda_i - \ell_N(x))$ for all $i \in \mathcal G_N(I)$. Further, by Taylor's theorem and the definitions of $a_N$ and $b_N$, we have
\begin{equation}\label{e:overviewFell}
F\big( N \sigma_I \ell_N(x) \big) = \log N + x - \frac98 \log b_N + o(1) .
\end{equation}
We also call the interval $(\lambda_i, \lambda_{i + 1})$ a gap. For a gap $(\lambda_i, \lambda_{i + 1})$ and $\ell > 0$, the set of $y \in \R$ such that $[y, y + \ell] \subset (\lambda_i, \lambda_{i + 1})$ is an interval of length $(\lambda_{i + 1} - \lambda_i - \ell)_+$. For $y_1, \dots, y_k \in \R$, we let $\mathcal W_N(y_1, \dots, y_k)$ denote the event that the intervals $[y_j, y_j + \ell_N(x_j)]$, $1 \le j \le k$, are contained in distinct gaps $(\lambda_i, \lambda_{i + 1})$ with $i \in \mathcal G_N(I)$. Integrating over the left endpoints $y_1, \dots, y_k$, we show in \zcref{l:volume} that, for $N$ large enough that $\ell_N(x_j) > 0$ for all $j$, the expectation in \eqref{e:overviewmoments} equals
\begin{equation}\label{e:overviewvolume}
\chi_N^k \int_{y_-}^{y_+ - \ell_N(x_1)} \cdots \int_{y_-}^{y_+ - \ell_N(x_k)} \Prob\big( \mathcal W_N(y_1, \dots, y_k) \big) \dd y_k \cdots \dd y_1 .
\end{equation}

If two of the intervals $[y_j, y_j + \ell_N(x_j)]$ intersect, then they cannot lie in distinct gaps, so $\Prob(\mathcal W_N(y_1, \dots, y_k)) = 0$. Otherwise, the probability $\Prob(\mathcal W_N(y_1, \dots, y_k))$ is bounded by the hole probability of the union of the intervals $(y_j, y_j + \ell_N(x_j))$. Conversely, suppose that these intervals are separated from each other, and from the endpoints of $I$, by distances at least $3 N^{-1/3}$. Then $\Prob(\mathcal W_N(y_1, \dots, y_k))$ is at least this hole probability minus the probability that some interval of length $N^{-1/3}$ in $I$ contains no eigenvalue. The latter probability is $O(N^{-D})$ for every fixed $D > 0$. Indeed, every interval of length $N^{-1/3}$ in $I$ contains one of $O(N^{1/3})$ fixed intervals of the form $(y, y + s/(N \sigma(y)))$ with $s = \gamma_0 \sqrt{\log N}$, where $\gamma_0 > 0$ is a constant with $\gamma_0^2 / 64 > D + 1/3$. By \eqref{e:overviewonehole} below, applied with $\gamma = \gamma_0$, the hole probability of each of these intervals is at most $2 q_1(\gamma_0 \sqrt{\log N}) \le N^{-\gamma_0^2/64}$, and a union bound gives the claim.

It remains to estimate the hole probabilities of unions of at most $k$ intervals in $I$ with total length at most $C \sqrt{\log N}/N$. We need three estimates. The first is an asymptotic formula for one interval, which we prove in \zcref{c:onehole}. For all $\delta \in (0, 1)$ and $\gamma > 0$, there exists $C > 0$ such that
\begin{equation}\label{e:overviewonehole}
E_{1, N} \Big( \Big( y, y + \frac{s}{N \sigma(y)} \Big) \Big) = q_1(s) \big( 1 + O(e^{C s} N^{-1/2}) \big)
\end{equation}
uniformly in $y \in [-2 + \delta, 2 - \delta]$ and $0 < s \le \gamma \sqrt{\log N}$. The second and third estimates concern open intervals $A_1, \dots, A_r \subset [-2 + \delta, 2 - \delta]$ with disjoint closures and total length $\sum_j |A_j| \le \gamma \sqrt{\log N}/N$, where the number $r$ of intervals is at most a fixed integer $r_0$. We prove in \zcref{c:several} that
\begin{equation}\label{e:overviewquasi}
E_{1, N}\Big( \bigcup_{j = 1}^r A_j \Big) \le e^{C \sqrt{\log N}} \prod_{j = 1}^r E_{1, N}(A_j) ,
\end{equation}
and that if, in addition, $\dist(A_i, A_j) \ge N^{-1/2}$ for all $i \neq j$, then
\begin{equation}\label{e:overviewfactor}
E_{1, N}\Big( \bigcup_{j = 1}^r A_j \Big) = \big( 1 + O(e^{C \sqrt{\log N}} N^{-1/4}) \big) \prod_{j = 1}^r E_{1, N}(A_j) .
\end{equation}

We now explain how these estimates give \eqref{e:overviewmoments}. We fix $\delta > 0$ such that $I \subset [-2 + \delta, 2 - \delta]$, and we take $r_0 = k$. Since $N \ell_N(x) = (8 + o(1)) \sqrt{\log N} / \sigma_I$ for every fixed $x$, we may also fix $\gamma > 0$ such that $N \sum_j \ell_N(x_j) \le \gamma \sqrt{\log N}$ and $2 N \ell_N(x_j) \le \gamma \sqrt{\log N}$ for all $j$ and all large $N$. We first consider the points $(y_1, \dots, y_k)$ in the domain of integration in \eqref{e:overviewvolume} for which the intervals $[y_j, y_j + \ell_N(x_j)]$ are separated from each other, and from the endpoints of $I$, by distances at least $3 N^{-1/3}$. For these points, we replace the probability $\Prob(\mathcal W_N(y_1, \dots, y_k))$ by the hole probability of $\bigcup_j (y_j, y_j + \ell_N(x_j))$, with an error $O(N^{-D})$, where we choose $D > k + 1$ so that the error remains negligible after multiplication by $\chi_N^k \le (N \log N)^k$. Next, we use \eqref{e:overviewfactor} with $A_j = (y_j, y_j + \ell_N(x_j))$ and $r = k$ to replace this hole probability by the product of the hole probabilities $E_{1, N}((y_j, y_j + \ell_N(x_j)))$. For the remaining points at which the intervals $[y_j, y_j + \ell_N(x_j)]$ are disjoint, we use \eqref{e:overviewquasi} to bound $\Prob(\mathcal W_N(y_1, \dots, y_k))$ by $e^{C \sqrt{\log N}}$ times the same product. By \eqref{e:overviewonehole}, \eqref{e:q1asymp}, and \eqref{e:overviewFell}, and since $q_1$ is nonincreasing and $\sigma(y) \ge \sigma_I$ on $I$, each factor $\chi_N E_{1, N}((y_j, y_j + \ell_N(x_j)))$ is $O(\log N)$. Further, the set of these remaining points has $k$-dimensional Lebesgue measure $O(N^{-1/3})$. Their contribution is therefore $O(e^{C \sqrt{\log N}} N^{-1/3} (\log N)^k) = o(1)$, and \eqref{e:overviewmoments} reduces to the statement
\begin{equation}\label{e:overviewfirst}
\lim_{N \to \infty} \chi_N \int_{y_-}^{y_+ - \ell_N(x)} E_{1, N}\big( (y, y + \ell_N(x)) \big) \dd y = \Lambda_I e^{-x} , \qquad x \in \R ,
\end{equation}
which we prove in \zcref{s:firstmoment}. To compute this integral, we apply \eqref{e:overviewonehole} with $s = N \sigma(y) \ell_N(x)$. Note that
\begin{equation}
\begin{gathered}
N \sigma(y) \ell_N(x) - N \sigma_I \ell_N(x) = N \sigma_I \ell_N(x) \Big( \frac{\sigma(y)}{\sigma_I} - 1 \Big) , \\
F'(b_N) b_N = a_N b_N = 2 \log N \big( 1 + o(1) \big) ,
\end{gathered}
\end{equation}
by \eqref{e:abdef}. Set $s_N = N \sigma_I \ell_N(x)$ and $\Psi(y) = \sigma(y) / \sigma_I$. Using \eqref{e:overviewonehole} and \eqref{e:q1asymp}, we find that the integrand is
\begin{equation}
\chi_N \, q_1(s_N) \, \Psi(y)^{-1/8} \exp\Big( - \frac{s_N^2}{64} \big( \Psi(y)^2 - 1 \big) - \frac{s_N}{8} \big( \Psi(y) - 1 \big) \Big) \big( 1 + o(1) \big) ,
\end{equation}
uniformly in $y \in [y_-, y_+ - \ell_N(x)]$. Since $s_N^2/64 \sim \log N$, this shows that the integral is concentrated within distance of order $(\log N)^{-1}$ of the points of $\partial_* I$, where $\sigma(y) = \sigma_I$. Near $\xi \in \partial_* I$, we have
\begin{equation}
\frac{\sigma(y)}{\sigma_I} - 1 = \frac{|\xi|}{\sigma_I^2} \, |y - \xi| + O\big( |y - \xi|^2 \big) ,
\end{equation}
since $\sigma'(\xi) = - \xi / \sigma_I$. A Laplace-type computation then shows that the contribution of $\xi$ to \eqref{e:overviewfirst} is
\begin{equation}
\chi_N \, q_1\big( N \sigma_I \ell_N(x) \big) \, \frac{\sigma_I^2}{2 |\xi| \log N} \big( 1 + o(1) \big) = \frac{a_N b_N}{2 \log N} \, \kappa_1 \frac{\sigma_I^3}{|\xi|} e^{-x} \big( 1 + o(1) \big) ,
\end{equation}
where we used the asymptotics
\begin{equation}\label{e:overviewq1}
q_1\big( N \sigma_I \ell_N(x) \big) = \kappa_1 e^{-x} b_N N^{-1} \big( 1 + o(1) \big) ,
\end{equation}
which follow from \eqref{e:q1asymp} and \eqref{e:overviewFell}. In this computation, the factor $b_N^{9/8}$ coming from $e^{-F(s)}$ is compensated by the factor $s^{-1/8} = b_N^{-1/8} (1 + o(1))$ in \eqref{e:q1asymp} and by the width $(\log N)^{-1}$ of the region near $\xi$, since $\chi_N / (N \log N) = 2 \sigma_I b_N^{-1} (1 + o(1))$. Since $a_N b_N / (2 \log N) \to 1$, summing over $\xi \in \partial_* I$ gives the constant $\Lambda_I$.

The estimates \eqref{e:overviewonehole}, \eqref{e:overviewquasi}, and \eqref{e:overviewfactor} are the main work of this paper. Two features make \eqref{e:overviewonehole} delicate. First, at $s = N \sigma_I \ell_N(x)$, the probability $q_1(s)$ is of order $N^{-1} \sqrt{\log N}$ by \eqref{e:overviewq1}. So we need a relative error bound for a polynomially small probability. Second, the interval contains of order $\sqrt{\log N}$ eigenvalues on average, so the convergence of local statistics on fixed scales does not suffice. For the GUE, the analogous estimates are proved in \cite{FengWei2025} using the determinantal structure. The asymptotics of the Fredholm determinant can then be derived from those of Toeplitz determinants \cite{DeiftItsKrasovskyZhou2007}, and the analogue of \eqref{e:overviewquasi} holds without the factor $e^{C \sqrt{\log N}}$ by the negative association of determinantal point processes \cite[Lemma~3.8]{BenArousBourgade2013}. Neither tool is available for the GOE. The GOE hole probability is the square root of the Fredholm determinant of an operator with a $2 \times 2$ matrix kernel \cite{TracyWidom1998,ForresterMays2009,Sinclair2009}, and one entry of this kernel contains the sign function $\sgn(x - y)/2$, which does not decay as $|x - y| \to \infty$.

\paragraph{Hermite coordinates.}
For the analysis, it is convenient to rescale the eigenvalues by the factor $\sqrt{N/2}$. By \eqref{e:goedensity}, the vector $(\sqrt{N/2} \, \lambda_1, \dots, \sqrt{N/2} \, \lambda_N)$ has a density proportional to $\prod_{i < j} |x_j - x_i| \prod_i e^{-x_i^2/2}$ on $\{x_1 < \dots < x_N\}$, and its empirical distribution concentrates on $[-\sqrt{2N}, \sqrt{2N}]$. We call $x = \sqrt{N/2} \, \lambda$ the \emph{Hermite coordinate}. In the rest of the overview, the variables $x$, $y$, $z$, and $t$ denote points in Hermite coordinates, and $J$ denotes a subset of $\R$ in Hermite coordinates. We let $\Pgoe_N(J)$ denote the probability that $\sqrt{N/2} \, \lambda_i \notin J$ for all $i$, so that $\Pgoe_N(\sqrt{N/2} \, A) = E_{1, N}(A)$ for every Borel set $A \subset \R$. For $\delta \in (0, 1/2]$, we define the \emph{bulk}
\begin{equation}\label{e:overviewbulk}
\bulk_N(\delta) = \big[ -(1 - \delta) \sqrt{2N}, (1 - \delta) \sqrt{2N} \big] ,
\end{equation}
and we note that $\sqrt{N/2} \, [-2 + \delta, 2 - \delta] = \bulk_N(\delta/2)$. We say that an estimate holds in the bulk if, for every fixed $\delta \in (0, 1/2]$, it holds uniformly on $\bulk_N(\delta)$, with constants depending on $\delta$. In Hermite coordinates, the mean spacing between consecutive eigenvalues near a point $x$ in the bulk is approximately $\pi / \sqrt{2N - x^2}$.

The Hermite functions $h_0, h_1, \dots$ are obtained by applying the Gram--Schmidt procedure in $L^2(\R)$ to the functions $x \mapsto x^n e^{-x^2/2}$, $n \ge 0$, and they form an orthonormal basis of $L^2(\R)$. We define
\begin{equation}\label{e:overviewKN}
K_N(x, y) = \sum_{n = 0}^{N - 1} h_n(x) h_n(y) , \qquad (K_N f)(y) = \int_\R K_N(y, x) f(x) \dd x ,
\end{equation}
for $x, y \in \R$ and for $f \in L^2(\R)$ or $f$ bounded. The restriction of $K_N$ to $L^2(\R)$ is the orthogonal projection onto the span of $h_0, \dots, h_{N - 1}$. For a measurable set $J \subset \R$ of finite measure, we let $K_J$ denote the integral operator on $L^2(J)$ with kernel $K_N(x, y)$, $x, y \in J$, and we define $\Dgue_N(J) = \det(\Id - K_J)$. This is the probability that the GUE of \zcref{r:constants}(c), with its eigenvalues multiplied by $\sqrt{N/2}$, has no eigenvalue in $J$ \cite{AndersonGuionnetZeitouni2010}. The eigenvalues of $K_J$ lie in $[0, 1)$, so $\Id - K_J$ is invertible.

\paragraph{Step 1: An exact formula and the endpoint matrix.}
Let $J = \bigcup_{j = 1}^r (a_j, b_j)$ with $a_1 < b_1 < a_2 < \dots < a_r < b_r$. For $t \in \R$, we define $\eps_t(x) = \sgn(x - t)/2$ and
\begin{equation}\label{e:overviewg}
g_t(y) = (K_N \eps_t)(y) - \eps_t(y) , \qquad y \in \R .
\end{equation}
The function $g_t$ measures how far the projection $K_N$ is from preserving the step function $\eps_t$. For $1 \le i \le r$, we define $G_i = (\Id - K_J)^{-1} (\1_J g_{a_i}) \in L^2(J)$. The identity $G_i = \1_J g_{a_i} + K_N(\1_J G_i)$ holds almost everywhere on $J$, and we use its right side to define $G_i$ at every point of $J$. For $t$ in the closure of $J$, we write $G_i(t^+)$ and $G_i(t^-)$ for the one-sided limits of $G_i$ at $t$, whenever they exist. We define the $r \times r$ \emph{endpoint matrix} $\Amat_N(J)$ by
\begin{equation}\label{e:overviewA}
\Amat_N(J)_{ij} = \1_{i = j} - \big( G_i(b_j^-) - G_i(a_j^+) \big) , \qquad 1 \le i, j \le r .
\end{equation}
We measure the size of $J$ by its \emph{microscopic length} $L(J) = \sqrt{2N} |J|$. For $J = \sqrt{N/2} \, A$, we have $L(J) = N |A|$, and $L(J)$ is comparable to the expected number of eigenvalues in $J$ when $J$ lies in the bulk. The first main step of the proof is the following estimate, which holds for even and odd $N$. For all $\delta \in (0, 1/2]$ and $r_0 \ge 1$, there exists $C > 0$ such that if $r \le r_0$, $\overline J \subset \bulk_N(\delta)$, and $L(J) \le N^{1/8}$, then
\begin{equation}\label{e:overviewexact}
\Pgoe_N(J)^2 = \Dgue_N(J) \Big( \det \Amat_N(J) + O\big( e^{C L(J)} N^{-1/2} \big) \Big) , \qquad |\det \Amat_N(J)| \le C e^{C L(J)} .
\end{equation}

The estimate \eqref{e:overviewexact} is the combination of an exact identity, \zcref{c:exact}, with \zcref{p:endpoint}. The exact identity expresses $\Pgoe_N(J)^2$, for every $N \ge 2$, as $\Dgue_N(J)$ multiplied by the determinant of an explicit $(r + 2) \times (r + 2)$ matrix. This matrix contains $\Amat_N(J)$ as a principal submatrix, and we will not need its other entries in the overview (they are given in \zcref{d:Msharp}). The square appears because $\Pgoe_N(J)$ is a Pfaffian, by de Bruijn's integration formula \cite{deBruijn1955}, and the square of a Pfaffian is a determinant. The Pfaffian involves the sign function on the complement of $J$. After an integration by parts (\zcref{l:derivativetrick}), the sign function appears only in $r$ rank-one operators, one for each interval of $J$, and these produce the endpoint matrix. The two remaining rows of the $(r + 2) \times (r + 2)$ matrix involve the Hermite functions $h_{N - 1}$ and $h_N$ of the highest degrees. Using the bound \eqref{e:overviewinverse} below, we show that all entries of the matrix are $O(e^{C L(J)})$, and that these two rows are within $O(e^{C L(J)} N^{-1/2})$ of the corresponding rows of the identity matrix. Since the determinant is linear in each row, this gives \eqref{e:overviewexact}.

For even $N$, an identity of this type was found by Tracy and Widom \cite[(33)]{TracyWidom1996}, who manipulated Fredholm determinants of operators with matrix kernels and justified these manipulations in detail for the sine kernel. We derive the exact identity differently, starting from de Bruijn's formula and using only finite-dimensional linear algebra. Our derivation applies to even and odd $N$ (this matters, since \zcref{t:main} concerns all $N$). For odd $N$, one of the two remaining rows involves a function whose smallness is not evident from its definition. To describe it, we define
\begin{equation}\label{e:overvieweps}
(\eps f)(x) = \frac12 \int_\R \sgn(x - z) f(z) \dd z , \qquad p_N(y) = \int_\R K_N(x, y) \dd x , \qquad x, y \in \R ,
\end{equation}
for all $N \ge 1$ and integrable functions $f$. Note that $\int_\R h_{N - 1}(x) \dd x \neq 0$ when $N$ is odd. For odd $N$, we define
\begin{equation}\label{e:overviewomega}
c_N = \Big( \frac N2 \Big)^{-1/4} \Big( \int_\R h_{N - 1}(x) \dd x \Big)^{-1} , \qquad \omega_N = \Big( \frac N2 \Big)^{1/4} \eps h_N + c_N .
\end{equation}
In the bulk, the two terms of $\omega_N$ are of order one. However, we show in \zcref{l:parity}(b) that their sum is exactly a multiple of $1 - p_N$:
\begin{equation}\label{e:overviewodd}
\omega_N = c_N (1 - p_N) , \qquad N \text{ odd} .
\end{equation}
We also show that $p_N(y) = 1 + O(N^{-1/2})$ in the bulk, so \eqref{e:overviewodd} shows that $\omega_N = O(N^{-1/2})$ there. Landon and Sosoe observed a cancellation of this kind through an asymptotic analysis of integrals of Hermite functions \cite[Lemma~8.14 and Appendix~D]{LandonSosoe2022}.

\paragraph{Step 2: The sign function becomes local.}
Observe that the entries of $\Amat_N(J)$ involve the functions $g_{a_i}$ only on $J$. The second step, which has no counterpart in the proof for the GUE, is the observation that $g_t$ is concentrated near $t$, and that it can be computed from the kernel $K_N$ in the bulk. We set $\varphi_N = (N/2)^{1/4} h_N$ and $\psi_N = (N/2)^{1/4} h_{N - 1}$. We prove in \zcref{l:signkernel} the exact identity
\begin{equation}\label{e:overviewstep}
(K_N \eps_t)(y) = (\eps \varphi_N)(y) \, (\eps \psi_N)(y) + \int_t^y K_N(x, y) \dd x , \qquad t, y \in \R .
\end{equation}
In the bulk, the product $(\eps \varphi_N)(\eps \psi_N)$ is $O(N^{-1/2})$. Indeed, one of its factors is a constant multiple of $p_N$, namely $\eps \varphi_N = - c_N p_N$ for odd $N$ by \eqref{e:overviewodd}, and $\eps \psi_N = - p_N / \int_\R \varphi_N$ for even $N$ by \zcref{l:parity}(a). This factor is bounded in the bulk, since $p_N = 1 + O(N^{-1/2})$ there, and $c_N$ and $(\int_\R \varphi_N)^{-1}$ are bounded. By parity, the other factor equals $\int_0^y \varphi_N$ or $\int_0^y \psi_N$, which is the integral of an oscillating function and is $O(N^{-1/2})$ in the bulk. The integral of the kernel between $t$ and $y$ is close to $\sgn(y - t)/2$ when $\sqrt N |y - t|$ is large. In \zcref{c:gt}, we deduce from \eqref{e:overviewstep} that
\begin{equation}\label{e:overviewgbound}
|g_t(y)| \le \frac{C}{1 + \sqrt N |y - t|} + C N^{-1/4} , \qquad t, y \in \bulk_N(\delta) .
\end{equation}
The term $C N^{-1/4}$ comes from the oscillation of the kernel far from the diagonal and is not optimal. Further, we define
\begin{equation}\label{e:overviewgsine}
g_\sine(u) = - \sgn(u) \int_{|u|}^\infty S(v) \dd v , \qquad u \in \R ,
\end{equation}
and we show that
\begin{equation}\label{e:overviewglocal}
\Big| g_t\Big( t + \frac{u}{\varrho_N(t)} \Big) - g_\sine(u) \Big| \le C (1 + |u|) N^{-1/2} , \qquad t \in \bulk_N(\delta) , \ 0 < |u| \le N^{1/4} ,
\end{equation}
where we write $\varrho_N(t) = \sqrt{2N - t^2}$; see \zcref{f:gt}. The functions $p_N$, $\eps \varphi_N$, and $\eps \psi_N$ are defined by integrals over $\R$, but by parity each of them equals an explicit constant plus an integral over $[0, y]$ of Hermite functions, and the constants are given by exact formulas for $\int_\R h_n$. In particular, our arguments use the Hermite functions only in the bulk, and we will not need any estimates for them near the spectral edges $\pm \sqrt{2N}$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/gt.pdf}
\caption{The function $g_t = K_N \eps_t - \eps_t$ for $N = 60$ and $t = 2$. Panel (a) shows $K_N \eps_t$ and the step function $\eps_t$; the dotted lines are at $\pm \sqrt{2N}$. In the bulk, their difference is concentrated near $t$, up to small oscillations, while near and beyond the spectral edges it is of order one. Panel (b) shows $g_t(t + u/\varrho_N(t))$, where $\varrho_N(t) = \sqrt{2N - t^2}$, together with its limit $g_\sine(u)$.}
\label{f:gt}
\end{figure}

The bound \eqref{e:overviewgbound} is what makes the GOE hole probability factorize. We now assume, in addition to the assumptions of \eqref{e:overviewexact}, that the distance between any two intervals of $J$ is at least $1/\sqrt 2$, which corresponds to the distance $N^{-1/2}$ in the original coordinates $\lambda$, and that $L(J) \le \gamma \sqrt{\log N}$ for a fixed $\gamma > 0$. Then $g_{a_i}(y) = O(N^{-1/4})$ for $y$ in the intervals $(a_j, b_j)$ with $j \neq i$, by \eqref{e:overviewgbound}. Further, $|K_N(x, y)| \le C$ for $x$ and $y$ in different intervals, while $K_N(x, x)$ is of order $\sqrt N$ in the bulk. Using these bounds and the bound \eqref{e:overviewinverse} below, we show in \zcref{l:offdiagonal} that the off-diagonal entries of $\Amat_N(J)$ are $O(e^{C L(J)} N^{-1/4})$, and that each diagonal entry $\Amat_N(J)_{jj}$ differs by $O(e^{C L(J)} N^{-1/2})$ from the endpoint matrix of the single interval $J_j = (a_j, b_j)$. The latter is a $1 \times 1$ matrix, which we identify with its entry. We write each interval $J_j$ in the form of Step 4 below, with $x_0 = a_j$ and $s = 2 \varrho_N(a_j) (b_j - a_j) \le C L(J)$. The lower bound $\det \Amat_N(J_j) \ge c e^{-C L(J)}$ from Step 4 then shows that
\begin{equation}\label{e:overviewAfactor}
\det \Amat_N(J) = \big( 1 + O(e^{C L(J)} N^{-1/4}) \big) \prod_{j = 1}^r \Amat_N\big( (a_j, b_j) \big) .
\end{equation}
Next, the operator $K_J$ differs from the direct sum of the operators $K_{J_j}$ by the operator whose kernel equals $K_N(x, y)$ for $x$ and $y$ in different intervals of $J$ and vanishes otherwise. Its Hilbert--Schmidt norm is bounded by $C |J| \le C L(J) N^{-1/2}$. Together with \eqref{e:overviewinverse} below, a standard estimate for Fredholm determinants (\zcref{l:fischer}) gives
\begin{equation}\label{e:overviewDfactor}
\Dgue_N(J) = \big( 1 + O(e^{C L(J)} N^{-1}) \big) \prod_{j = 1}^r \Dgue_N(J_j) .
\end{equation}
To prove \eqref{e:overviewfactor}, we set $J = \sqrt{N/2} \, \bigcup_j A_j$, which satisfies $\overline J \subset \bulk_N(\delta/2)$ and $L(J) = N \sum_j |A_j| \le \gamma \sqrt{\log N} \le N^{1/8}$. We apply \eqref{e:overviewexact} to $J$ and to each $J_j$, and we insert \eqref{e:overviewAfactor} and \eqref{e:overviewDfactor}. Using the lower bound on $\det \Amat_N(J_j)$ once more and taking square roots, we obtain \eqref{e:overviewfactor}.

\paragraph{Step 3: An inverse bound from the uncertainty principle.}
The estimates in Steps 1 and 2 involve the norm of $(\Id - K_J)^{-1}$ on $L^2(J)$. Recall that the eigenvalues of $K_J$ lie in $[0, 1)$. Therefore, $\| (\Id - K_J)^{-1} \| \le \Dgue_N(J)^{-1}$. However, for an interval $J$, the right side grows like $e^{c L(J)^2}$, which is a power of $N$ when $L(J)$ is of order $\sqrt{\log N}$, and this would overwhelm the polynomially small errors. The third main step is the much better bound
\begin{equation}\label{e:overviewinverse}
\| (\Id - K_J)^{-1} \| \le C e^{C L(J)} , \qquad |J| \le 1 ,
\end{equation}
which we prove in \zcref{p:inverse} using a quantitative uncertainty principle of Nazarov \cite{Nazarov1993,Jaming2007}. To state it, we define the Fourier transform of $f \in L^1(\R) \cap L^2(\R)$ by
\begin{equation}
(\mathcal F f)(\xi) = \frac{1}{\sqrt{2\pi}} \int_\R f(x) e^{-i x \xi} \dd x , \qquad \xi \in \R ,
\end{equation}
and we extend $\mathcal F$ to a unitary operator on $L^2(\R)$ as usual. The principle states that for all measurable sets $A, \Sigma \subset \R$ of finite measure and all $f \in L^2(\R)$,
\begin{equation}\label{e:overviewnazarov}
\| f \|_2^2 \le C e^{C |A| |\Sigma|} \Big( \int_{\R \setminus A} |f(x)|^2 \dd x + \int_{\R \setminus \Sigma} |(\mathcal F f)(\xi)|^2 \dd \xi \Big) .
\end{equation}
We let $V_N$ denote the real span of $h_0, \dots, h_{N - 1}$. Each $h_n$ is an eigenfunction of $\mathcal F$, so $\mathcal F$ maps $V_N$ to the complex span of $h_0, \dots, h_{N - 1}$, and we show that for every $f$ in this complex span, the integral of $|f|^2$ over the complement of $[-8 \sqrt N, 8 \sqrt N]$ is bounded by $e^{-N} \| f \|_2^2$. Applying \eqref{e:overviewnazarov} with $A = J$ and $\Sigma = [-8 \sqrt N, 8 \sqrt N]$ to $f \in V_N$, and using $|J| |\Sigma| = 8 \sqrt 2 \, L(J)$, we find that
\begin{equation}
\| f \|_2^2 \le C e^{C L(J)} \big( \| f \|_2^2 - \| \1_J f \|_2^2 + e^{-N} \| f \|_2^2 \big) , \qquad f \in V_N .
\end{equation}
Since $|J| \le 1$, we have $L(J) \le \sqrt{2N}$, so the term $e^{-N}$ is negligible compared to $e^{-C L(J)}$, and we find $\| \1_J f \|_2^2 \le (1 - c e^{-C L(J)}) \| f \|_2^2$ for all $f \in V_N$. Since $\| K_J \|$ is the supremum of $\| \1_J f \|_2^2 / \| f \|_2^2$ over nonzero $f \in V_N$, this implies \eqref{e:overviewinverse}. For a bounded interval $J' \subset \R$, we let $S_{J'}$ denote the integral operator on $L^2(J')$ with kernel $S(u - v)$. Recall that $S(u - v)$ is the kernel of the orthogonal projection onto the space of functions in $L^2(\R)$ whose Fourier transform vanishes outside $[-1, 1]$. The same argument, with $V_N$ replaced by this space, $A = J'$, and $\Sigma = [-1, 1]$, so that $|A| |\Sigma| = 2 |J'|$ and there is no tail term, shows that $\| (\Id - S_{J'})^{-1} \| \le C e^{C |J'|}$.

\paragraph{Step 4: Comparison with the sine kernel.}
We now explain the proof of the one-interval estimate \eqref{e:overviewonehole}. We fix a point $y_0 \in [-2 + \delta, 2 - \delta]$ in eigenvalue coordinates and a number $0 < s \le \gamma \sqrt{\log N}$, and we define
\begin{equation}
x_0 = \sqrt{N/2} \, y_0 , \qquad \varrho = \varrho_N(x_0) , \qquad J = \Big( x_0 , x_0 + \frac{s}{2 \varrho} \Big) .
\end{equation}
Then $\varrho = \sqrt{N/2} \, \sigma(y_0)$, so $J = \sqrt{N/2} \, (y_0, y_0 + s/(N \sigma(y_0)))$, and $L(J) = s / \sigma(y_0) \le C s$. We apply \eqref{e:overviewexact} to $J$ with $r = 1$ and $\delta/4$ in place of $\delta$, so that the error term there is $O(e^{C s} N^{-1/2})$. We show in \zcref{l:localsine}, using the Plancherel--Rotach asymptotics of the Hermite functions \cite{PlancherelRotach1929,Szego1975}, that
\begin{equation}\label{e:overviewlocalsine}
\Big| \frac{1}{\varrho} K_N\Big( x_0 + \frac{u}{\varrho} , x_0 + \frac{v}{\varrho} \Big) - S(u - v) \Big| \le C N^{-1/2} , \qquad |u|, |v| \le 2 N^{1/4} .
\end{equation}
This shows that after the change of variables $x = x_0 + u/\varrho$, the operator $K_J$ is close to $S_{(0, s/2)}$. For $\ell > 0$, we let $\Amat_\sine(\ell)$ denote the number given by the definitions of Step 1 with $r = 1$, after $K_N$, $J$, and $g_{a_1}(x_0 + \cdot / \varrho)$ are replaced by the integral operator with kernel $S(u - v)$ on $L^2(\R)$, the interval $(0, \ell)$, and $g_\sine$. So $\Amat_\sine(s/2)$ is the sine-kernel analogue of $\det \Amat_N(J)$. Using \eqref{e:overviewlocalsine}, the convergence of $g_{x_0}(x_0 + u/\varrho)$ to $g_\sine(u)$ from Step 2, and the bounds on $(\Id - K_J)^{-1}$ and $(\Id - S_{(0, s/2)})^{-1}$ from Step 3, we show that
\begin{equation}
\begin{gathered}
\Dgue_N(J) = \det(\Id - S_{(0, s/2)}) \big( 1 + O(e^{C s} N^{-1/2}) \big) , \\
\det \Amat_N(J) = \Amat_\sine(s/2) + O(e^{C s} N^{-1/2}) .
\end{gathered}
\end{equation}
We translate $(0, s/2)$ to $(-s/4, s/4)$. On this symmetric interval, the operator with kernel $S(u - v)$ preserves the even and the odd functions. Its restrictions to these two subspaces are unitarily equivalent to $S_{+, s/4}$ and $S_{-, s/4}$, respectively. Therefore $\det(\Id - S_{(0, s/2)}) = D_+(s/4) D_-(s/4)$. Further, by an identity of Tracy and Widom \cite[(19), (25), (30)]{TracyWidom1996}, we have $\Amat_\sine(s/2) = D_+(s/4)/D_-(s/4)$. By \eqref{e:q1asymp} and the positivity and continuity of $D_\pm$, this ratio is bounded below by $c e^{-s/4}$ for all $s > 0$. Hence $\det \Amat_N(J) \ge c e^{-C L(J)}$, and the error term in \eqref{e:overviewexact} is small compared to $\det \Amat_N(J)$, where we used $s \le \gamma \sqrt{\log N}$. Combining these estimates, we have
\begin{equation}
\begin{split}
\Pgoe_N(J)^2 & = D_+(s/4) D_-(s/4) \cdot \frac{D_+(s/4)}{D_-(s/4)} \big( 1 + O(e^{C s} N^{-1/2}) \big) \\
& = q_1(s)^2 \big( 1 + O(e^{C s} N^{-1/2}) \big) .
\end{split}
\end{equation}
By the description of $J$ above, $\Pgoe_N(J)$ is the left side of \eqref{e:overviewonehole} with $y = y_0$, so this is \eqref{e:overviewonehole}.

Finally, we prove the upper bound \eqref{e:overviewquasi}, which requires no separation assumption. Let $J_j = \sqrt{N/2} \, A_j$ for $1 \le j \le r$, and let $J = \bigcup_j J_j$. Then $\overline J \subset \bulk_N(\delta/2)$ and $L(J) \le \gamma \sqrt{\log N} \le N^{1/8}$. By \eqref{e:overviewexact} with $\delta/2$ in place of $\delta$, we have $\Pgoe_N(J)^2 \le C e^{C L(J)} \Dgue_N(J)$. Next, the operator $\Id - K_J$ is positive definite, since $0 \le K_J < \Id$, so an inequality of Fischer type for Fredholm determinants of such operators gives $\Dgue_N(J) \le \prod_j \Dgue_N(J_j)$. Finally, we write $J_j$ in the form of the first part of this step, with $y_0$ the left endpoint of $A_j$ and $s = N \sigma(y_0) |A_j| \le 2 \gamma \sqrt{\log N}$. Using \eqref{e:overviewexact} for the single interval $J_j$ and the lower bound $\det \Amat_N(J_j) \ge c e^{-C L(J_j)}$, we find $\Dgue_N(J_j) \le C e^{C L(J_j)} \Pgoe_N(J_j)^2$. Combining these bounds, taking square roots, and using $L(J) \le \gamma \sqrt{\log N}$, we obtain \eqref{e:overviewquasi}.

\section{Organization of the paper}\label{s:organization}

\zcref{s:hermite} collects classical facts about Hermite functions and proves the exact identities, including \eqref{e:overviewodd} and \eqref{e:overviewstep}. \zcref{s:exact} proves the exact identity for $\Pgoe_N(J)^2$ described in Step 1. \zcref{s:bulk} contains the asymptotic estimates for Hermite functions in the bulk, and \zcref{s:inverse} proves the inverse bound \eqref{e:overviewinverse}. \zcref{s:endpoint} reduces this identity to the endpoint matrix and shows that the endpoint matrix of separated intervals is nearly diagonal. \zcref{s:oneinterval} proves the one-interval estimate \eqref{e:overviewonehole}, and \zcref{s:severalintervals} proves the estimates \eqref{e:overviewquasi} and \eqref{e:overviewfactor}. \zcref{s:firstmoment} computes the first moment \eqref{e:overviewfirst}, and \zcref{s:factorial} completes the proofs of \zcref{t:main}, \zcref{c:ordered}, and \zcref{r:universality}. \zcref{s:poisson} contains the criterion for Poisson convergence. The main logical dependencies between the sections are shown in \zcref{f:structure}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=2pt, align=center, font=\small, inner sep=4pt, minimum width=3.9cm, minimum height=1cm},
  arr/.style={-{Stealth[length=2.2mm]}, semithick},
  node distance=0.8cm and 0.45cm
]
\node[box] (bulk) {\zcref{s:bulk}\\ Hermite asymptotics};
\node[box, left=of bulk] (exact) {\zcref{s:exact}\\ exact formula};
\node[box, right=of bulk] (inverse) {\zcref{s:inverse}\\ inverse bound};
\node[box, below=of bulk] (endpoint) {\zcref{s:endpoint}\\ endpoint matrix};
\node[box, below left=of endpoint, xshift=1.3cm] (one) {\zcref{s:oneinterval}\\ one interval};
\node[box, below right=of endpoint, xshift=-1.3cm] (several) {\zcref{s:severalintervals}\\ several intervals};
\node[box, below=of one] (first) {\zcref{s:firstmoment}\\ first moment};
\node[box, below=of several] (factorial) {\zcref{s:factorial}\\ proof of \zcref{t:main}};
\node[box, right=of factorial] (poisson) {\zcref{s:poisson}\\ Poisson criterion};
\draw[arr] (exact) -- (endpoint);
\draw[arr] (bulk) -- (endpoint);
\draw[arr] (inverse) -- (endpoint);
\draw[arr] (endpoint) -- (one);
\draw[arr] (endpoint) -- (several);
\draw[arr] (bulk.south west) -- (one.north);
\draw[arr] (one) -- (several);
\draw[arr] (one) -- (first);
\draw[arr] (one) -- (factorial);
\draw[arr] (several) -- (factorial);
\draw[arr] (first) -- (factorial);
\draw[arr] (poisson) -- (factorial);
\end{tikzpicture}
\caption{The main logical dependencies between the sections. An arrow from one section to another means that the second section uses results of the first. The classical facts and exact identities of \zcref{s:hermite} are used throughout.}
\label{f:structure}
\end{figure}

\chapter{Hermite functions and exact identities}\label{s:hermite}

In this section, we fix our notation and collect the facts about Hermite functions that will be used in the rest of the paper. The classical facts are recalled in \zcref{s:hermiteclassical}. The identities in \zcref{s:exactidentities} are elementary, but our argument depends on them. They express every global quantity that we need, such as the integral of the Hermite kernel over a half-line, through quantities in the bulk of the spectrum. This allows us to avoid any asymptotic analysis of Hermite functions near the spectral edges.

\section{Conventions}\label{s:conventions}

For real-valued measurable functions $f$ and $g$ on $\R$, we write
\begin{equation}\label{e:ipdef}
\ip{f}{g} = \int_\R f(x) g(x) \dd x
\end{equation}
whenever the integral converges absolutely. All functions in this paper are real-valued, except for the Fourier transforms. For a measurable set $A \subset \R$, we let $\1_A$ denote its indicator function and $|A|$ its Lebesgue measure, and we set $A^c = \R \setminus A$. For a bounded measurable function $Y$ and a function $v$ in a space of functions on which $\ip{Y}{\cdot}$ is defined, we let $v \otimes Y$ denote the rank-one operator
\begin{equation}\label{e:tensordef}
(v \otimes Y) f = \ip{Y}{f} v .
\end{equation}

We set $\sgn(x) = x / |x|$ for $x \neq 0$ and $\sgn(0) = 0$. For $t \in \R$, we define the step function
\begin{equation}\label{e:epstdef}
\eps_t(x) = \frac12 \sgn(x - t) ,
\end{equation}
and for $f \in L^1(\R)$ we define the function $\eps f$ by
\begin{equation}\label{e:epsdef}
(\eps f)(x) = \frac12 \int_\R \sgn(x - z) f(z) \dd z .
\end{equation}
We call $\eps$ the \emph{sign operator}. The following properties are immediate from its definition. First, if $f \in L^1(\R)$ is continuous, then $\eps f$ is continuously differentiable with $(\eps f)' = f$, and
\begin{equation}\label{e:epslimits}
\lim_{x \to \pm \infty} (\eps f)(x) = \pm \frac12 \int_\R f(z) \dd z .
\end{equation}
Further, if $f \in L^1(\R)$ is continuously differentiable with $f' \in L^1(\R)$ and $f(x) \to 0$ as $|x| \to \infty$, then $\eps(f') = f$. Finally, for all $f, g \in L^1(\R)$, we have $\ip{f}{\eps g} = - \ip{\eps f}{g}$.

Throughout the paper, we let $C$ and $c$ denote large and small positive constants, respectively. They may depend on parameters that will be specified in each statement, but not on $N$ or on the positions of the sets considered, and their values may change from line to line.

\section{Classical facts}\label{s:hermiteclassical}

For every integer $n \ge 0$, we define the \emph{Hermite function}
\begin{equation}\label{e:hndef}
h_n(x) = (2^n n! \sqrt{\pi})^{-1/2} (-1)^n e^{x^2/2} \frac{\mathrm d^n}{\mathrm d x^n} e^{-x^2} ,
\end{equation}
and we set $h_{-1} = 0$. The following facts are classical; see, for instance, \cite{Szego1975}. The functions $(h_n)_{n \ge 0}$ form an orthonormal basis of $L^2(\R)$, each $h_n$ is a polynomial of degree $n$ times $e^{-x^2/2}$, and $h_n(-x) = (-1)^n h_n(x)$. For all $n \ge 0$, we have the recurrence relations
\begin{equation}\label{e:recurrence}
\begin{gathered}
x h_n(x) = \sqrt{\frac{n + 1}{2}} \, h_{n + 1}(x) + \sqrt{\frac{n}{2}} \, h_{n - 1}(x) , \\
h_n'(x) = \sqrt{\frac{n}{2}} \, h_{n - 1}(x) - \sqrt{\frac{n + 1}{2}} \, h_{n + 1}(x) .
\end{gathered}
\end{equation}
For $f \in L^1(\R) \cap L^2(\R)$, let
\begin{equation}\label{e:fourierdef}
(\mathcal F f)(\xi) = \frac{1}{\sqrt{2 \pi}} \int_\R f(x) e^{- i x \xi} \dd x
\end{equation}
denote its Fourier transform, extended as usual to a unitary operator on $L^2(\R)$. The Hermite functions are eigenfunctions of this operator, with
\begin{equation}\label{e:hermitefourier}
\mathcal F h_n = (-i)^n h_n .
\end{equation}
We also recall that $h_{2m + 1}(0) = 0$ and
\begin{equation}\label{e:hnzero}
h_{2m}(0) = (-1)^m \pi^{-1/4} \frac{\sqrt{(2m)!}}{2^m m!}
\end{equation}
for all $m \ge 0$. Evaluating \eqref{e:hermitefourier} at $\xi = 0$, we have $\int_\R h_{2m + 1} = 0$ and
\begin{equation}\label{e:hnintegral}
\int_\R h_{2m}(x) \dd x = \sqrt{2 \pi} \, (-1)^m h_{2m}(0) = \sqrt 2 \, \pi^{1/4} \frac{\sqrt{(2m)!}}{2^m m!} .
\end{equation}

We set $V_0 = \{0\}$. For every integer $N \ge 1$, we let $V_N$ denote the span of $h_0, \dots, h_{N - 1}$, and we define
\begin{equation}\label{e:KNdef}
K_N(x, y) = \sum_{n = 0}^{N - 1} h_n(x) h_n(y) .
\end{equation}
We also let $K_N$ denote the integral operator with kernel $K_N(x, y)$. This operator is the orthogonal projection of $L^2(\R)$ onto $V_N$. For every bounded measurable $f$, we define $K_N f$ by the same formula. Then $K_N f \in V_N$. The kernel satisfies the Christoffel--Darboux formula
\begin{equation}\label{e:CD}
K_N(x, y) = \sqrt{\frac{N}{2}} \, \frac{h_N(x) h_{N - 1}(y) - h_{N - 1}(x) h_N(y)}{x - y} , \qquad x \neq y ,
\end{equation}
which follows from the first identity in \eqref{e:recurrence}. Further, for $x \in \R$, we have $K_N(x, x) = \sum_{n < N} h_n(x)^2$, and the Cauchy--Schwarz inequality gives
\begin{equation}\label{e:KCS}
|K_N(x, y)| \le K_N(x, x)^{1/2} K_N(y, y)^{1/2} , \qquad |f(x)|^2 \le K_N(x, x) \| f \|_2^2 \quad \text{for } f \in V_N .
\end{equation}

We will need a crude bound on Hermite functions far outside the spectrum.

\begin{lemma}\label{l:hermitetail}
For all integers $N \ge 1$ and $0 \le n \le N$, and all $x \in \R$ such that $|x| \ge 8 \sqrt N$, we have $h_n(x)^2 \le e^{-x^2/4}$.
\end{lemma}

\begin{proof}
Let $P_n$ denote the Hermite polynomial of degree $n$, normalized so that
\begin{equation}
h_n(x) = \frac{P_n(x) e^{-x^2/2}}{(2^n n! \sqrt \pi)^{1/2}} .
\end{equation}
These polynomials have the generating function (see \cite{Szego1975})
\begin{equation}
\sum_{n \ge 0} P_n(x) z^n / n! = e^{2 x z - z^2} .
\end{equation}
By Cauchy's estimate on the circle $|z| = \sqrt N$, we have
\begin{equation}
|P_n(x)| \le n! \, N^{-n/2} e^{2 |x| \sqrt N + N} .
\end{equation}
It follows that
\begin{equation}
h_n(x)^2 = \frac{P_n(x)^2 e^{-x^2}}{2^n n! \sqrt \pi} \le \frac{n!}{N^n} e^{4 |x| \sqrt N + 2N - x^2} \le e^{4 |x| \sqrt N + 2N - x^2} .
\end{equation}
In the last inequality, we used
\begin{equation}
n! \le n^n \le N^n
\end{equation}
for $1 \le n \le N$. The same bound holds for $n = 0$ by direct inspection. Finally, when $|x| \ge 8 \sqrt N$, we have $4 |x| \sqrt N \le x^2 / 2$ and $2N \le x^2/32$, so the exponent on the right side is bounded above by $- x^2 / 4$.
\end{proof}

\section{The GOE in Hermite coordinates}\label{s:hermitecoordinates}

Recall that $H_N$ denotes an $N \times N$ GOE matrix, normalized as in \eqref{e:goedensity}, with eigenvalues $\lambda_1 < \dots < \lambda_N$. We will work with the rescaled eigenvalues $\sqrt{N/2} \, \lambda_i$. By \eqref{e:goedensity}, the vector $(\sqrt{N/2} \, \lambda_1, \dots, \sqrt{N/2} \, \lambda_N)$ has the density
\begin{equation}\label{e:goehermite}
\frac{1}{\widetilde Z_N} \prod_{1 \le i < j \le N} |x_j - x_i| \prod_{i = 1}^N e^{- x_i^2/2}
\end{equation}
on $\{ x_1 < \dots < x_N \}$, where $\widetilde Z_N$ is a normalizing constant. We call the variable
\begin{equation}\label{e:hermitecoordinates}
x = \sqrt{\frac N2} \, \lambda
\end{equation}
the \emph{Hermite coordinate}, and the variable $\lambda$ the \emph{eigenvalue coordinate}. In Hermite coordinates, the semicircle law is supported on $[-\sqrt{2N}, \sqrt{2N}]$, and the expected number of points per unit length near $x_0$ is approximately $\pi^{-1} \sqrt{2N - x_0^2}$.

\begin{definition}\label{d:holeprob}
For a measurable set $J \subset \R$ of finite measure, we let $K_J$ denote the integral operator on $L^2(J)$ with kernel $K_N(x, y)$, $x, y \in J$, and we define
\begin{equation}\label{e:PDdef}
\Pgoe_N(J) = \Prob\Big( \sqrt{\frac N2} \, \lambda_i \notin J \text{ for all } i \in \{1, \dots, N\} \Big) , \qquad \Dgue_N(J) = \det(\Id - K_J) .
\end{equation}
We call $\Pgoe_N(J)$ the \emph{GOE hole probability} of $J$.
\end{definition}

The operator $K_J$ is positive and trace class, with trace $\int_J K_N(x, x) \dd x < \infty$, since $x \mapsto K_N(x, x)$ is bounded. A nonzero element of $V_N$ cannot vanish on the complement of a set of finite measure, which implies that $\| K_J \| < 1$. Hence $\Dgue_N(J)$ is a well-defined Fredholm determinant in $(0, 1]$. It is the probability that the GUE, with eigenvalue density proportional to $\prod_{i < j} |x_j - x_i|^2 \prod_i e^{-x_i^2}$, has no eigenvalue in $J$ (see, for instance, \cite{AndersonGuionnetZeitouni2010}), but we will not use this interpretation. Expanding $K_N$ in the basis $(h_n)_{n < N}$, we also have
\begin{equation}\label{e:Dfinite}
\Dgue_N(J) = \det\big( \1_{m = n} - \ip{h_m}{\1_J h_n} \big)_{m, n = 0}^{N - 1} .
\end{equation}
Finally, for every measurable set $A \subset \R$ of finite measure, we have $E_{1, N}(A) = \Pgoe_N( \sqrt{N/2} \, A)$, where we recall that $E_{1, N}(A)$ is the hole probability defined in \eqref{e:E1def}.

\section{Top modes and exact identities}\label{s:exactidentities}

We now define the functions that measure how the GOE differs from the GUE. For every integer $N \ge 2$, we define the \emph{top modes}
\begin{equation}\label{e:topmodes}
\varphi_N = \Big( \frac N2 \Big)^{1/4} h_N , \qquad \psi_N = \Big( \frac N2 \Big)^{1/4} h_{N - 1} .
\end{equation}
With this normalization, $\varphi_N(x) \psi_N(y) = \sqrt{N/2} \, h_N(x) h_{N - 1}(y)$, which is the factor appearing in \eqref{e:CD}. We also define the constant $c_N$ and the function $\omega_N$ by
\begin{equation}\label{e:cNomegadef}
c_N = \begin{cases} \big( \int_\R \psi_N \big)^{-1} & \text{if } N \text{ is odd}, \\ 0 & \text{if } N \text{ is even}, \end{cases} \qquad \omega_N = \eps \varphi_N + c_N ,
\end{equation}
and the function
\begin{equation}\label{e:pNdef}
p_N(y) = \int_\R K_N(x, y) \dd x = (K_N \1_\R)(y) .
\end{equation}
For odd $N$, the integer $N - 1$ is even, so $\int \psi_N \neq 0$ by \eqref{e:hnintegral}, and $c_N$ is well defined. Note that $p_N \in V_N$.

\begin{lemma}\label{l:derivative}
For all $N \ge 2$ and $x, y \in \R$, we have
\begin{equation}\label{e:derivativeidentity}
\partial_x K_N(x, y) + \partial_y K_N(x, y) = - \varphi_N(x) \psi_N(y) - \psi_N(x) \varphi_N(y) .
\end{equation}
\end{lemma}

\begin{proof}
By the second identity in \eqref{e:recurrence}, we have
\begin{equation}
\sum_{n = 0}^{N - 1} h_n'(x) h_n(y) = \sum_{n = 1}^{N - 1} \sqrt{\frac n2} \, h_{n - 1}(x) h_n(y) - \sum_{n = 1}^{N} \sqrt{\frac{n}{2}} \, h_{n}(x) h_{n - 1}(y) ,
\end{equation}
where we shifted the index in the second sum. We add the same identity with $x$ and $y$ interchanged. Then all terms with $n \le N - 1$ cancel, and the remaining terms with $n = N$ give
\begin{equation}
- \sqrt{N/2} \, \big( h_N(x) h_{N - 1}(y) + h_{N - 1}(x) h_N(y) \big) ,
\end{equation}
which is the right side of \eqref{e:derivativeidentity}.
\end{proof}

\begin{lemma}\label{l:pN}
For all $N \ge 2$, we have
\begin{equation}\label{e:pNderivative}
p_N' = - \Big( \int_\R \varphi_N \Big) \psi_N - \Big( \int_\R \psi_N \Big) \varphi_N
\end{equation}
and
\begin{equation}\label{e:pNzero}
p_N(0) = \sqrt 2 \sum_{0 \le m \le (N - 1)/2} (-1)^m \binom{2m}{m} 4^{-m} , \qquad |p_N(0) - 1| \le 2 N^{-1/2} .
\end{equation}
Moreover, if $N$ is even, then $\int \psi_N = 0$ and $1 \le \int \varphi_N \le 2$, and if $N$ is odd, then $\int \varphi_N = 0$ and $1 \le \int \psi_N \le 2$. In particular, $c_N \in [1/2, 1]$ when $N$ is odd.
\end{lemma}

\begin{proof}
Integrating \eqref{e:derivativeidentity} in $x$ over $\R$, and using the fact that
\begin{equation}
\int_\R \partial_x K_N(x, y) \dd x = 0 ,
\end{equation}
we obtain \eqref{e:pNderivative}.

Next, since $h_n(0) = 0$ for odd $n$, we have
\begin{equation}
p_N(0) = \sum_{2m < N} h_{2m}(0) \int h_{2m} .
\end{equation}
Inserting \eqref{e:hnzero} and \eqref{e:hnintegral} into this identity, we obtain the formula in \eqref{e:pNzero}.

We now turn to the bound. Set
\begin{equation}
\varpi_m = \binom{2m}{m} 4^{-m} .
\end{equation}
An elementary induction using $\varpi_{m + 1} = \varpi_m (2m + 1)/(2m + 2)$ shows that
\begin{equation}\label{e:betabounds}
\frac{1}{2 \sqrt m} \le \varpi_m \le \frac{1}{\sqrt{2 m + 1}} , \qquad m \ge 1 .
\end{equation}
In particular, $(\varpi_m)_{m \ge 0}$ decreases to $0$, so the series $\sum_{m \ge 0} (-1)^m \varpi_m$ converges. By Abel's theorem applied to the expansion
\begin{equation}
(1 - 4z)^{-1/2} = \sum_{m \ge 0} \varpi_m (4z)^m
\end{equation}
at $z = -1/4$, its value is $2^{-1/2}$. The alternating series bound then gives $|p_N(0) - 1| \le \sqrt 2 \, \varpi_{M + 1}$ with $M = \lfloor (N - 1)/2 \rfloor$, and \eqref{e:betabounds} implies that
\begin{equation}
\sqrt 2 \, \varpi_{M + 1} \le \sqrt 2 (2M + 3)^{-1/2} \le 2 N^{-1/2} .
\end{equation}

Finally, we have
\begin{equation}
\int h_n = 0
\end{equation}
for odd $n$. When $N = 2m$ is even, \eqref{e:hnintegral} gives
\begin{equation}
\int \varphi_N = m^{1/4} \sqrt 2 \, \pi^{1/4} \varpi_m^{1/2} ,
\end{equation}
and \eqref{e:betabounds} shows that this number belongs to $[\pi^{1/4}, 2^{1/4} \pi^{1/4}] \subset [1, 2]$. The same computation with $(N/2)^{1/4} = (m + 1/2)^{1/4}$ shows that $\int \psi_N \in [1, 2]$ when $N = 2m + 1$ is odd.
\end{proof}

The next lemma records which antiderivatives of Hermite functions lie in $V_N$.

\begin{lemma}\label{l:antiderivatives}
Let $n \ge 0$. Then the derivative maps $V_n$ onto $\{ f \in V_{n + 1} : \int_\R f = 0 \}$. Consequently, the following statements hold.
\begin{enumerate}[label=(\alph*)]
\item If $n$ is odd, then $\eps h_n \in V_n$.
\item If $N$ is even, then $K_N(\eps h_N) = 0$.
\item If $N$ is odd, then $\eps h_N \in V_N$ and $K_N(\eps h_{N - 1}) = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{e:recurrence}, the derivative maps $V_n$ into $V_{n + 1}$. The image consists of functions with zero integral, and the derivative is injective on $V_n$, so the image has dimension $n$. The space $\{ f \in V_{n + 1} : \int f = 0 \}$ also has dimension $n$, since $\int h_0 \neq 0$. Hence the image is all of this space, which is the first claim.

To prove (a), suppose that $n$ is odd. Then $h_n \in V_{n + 1}$ and $\int h_n = 0$, so the first claim gives $h_n = g'$ for some $g \in V_n$. The functions $g$ and $\eps h_n$ vanish at infinity and have derivative $h_n$, so they are equal, and (a) follows.

We now prove (b) and (c), using the identity $\ip{h_m}{\eps f} = - \ip{\eps h_m}{f}$. Let $m < N$. For odd $m$, (a) implies that $\eps h_m \in V_m$, so $\eps h_m$ is orthogonal to $h_N$ and $h_{N - 1}$ when $m \le N - 2$. For even $m$, the function $\eps h_m$ is odd.

Suppose first that $N$ is even. When $m < N$ is odd, we have $m \le N - 1$, so $\ip{\eps h_m}{h_N} = 0$. When $m$ is even, the function $\eps h_m \, h_N$ is odd, so again $\ip{\eps h_m}{h_N} = 0$. We conclude that $K_N (\eps h_N) = 0$, which is (b).

Finally, suppose that $N$ is odd. Then $\eps h_N \in V_N$ by (a). The same parity argument applied to $h_{N - 1}$, which is even, gives $\ip{\eps h_m}{h_{N - 1}} = 0$ for all $m < N$. This proves (c).
\end{proof}

The following lemma contains the cancellation between the two terms in $\omega_N$ for odd $N$, which is the main reason for the definition \eqref{e:cNomegadef}.

\begin{lemma}\label{l:parity}
Let $N \ge 2$.
\begin{enumerate}[label=(\alph*)]
\item If $N$ is even, then $\eps \psi_N = - p_N / \int \varphi_N$ and $\omega_N = \eps \varphi_N$.
\item If $N$ is odd, then $\eps \varphi_N = - c_N p_N$, and therefore $\omega_N = c_N (1 - p_N)$.
\item In both cases, $K_N \omega_N = 0$, $\ip{\psi_N}{\omega_N} = 0$, and $\ip{\psi_N}{\eps \varphi_N} = - c_N \int \psi_N$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose first that $N$ is even. By \zcref{l:pN}, we have
\begin{equation}
p_N' = - (\int \varphi_N) \psi_N ,
\end{equation}
so the derivative of $\eps \psi_N + p_N / \int \varphi_N$ vanishes. As $y \to \infty$, we have $p_N(y) \to 0$, since $p_N \in V_N$, and \eqref{e:epslimits} gives
\begin{equation}
(\eps \psi_N)(y) \to (1/2) \int \psi_N = 0 .
\end{equation}
Therefore,
\begin{equation}
\eps \psi_N + p_N / \int \varphi_N = 0 ,
\end{equation}
and (a) follows, since $c_N = 0$.

Next, suppose that $N$ is odd. Then \zcref{l:pN} gives $p_N' = - c_N^{-1} \varphi_N$, so the derivative of $\eps \varphi_N + c_N p_N$ vanishes. As $y \to \infty$, we have $p_N(y) \to 0$ and
\begin{equation}
(\eps \varphi_N)(y) \to (1/2) \int \varphi_N = 0 ,
\end{equation}
which gives (b).

We now prove (c). When $N$ is even, \zcref{l:antiderivatives}(b) implies that
\begin{equation}
K_N \omega_N = K_N \eps \varphi_N = 0 .
\end{equation}
For odd $N$, we have
\begin{equation}
p_N = K_N \1_\R \in V_N ,
\end{equation}
so $K_N p_N = p_N$, and therefore
\begin{equation}
K_N \omega_N = c_N (p_N - K_N p_N) = 0 .
\end{equation}
Since $\psi_N \in V_N$ and $\omega_N$ is bounded, we find
\begin{equation}
\ip{\psi_N}{\omega_N} = \ip{K_N \psi_N}{\omega_N} = \ip{\psi_N}{K_N \omega_N} = 0 .
\end{equation}
Finally, we have
\begin{equation}
\ip{\psi_N}{\eps \varphi_N} = \ip{\psi_N}{\omega_N} - c_N \int \psi_N = - c_N \int \psi_N .
\end{equation}
\end{proof}

Observe that for odd $N$, \zcref{l:parity}(b) and \zcref{l:pN} show that $\eps \varphi_N$ is close to the constant $-c_N$ wherever $p_N$ is close to $1$. We will see in \zcref{s:bulk} that this holds in the bulk of the spectrum, so that $\omega_N$ is small there, although the two terms in its definition are of order one.

The last identity of this section concerns the sign function. It shows that, up to the product $(\eps \varphi_N)(\eps \psi_N)$, the projection $K_N$ applied to a step function only involves the kernel between the jump and the point of evaluation.

\begin{lemma}\label{l:signkernel}
For all $N \ge 2$ and $y \in \R$, we have
\begin{equation}\label{e:signdiagonal}
\frac12 \int_\R \sgn(x - y) K_N(x, y) \dd x = (\eps \varphi_N)(y) \, (\eps \psi_N)(y) .
\end{equation}
Consequently, for all $t, y \in \R$, we have
\begin{equation}\label{e:Kstep}
(K_N \eps_t)(y) = (\eps \varphi_N)(y) \, (\eps \psi_N)(y) + \int_t^y K_N(x, y) \dd x ,
\end{equation}
where the integral is oriented, so that $\int_t^y = - \int_y^t$ when $y < t$.
\end{lemma}

\begin{proof}
Let $G(y)$ denote the left side of \eqref{e:signdiagonal}. Then
\begin{equation}
2 G(y) = \int_y^\infty K_N(x, y) \dd x - \int_{-\infty}^y K_N(x, y) \dd x .
\end{equation}
Differentiating this identity, we have
\begin{equation}
G'(y) = - K_N(y, y) + \frac12 \int_\R \sgn(x - y) \, \partial_y K_N(x, y) \dd x .
\end{equation}
We now insert \eqref{e:derivativeidentity} into the integral. Integrating over $(y, \infty)$ and $(-\infty, y)$ separately, we see that the term with $-\partial_x K_N(x, y)$ gives $K_N(y, y)$. The remaining terms give
\begin{equation}
- \frac12 \int_\R \sgn(x - y) \big( \varphi_N(x) \psi_N(y) + \psi_N(x) \varphi_N(y) \big) \dd x = \psi_N(y) (\eps \varphi_N)(y) + \varphi_N(y) (\eps \psi_N)(y) ,
\end{equation}
where we used
\begin{equation}
\int \sgn(x - y) f(x) \dd x = - 2 (\eps f)(y) .
\end{equation}
Therefore, $G'(y) = \big( (\eps \varphi_N) (\eps \psi_N) \big)'(y)$. As $y \to \infty$, we have $G(y) \to 0$ and
\begin{equation}
(\eps \varphi_N)(y) (\eps \psi_N)(y) \to (1/4) \int \varphi_N \int \psi_N = 0 ,
\end{equation}
since one of the two integrals vanishes by \zcref{l:pN}. This completes the proof of \eqref{e:signdiagonal}.

We now prove \eqref{e:Kstep}, whose two sides are continuously differentiable in $t$, with derivative $-K_N(t, y)$ by the symmetry of $K_N$. For $t = y$, the left side reduces to $G(y)$ and the right side to $(\eps \varphi_N)(y) (\eps \psi_N)(y)$, so \eqref{e:Kstep} follows from \eqref{e:signdiagonal}.
\end{proof}

\chapter{An exact formula for the hole probability}\label{s:exact}

In this section, we express $\Pgoe_N(J)^2$ as $\Dgue_N(J)$ times the determinant of a matrix whose size depends only on the number of intervals in $J$. The identity holds for every $N \ge 2$ and every finite union of bounded intervals $J$. For even $N$, an identity of this type was obtained by Tracy and Widom in \cite[(33)]{TracyWidom1996}, who manipulated Fredholm determinants of operators with matrix kernels. They gave a detailed justification of these manipulations for the sine kernel in \cite[Section~VIII]{TracyWidom1996}. Our derivation is different. It starts from de Bruijn's integration formula and uses only finite-dimensional linear algebra, so no regularization of the sign kernel is required. It treats $N$ of either parity and pairs the two endpoints of each interval from the start, which produces a matrix whose size is the number of intervals plus two, instead of twice the number of intervals plus one.

\section{Statement}

Throughout this section, we fix $N \ge 2$, an integer $r \ge 1$, and real numbers $a_1 < b_1 < a_2 < b_2 < \dots < a_r < b_r$. We set
\begin{equation}\label{e:Jdef}
J_j = (a_j, b_j) , \qquad J = \bigcup_{j = 1}^r J_j .
\end{equation}
For $1 \le j \le r$, we define the functions
\begin{equation}\label{e:kwdef}
k_j = K_N(\cdot, b_j) - K_N(\cdot, a_j) , \qquad w_j = \1_{J^c} \eps_{a_j} .
\end{equation}
Observe that $k_j \in V_N$ and $\ip{k_j}{f} = f(b_j) - f(a_j)$ for all $f \in V_N$. Further, since $\sgn(x - a_j) = \sgn(x - b_j)$ for $x \notin [a_j, b_j]$, we have $w_j = \1_{J^c} \eps_{b_j}$ almost everywhere. The function $w_j$ vanishes on $J$ and takes the value $-1/2$ on $J^c \cap (-\infty, a_j)$ and the value $1/2$ on $J^c \cap (b_j, \infty)$. We also define the function
\begin{equation}\label{e:Y0def}
Y_N(J) = \1_{J^c} \big( \omega_N - \eps(\1_J \varphi_N) \big) ,
\end{equation}
where we recall that $\omega_N$ was defined in \eqref{e:cNomegadef}, and the operator $T_N(J)$ on $V_N$ by
\begin{equation}\label{e:TNdef}
T_N(J) = \Id - K_N \1_J - \sum_{j = 1}^r k_j \otimes w_j + \psi_N \otimes Y_N(J) ,
\end{equation}
where $K_N \1_J$ denotes the operator $f \mapsto K_N(\1_J f)$, and the rank-one operators were defined in \eqref{e:tensordef}. Finally, we define
\begin{equation}\label{e:borderdef}
\begin{gathered}
X^\sharp_N(J) = - \frac12 \sum_{j = 1}^r k_j - \frac12 \Big( \int_J \varphi_N \Big) \psi_N , \qquad d_N(J) = 1 - c_N \int_J \psi_N , \\
Y^\sharp_N(J) = - 2 c_N \big( \1_J \eps \psi_N + \1_{J^c} \eps(\1_J \psi_N) \big) .
\end{gathered}
\end{equation}
Note that $X^\sharp_N(J) \in V_N$, and that $Y^\sharp_N(J)$ is bounded. For even $N$, we have $c_N = 0$, so $Y^\sharp_N(J) = 0$ and $d_N(J) = 1$.

\begin{proposition}\label{p:exact}
Let $\mathbb T_N(J)$ denote the operator on $V_N \oplus \R$ defined by
\begin{equation}\label{e:bigTdef}
\mathbb T_N(J) (f, a) = \big( T_N(J) f + a \, X^\sharp_N(J) , \ \ip{Y^\sharp_N(J)}{f} + a \, d_N(J) \big) .
\end{equation}
Then
\begin{equation}\label{e:exact}
\Pgoe_N(J)^2 = \det \mathbb T_N(J) .
\end{equation}
In particular, if $N$ is even, then $\Pgoe_N(J)^2 = \det T_N(J)$.
\end{proposition}

To state the consequence of \zcref{p:exact} that we will use, we write
\begin{equation}\label{e:QJdef}
Q_N(J) = \Id - K_N \1_J ,
\end{equation}
viewed as an operator on $V_N$. In the basis $(h_n)_{n < N}$, the matrix of this operator is the matrix in \eqref{e:Dfinite}, so $\det Q_N(J) = \Dgue_N(J) > 0$. In particular, $Q_N(J)$ is invertible. We define $X_0, \dots, X_r \in V_N$ and bounded functions $Y_0, \dots, Y_r$ by
\begin{equation}\label{e:XYdef}
X_0 = - \psi_N , \qquad X_j = k_j , \qquad Y_0 = Y_N(J) , \qquad Y_j = w_j , \qquad 1 \le j \le r ,
\end{equation}
so that $T_N(J) = Q_N(J) - \sum_{\alpha = 0}^r X_\alpha \otimes Y_\alpha$. We index the rows and columns of the following matrices by $\{0, 1, \dots, r\}$ and $\{0, 1, \dots, r + 1\}$, respectively.

\begin{definition}\label{d:Msharp}
We define the $(r + 1) \times (r + 1)$ matrix $\Mmat_N(J)$ and the $(r + 2) \times (r + 2)$ matrix $\Mmat_N^\sharp(J)$ by
\begin{equation}\label{e:Mdef}
\Mmat_N(J)_{\alpha \beta} = \1_{\alpha = \beta} - \ip{Y_\alpha}{Q_N(J)^{-1} X_\beta} , \qquad 0 \le \alpha, \beta \le r ,
\end{equation}
and
\begin{equation}\label{e:Msharpdef}
\Mmat_N^\sharp(J) = \begin{pmatrix} \Mmat_N(J) & v_N(J) \\ z_N(J)^{\mathsf T} & d_N(J) \end{pmatrix} ,
\end{equation}
where $v_N(J), z_N(J) \in \R^{r + 1}$ have the entries
\begin{equation}\label{e:vzdef}
v_N(J)_0 = \frac12 \int_J \varphi_N , \qquad v_N(J)_j = - \frac12 , \qquad z_N(J)_\beta = \ip{Y^\sharp_N(J)}{Q_N(J)^{-1} X_\beta} ,
\end{equation}
for $1 \le j \le r$ and $0 \le \beta \le r$.
\end{definition}

\begin{corollary}\label{c:exact}
For all $N \ge 2$ and $J$ as in \eqref{e:Jdef}, we have
\begin{equation}\label{e:exactmatrix}
\Pgoe_N(J)^2 = \Dgue_N(J) \det \Mmat_N^\sharp(J) .
\end{equation}
If $N$ is even, then $z_N(J) = 0$ and $d_N(J) = 1$, so $\det \Mmat_N^\sharp(J) = \det \Mmat_N(J)$.
\end{corollary}

\begin{proof}
We write $Q = Q_N(J)$ and $\widetilde X_\alpha = Q^{-1} X_\alpha$. By \eqref{e:borderdef} and \eqref{e:vzdef}, we have
\begin{equation}
X^\sharp_N(J) = \sum_{\alpha} v_N(J)_\alpha X_\alpha .
\end{equation}
Therefore, $\mathbb T_N(J) = (Q \oplus 1) \, \mathbb T'$, where
\begin{equation}
\mathbb T' (f, a) = \Big( f - \sum_{\alpha = 0}^r \widetilde X_\alpha \big( \ip{Y_\alpha}{f} - a \, v_N(J)_\alpha \big) , \ a + \ip{Y^\sharp_N(J)}{f} + a (d_N(J) - 1) \Big) .
\end{equation}

We now write $\mathbb T'$ as the identity minus a sum of $r + 2$ rank-one operators. Set $U_\beta = (\widetilde X_\beta, 0)$ for $\beta \le r$ and $U_{r + 1} = (0, 1)$. We define
\begin{equation}
\Phi_\alpha (f, a) = \ip{Y_\alpha}{f} - a \, v_N(J)_\alpha
\end{equation}
for $\alpha \le r$ and
\begin{equation}
\Phi_{r + 1}(f, a) = - \ip{Y^\sharp_N(J)}{f} - a (d_N(J) - 1) ,
\end{equation}
and we let $U \otimes \Phi$ denote the operator $u \mapsto \Phi(u) U$. Then
\begin{equation}
\mathbb T' = \Id - \sum_{\alpha = 0}^{r} (\widetilde X_\alpha, 0) \otimes \Phi_\alpha - (0, 1) \otimes \Phi_{r + 1} ,
\end{equation}
so Sylvester's determinant identity implies that $\det \mathbb T'$ is the determinant of the $(r + 2) \times (r + 2)$ matrix with entries $\1_{\alpha = \beta} - \Phi_\alpha(U_\beta)$. Comparing entries, we see that this matrix coincides with $\Mmat^\sharp_N(J)$. Since $\det(Q \oplus 1) = \Dgue_N(J)$, \zcref{p:exact} now gives \eqref{e:exactmatrix}. The last claim follows from $c_N = 0$ for even $N$.
\end{proof}

\section{De Bruijn's formula}

Let $A \subset \R$ be a measurable set. We define the skew-symmetric bilinear form
\begin{equation}\label{e:Omegadef}
\Omega_A(f, g) = \ip{\1_A f}{\eps(\1_A g)} , \qquad f, g \in V_{N + 1} ,
\end{equation}
and, for odd $N$, the skew-symmetric bilinear form on $V_N \oplus \R$ given by
\begin{equation}\label{e:Omegahatdef}
\widehat \Omega_A \big( (f, a), (g, b) \big) = \Omega_A(f, g) - \frac b2 \ip{\1_A}{f} + \frac a2 \ip{\1_A}{g} .
\end{equation}
With a slight abuse of notation, we also let $\Omega_A$ denote the matrix of $\Omega_A$ in the basis $(h_n)_{n < N}$ of $V_N$, and we let $\widehat \Omega_A$ denote the matrix of $\widehat \Omega_A$ in the basis of $V_N \oplus \R$ given by the vectors $(h_n, 0)$, $n < N$, and $(0, 1)$.

\begin{lemma}\label{l:deBruijn}
If $N$ is even, then $\det \Omega_\R \neq 0$ and $\Pgoe_N(J)^2 = \det \Omega_{J^c} / \det \Omega_\R$. If $N$ is odd, then $\det \widehat \Omega_\R \neq 0$ and $\Pgoe_N(J)^2 = \det \widehat \Omega_{J^c} / \det \widehat \Omega_\R$.
\end{lemma}

\begin{proof}
Since $h_n$ is a polynomial of degree $n$ times $e^{-x^2/2}$, there exists a constant $\varsigma_N \neq 0$ such that
\begin{equation}
\det( h_m(x_i) )_{m = 0, i = 1}^{N - 1, N} = \varsigma_N \prod_{i < j} (x_j - x_i) \prod_i e^{-x_i^2/2} .
\end{equation}
The product $\prod_{i < j} (x_j - x_i)$ is positive on $\{ x_1 < \dots < x_N \}$. Comparing with \eqref{e:goehermite}, we find that for every measurable $A$,
\begin{equation}
\Prob\Big( \sqrt{\frac N2} \, \lambda_i \in A \text{ for all } i \Big) = \frac{1}{\varsigma_N \widetilde Z_N} \int_{x_1 < \dots < x_N, \ x_i \in A} \det( h_m(x_i) ) \dd x_1 \cdots \dd x_N .
\end{equation}

For even $N$, de Bruijn's formula \cite{deBruijn1955} states that the integral on the right is the Pfaffian of the matrix with entries $\iint_{A \times A} \sgn(y - x) h_m(x) h_n(y) \dd x \dd y$. Observe that this entry equals $-2 \Omega_A(h_m, h_n)$. For odd $N$, the corresponding formula (see \cite[Theorem~6.1]{BaikRains2001} or \cite[(2.2)]{Sinclair2009}) states that the integral is the Pfaffian of the same matrix bordered by the column $( \int_A h_m )_{m < N}$, its negative transpose, and a zero. This bordered matrix coincides with $-2 \widehat \Omega_A$.

Taking $A = \R$ shows that the Pfaffian is nonzero in either case. Taking $A = J^c$, dividing by the case $A = \R$, and squaring, we obtain the claim, since the square of a Pfaffian is the determinant and the factors of $-2$ cancel.
\end{proof}

\section{The derivative trick}

To compute the determinants in \zcref{l:deBruijn}, we replace the first argument of $\Omega_A$ by derivatives. Here and below, we write $\partial f = f'$. The idea is that $\eps$ inverts the derivative, so that $\Omega_\R(\partial f, g) = - \ip{f}{g}$. However, $\partial f$ does not lie in $V_N$ in general, and its projection $K_N \partial f$ differs from $\partial f$ by a multiple of the top mode $h_N$. The following lemma carries out this computation for $A = \R$ and $A = J^c$. Recall from \eqref{e:Y0def} that $Y_N(J) = \1_{J^c}(\omega_N - \eps(\1_J \varphi_N))$.

\begin{lemma}\label{l:derivativetrick}
For all $f, g \in V_N$, we have
\begin{align}
\Omega_\R(K_N \partial f, g) &= - \ip{f}{g} - \ip{\psi_N}{f} \ip{\eps \varphi_N}{g} , \label{e:trickR} \\
\Omega_{J^c}(K_N \partial f, g) &= - \ip{f}{T_N(J) g} + c_N \ip{\psi_N}{f} \ip{\1_{J^c}}{g} . \label{e:trickJ}
\end{align}
\end{lemma}

\begin{proof}
By \eqref{e:recurrence}, we have $\partial f \in V_{N + 1}$ and
\begin{equation}
\ip{h_N}{\partial f} = - \ip{\partial h_N}{f} = - \sqrt{N/2} \, \ip{h_{N - 1}}{f} .
\end{equation}
Therefore,
\begin{equation}\label{e:KNpartial}
K_N \partial f = \partial f + \sqrt{\frac N2} \ip{h_{N - 1}}{f} h_N = \partial f + \ip{\psi_N}{f} \varphi_N .
\end{equation}
We first consider $A = \R$. Integrating by parts and using $\partial \eps g = g$, we find that
\begin{equation}
\Omega_\R(\partial f, g) = \ip{\partial f}{\eps g} = - \ip{f}{g} .
\end{equation}
Also, $\Omega_\R(\varphi_N, g) = - \ip{\eps \varphi_N}{g}$. Applying $\Omega_\R(\cdot, g)$ to \eqref{e:KNpartial} and inserting these identities, we obtain \eqref{e:trickR}.

We now consider $A = J^c$. We set
\begin{equation}
\Psi_g = \eps g - \1_{J^c} \eps(\1_{J^c} g) = \1_J \eps g + \1_{J^c} \eps(\1_J g) ,
\end{equation}
so that
\begin{equation}
\Omega_{J^c}(\partial f, g) = \ip{\partial f}{\eps g} - \ip{\partial f}{\Psi_g} = - \ip{f}{g} - \ip{\partial f}{\Psi_g} .
\end{equation}
The restriction of $\Psi_g$ to each interval $J_j$ extends continuously to the closure $\overline{J_j}$, and it has derivative $g$ on $J_j$. It is constant on each connected component of $J^c$, since $\eps(\1_J g)$ has derivative $\1_J g$, so its jumps occur only at the points $a_j$ and $b_j$. We have
\begin{equation}
\Psi_g(a_j^-) - \Psi_g(a_j^+) = (\eps(\1_J g))(a_j) - (\eps g)(a_j) = - (\eps(\1_{J^c} g))(a_j) = \ip{w_j}{g} ,
\end{equation}
where the last equality follows from $(\eps h)(t) = - \ip{\eps_t}{h}$ and $\1_{J^c} \eps_{a_j} = w_j$. In the same way, we find that
\begin{equation}
\Psi_g(b_j^-) - \Psi_g(b_j^+) = (\eps(\1_{J^c} g))(b_j) = - \ip{w_j}{g} ,
\end{equation}
where we used $\1_{J^c} \eps_{b_j} = w_j$ almost everywhere.

Integrating by parts on each interval where $\Psi_g$ is continuous, we find
\begin{equation}
\begin{split}
\ip{\partial f}{\Psi_g} & = \sum_{j = 1}^r \big( f(a_j) - f(b_j) \big) \ip{w_j}{g} - \ip{\1_J f}{g} \\
& = - \sum_{j = 1}^r \ip{f}{k_j} \ip{w_j}{g} - \ip{f}{K_N(\1_J g)} ,
\end{split}
\end{equation}
where in the last step we used $f \in V_N$. Further, the skew-symmetry of $\eps$ gives
\begin{equation}
\Omega_{J^c}(\varphi_N, g) = - \ip{\1_{J^c} \eps(\1_{J^c} \varphi_N)}{g} = - \ip{Y_N(J)}{g} + c_N \ip{\1_{J^c}}{g} ,
\end{equation}
where we used
\begin{equation}
\eps(\1_{J^c} \varphi_N) = \eps \varphi_N - \eps(\1_J \varphi_N) = \omega_N - c_N - \eps(\1_J \varphi_N) .
\end{equation}
Applying $\Omega_{J^c}(\cdot, g)$ to \eqref{e:KNpartial} and combining the identities above, we have
\begin{equation}
\begin{split}
\Omega_{J^c}(K_N \partial f, g) & = - \ip{f}{g} + \ip{f}{K_N(\1_J g)} + \sum_{j = 1}^r \ip{f}{k_j} \ip{w_j}{g} \\
& \quad - \ip{\psi_N}{f} \big( \ip{Y_N(J)}{g} - c_N \ip{\1_{J^c}}{g} \big) ,
\end{split}
\end{equation}
which is \eqref{e:trickJ} by the definition \eqref{e:TNdef}.
\end{proof}

\section{Proof of \texorpdfstring{\zcref{p:exact}}{Proposition 3.1}}

Let $B$ denote the $N \times N$ matrix with entries $B_{\ell m} = \ip{h_\ell}{\partial h_m}$. Then
\begin{equation}
K_N \partial h_m = \sum_\ell B_{\ell m} h_\ell ,
\end{equation}
so for every measurable $A$, the matrix with entries $\Omega_A(K_N \partial h_m, h_n)$ is given by $B^{\mathsf T} \Omega_A$.

Suppose first that $N$ is even. Then $c_N = 0$, and \zcref{l:derivativetrick} shows that the matrices $- B^{\mathsf T} \Omega_\R$ and $- B^{\mathsf T} \Omega_{J^c}$ are the matrices of the operators $\Id + \psi_N \otimes \eps \varphi_N$ and $T_N(J)$ in the basis $(h_n)_{n < N}$, respectively. The first operator has determinant $1 + \ip{\eps \varphi_N}{\psi_N} = 1$, by \zcref{l:parity}(c) with $c_N = 0$. In particular, $\det B \neq 0$, and \zcref{l:deBruijn} gives
\begin{equation}
\Pgoe_N(J)^2 = \frac{\det \Omega_{J^c}}{\det \Omega_\R} = \frac{\det(- B^{\mathsf T} \Omega_{J^c})}{\det(- B^{\mathsf T} \Omega_\R)} = \det T_N(J) .
\end{equation}

Suppose now that $N$ is odd, and set
\begin{equation}
\nu = 2 c_N (N/2)^{1/4} .
\end{equation}
We define the vectors
\begin{equation}
u_m = \big( K_N \partial h_m, \ - \nu \1_{m = N - 1} \big) , \quad 0 \le m < N , \qquad u_N = (\nu h_{N - 1}, 0) ,
\end{equation}
in $V_N \oplus \R$, and we set $e_n = (h_n, 0)$ for $n < N$ and $e_N = (0, 1)$. Let $\Gamma$ denote the matrix with
\begin{equation}
u_\alpha = \sum_\beta \Gamma_{\alpha \beta} e_\beta .
\end{equation}
Then the matrix with entries $- \widehat \Omega_A(u_\alpha, e_\beta)$ is given by $- \Gamma \widehat \Omega_A$. We now compute these entries for $A \in \{ \R, J^c \}$, using \zcref{l:derivativetrick} and the identity $\nu \1_{m = N - 1} / 2 = c_N \ip{\psi_N}{h_m}$.

We begin with the case $m, n < N$. Then \eqref{e:trickJ} gives
\begin{equation}
- \widehat \Omega_{J^c}(u_m, e_n) = - \Omega_{J^c}(K_N \partial h_m, h_n) + c_N \ip{\psi_N}{h_m} \ip{\1_{J^c}}{h_n} = \ip{h_m}{T_N(J) h_n} ,
\end{equation}
and in the same way, \eqref{e:trickR} gives $- \widehat \Omega_\R(u_m, e_n) = \ip{h_m}{(\Id + \psi_N \otimes \omega_N) h_n}$, where we used $\omega_N = \eps \varphi_N + c_N$.

Next, let $m < N$ and $n = N$. Then the definition \eqref{e:Omegahatdef} gives $- \widehat \Omega_A(u_m, e_N) = \ip{\1_A}{K_N \partial h_m} / 2$. When $A = \R$, this quantity equals
\begin{equation}
\ip{p_N}{\partial h_m} / 2 = - \ip{p_N'}{h_m} / 2 = 0 ,
\end{equation}
where we used \eqref{e:pNderivative}, $\int \varphi_N = 0$, and the orthogonality of $\varphi_N$ to $V_N$. When $A = J^c$, we combine the case $A = \R$ with \eqref{e:KNpartial} to obtain
\begin{equation}
\begin{split}
\frac12 \ip{\1_{J^c}}{K_N \partial h_m} & = - \frac12 \ip{\1_J}{\partial h_m + \ip{\psi_N}{h_m} \varphi_N} \\
& = - \frac12 \sum_{j = 1}^r \ip{k_j}{h_m} - \frac12 \ip{\psi_N}{h_m} \int_J \varphi_N = \ip{h_m}{X^\sharp_N(J)} .
\end{split}
\end{equation}

It remains to compute the entries with $\alpha = N$. For $n < N$, we have $- \widehat \Omega_A(u_N, e_n) = - \nu \, \Omega_A(h_{N - 1}, h_n)$. When $A = \R$, \zcref{l:antiderivatives}(c) implies that
\begin{equation}
\Omega_\R(h_{N - 1}, h_n) = - \ip{\eps h_{N - 1}}{h_n} = 0 ,
\end{equation}
so this entry vanishes. To treat $A = J^c$, we expand $\1_{J^c} = 1 - \1_J$ and use the skew-symmetry of $\eps$. This gives, for all $f, g \in V_N$,
\begin{equation}\label{e:OmegaJminusR}
\Omega_{J^c}(f, g) - \Omega_\R(f, g) = \ip{\1_J \eps f + \1_{J^c} \eps(\1_J f)}{g} .
\end{equation}
Taking $f = h_{N - 1}$ and using $\nu h_{N - 1} = 2 c_N \psi_N$, we find
\begin{equation}
- \widehat \Omega_{J^c}(u_N, e_n) = \ip{Y^\sharp_N(J)}{h_n} .
\end{equation}
Finally, we have
\begin{equation}
- \widehat \Omega_A(u_N, e_N) = (\nu/2) \ip{\1_A}{h_{N - 1}} = c_N \ip{\1_A}{\psi_N} ,
\end{equation}
which takes the value $1$ for $A = \R$ and the value $d_N(J)$ for $A = J^c$.

Combining these computations, we see that $- \Gamma \widehat \Omega_{J^c}$ is the matrix of $\mathbb T_N(J)$ in the basis $(e_\beta)$, and that $- \Gamma \widehat \Omega_\R$ is the matrix of $(\Id + \psi_N \otimes \omega_N) \oplus 1$, which has determinant $1 + \ip{\omega_N}{\psi_N} = 1$ by \zcref{l:parity}(c). In particular, $\det \Gamma \neq 0$, and \zcref{l:deBruijn} gives
\begin{equation}
\Pgoe_N(J)^2 = \frac{\det \widehat \Omega_{J^c}}{\det \widehat \Omega_\R} = \frac{\det(- \Gamma \widehat \Omega_{J^c})}{\det(- \Gamma \widehat \Omega_\R)} = \det \mathbb T_N(J) .
\end{equation}
This completes the proof. \qed

\chapter{Estimates in the bulk}\label{s:bulk}

In this section, we prove the asymptotic estimates for Hermite functions that we need. They all concern points in the bulk of the spectrum, and they follow from the Plancherel--Rotach asymptotics together with the identities of \zcref{s:exactidentities}. The main results are \zcref{l:localsine}, which compares the Hermite kernel with the sine kernel on growing windows, and \zcref{l:kernelintegral,c:gt}, which control integrals of the kernel against step functions.

For $\delta \in (0, 1/2]$, we define the \emph{bulk}
\begin{equation}\label{e:bulkdef}
\bulk_N(\delta) = \big[ - (1 - \delta) \sqrt{2N}, (1 - \delta) \sqrt{2N} \big] ,
\end{equation}
and for $x_0 \in \bulk_N(\delta)$ we define the \emph{local scale}
\begin{equation}\label{e:qdef}
\varrho_N(x_0) = \sqrt{2N - x_0^2} .
\end{equation}
Note that $\sqrt{2 \delta N} \le \varrho_N(x_0) \le \sqrt{2N}$ for $x_0 \in \bulk_N(\delta)$. We also define the \emph{sine kernel}
\begin{equation}\label{e:sinedef}
S(t) = \frac{\sin t}{\pi t} , \quad t \neq 0 , \qquad S(0) = \frac1\pi .
\end{equation}
Throughout this section, we fix $\delta \in (0, 1/2]$. The constants $C$, $c$, and $N_0$ depend only on $\delta$, and all statements hold for $N \ge N_0$.

\section{Plancherel--Rotach asymptotics}

For $n \ge 1$ and $|x| < \sqrt{2n + 1}$, we define $\theta_n(x) \in (0, \pi)$ by $x = \sqrt{2n + 1} \cos \theta_n(x)$, and we set
\begin{equation}\label{e:PRdef}
\begin{gathered}
\alpha_n(x) = \frac{2^{1/4}}{\sqrt \pi \, n^{1/4}} \big( \sin \theta_n(x) \big)^{-1/2} , \\
\Theta_n(x) = \Big( \frac n2 + \frac14 \Big) \big( \sin 2 \theta_n(x) - 2 \theta_n(x) \big) + \frac{3\pi}{4} .
\end{gathered}
\end{equation}

\begin{lemma}\label{l:PR}
There exists $C > 0$ such that for all integers $n$ with $|n - N| \le 2$ and all $x \in \bulk_N(\delta)$, we have
\begin{equation}\label{e:PR}
h_n(x) = \alpha_n(x) \big( \sin \Theta_n(x) + \rho_n(x) \big) , \qquad |\rho_n(x)| \le \frac{C}{N} .
\end{equation}
Moreover, the following estimates hold for such $n$ and $x$.
\begin{enumerate}[label=(\roman*)]
\item We have $\Theta_n'(x) = \sqrt{2n + 1 - x^2}$, $|\Theta_n''(x)| \le C$, and $|\theta_n'(x)| \le C N^{-1/2}$.
\item We have $C^{-1} N^{-1/4} \le \alpha_n(x) \le C N^{-1/4}$ and $|\alpha_n'(x)| \le C N^{-3/4}$.
\item The functions defined by $\mathfrak a = \alpha_{N - 1} / \alpha_N$ and $\vartheta = \Theta_{N - 1} - \Theta_N$ satisfy $|\mathfrak a(x) - 1| \le C / N$, $|\mathfrak a'(x)| \le C N^{-3/2}$, $|\vartheta(x) - \theta_N(x)| \le C / N$, and $|\vartheta'(x)| \le C N^{-1/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
When $N \ge N_0$, we have $|x| \le (1 - \delta/2) \sqrt{2n + 1}$ for $|n - N| \le 2$ and $x \in \bulk_N(\delta)$, so $\theta_n(x)$ belongs to a compact subset of $(0, \pi)$ depending only on $\delta$. The expansion \eqref{e:PR} is then the Plancherel--Rotach asymptotic formula \cite{PlancherelRotach1929} in the form of \cite[Theorem~8.22.9]{Szego1975}, multiplied by the normalizing factor $(2^n n! \sqrt \pi)^{-1/2}$ in \eqref{e:hndef}.

For (i), we have
\begin{equation}
\theta_n'(x) = - (2n + 1 - x^2)^{-1/2}
\end{equation}
and
\begin{equation}
\partial_\theta \big( ((2n + 1)/4)(\sin 2 \theta - 2 \theta) \big) = - (2n + 1) \sin^2 \theta .
\end{equation}
Therefore,
\begin{equation}
\Theta_n'(x) = \sqrt{2n + 1} \sin \theta_n(x) = \sqrt{2n + 1 - x^2} ,
\end{equation}
and
\begin{equation}
\Theta_n''(x) = - x (2n + 1 - x^2)^{-1/2} .
\end{equation}
These are bounded as claimed, since $2n + 1 - x^2 \ge c N$.

The bounds on $\alpha_n$ in (ii) follow from $\sin \theta_n(x) \in [c, 1]$. Further, we have
\begin{equation}
(\log \alpha_n)'(x) = x / (2 (2n + 1 - x^2)) ,
\end{equation}
which is bounded by $C N^{-1/2}$ in absolute value.

For (iii), the identity for $(\log \alpha_n)'$ gives
\begin{equation}
(\log \mathfrak a)' = x / (2 (2N - 1 - x^2)) - x / (2 (2N + 1 - x^2)) ,
\end{equation}
which is bounded by $C N^{-3/2}$ in absolute value. The bound on $\mathfrak a - 1$ follows from $(N/(N - 1))^{1/4} = 1 + O(N^{-1})$ and $\sin \theta_{N - 1}(x) / \sin \theta_N(x) = 1 + O(N^{-1})$. Next, we have
\begin{equation}
\vartheta' = \sqrt{2N - 1 - x^2} - \sqrt{2N + 1 - x^2} ,
\end{equation}
which is bounded by $C N^{-1/2}$ in absolute value.

Finally, we regard $n$ as a continuous variable. Differentiating \eqref{e:PRdef} in $n$ at fixed $x$, and using
\begin{equation}
\partial_n \theta_n(x) = \cos \theta_n(x) / ((2n + 1) \sin \theta_n(x)) ,
\end{equation}
we have
\begin{equation}
\partial_n \Theta_n(x) = \frac12 \big( \sin 2 \theta_n - 2 \theta_n \big) - (2n + 1) \sin^2 \theta_n \cdot \frac{\cos \theta_n}{(2n + 1) \sin \theta_n} = - \theta_n(x) .
\end{equation}
Integrating this identity, and using the bound $|\partial_n \theta_n(x)| \le C / N$ for $n \in [N - 1, N]$, we conclude that
\begin{equation}
\vartheta(x) = \int_{N - 1}^N \theta_t(x) \dd t = \theta_N(x) + O(N^{-1}) .
\end{equation}
\end{proof}

\begin{lemma}\label{l:pointwise}
For all $x, y \in \bulk_N(\delta)$, the following estimates hold.
\begin{enumerate}[label=(\alph*)]
\item We have $|h_n(x)| \le C N^{-1/4}$ for $|n - N| \le 2$. In particular, $|\varphi_N(x)| + |\psi_N(x)| \le C$.
\item We have $K_N(x, x) \le C \sqrt N$ and $K_{N + 1}(x, x) \le C \sqrt N$.
\item We have $|K_N(x, y)| \le C \sqrt N \, (1 + \sqrt N |x - y|)^{-1}$.
\item We have $|\partial_x K_N(x, y)| \le C N$.
\end{enumerate}
\end{lemma}

\begin{proof}
The bounds in (a) follow from \zcref{l:PR}. For (b), letting $y \to x$ in \eqref{e:CD} and using the second identity in \eqref{e:recurrence} for $h_N'$ and $h_{N - 1}'$, we find
\begin{equation}
\begin{split}
K_N(x, x) & = \frac N2 \big( h_{N - 1}(x)^2 + h_N(x)^2 \big) - \frac{\sqrt{N (N + 1)}}{2} h_{N + 1}(x) h_{N - 1}(x) \\
& \quad - \frac{\sqrt{N (N - 1)}}{2} h_{N - 2}(x) h_N(x) .
\end{split}
\end{equation}
By (a), each term on the right side is bounded by $C N \cdot N^{-1/2}$. The same argument with $N + 1$ in place of $N$ bounds $K_{N + 1}(x, x)$, since it only involves $h_n$ with $|n - N| \le 2$, which are covered by (a).

To prove (c), we first suppose that $|x - y| \ge N^{-1/2}$. Then \eqref{e:CD} and (a) give
\begin{equation}
|K_N(x, y)| \le C N^{1/2} \cdot N^{-1/2} \cdot |x - y|^{-1} ,
\end{equation}
which implies the claim. In the remaining case $|x - y| < N^{-1/2}$, the claim follows from \eqref{e:KCS} and (b).

For (d), we write
\begin{equation}
\partial_x K_N(x, y) = \sum_{n < N} h_n'(x) h_n(y) ,
\end{equation}
and the Cauchy--Schwarz inequality gives
\begin{equation}
|\partial_x K_N(x, y)| \le \Big( \sum_{n = 0}^{N - 1} h_n'(x)^2 \Big)^{1/2} K_N(y, y)^{1/2} .
\end{equation}
To bound the sum on the right side, we use \eqref{e:recurrence}, which gives
\begin{equation}
h_n'(x)^2 \le n \, h_{n - 1}(x)^2 + (n + 1) h_{n + 1}(x)^2 ,
\end{equation}
so the sum is bounded by
\begin{equation}
2N K_{N + 1}(x, x) \le C N^{3/2} ,
\end{equation}
where we used (b) in the last step. Using (b) again, we have
\begin{equation}
|\partial_x K_N(x, y)| \le C N^{3/4} N^{1/4} .
\end{equation}
\end{proof}

\section{The local sine kernel}

\begin{lemma}\label{l:localsine}
For all $x_0 \in \bulk_N(\delta)$ and all $u, v \in \R$ such that $|u|, |v| \le 2 N^{1/4}$, we have, setting $\varrho = \varrho_N(x_0)$,
\begin{equation}\label{e:localsine}
\Big| \frac{1}{\varrho} K_N\Big( x_0 + \frac{u}{\varrho} , x_0 + \frac{v}{\varrho} \Big) - S(u - v) \Big| \le C N^{-1/2} .
\end{equation}
\end{lemma}

\begin{proof}
Set $x = x_0 + u/\varrho$ and $y = x_0 + v/\varrho$, and define
\begin{equation}
\mathcal K(u, v) = \varrho^{-1} K_N(x, y) .
\end{equation}
Observe that
\begin{equation}
|x - x_0| + |y - x_0| \le C N^{-1/4} .
\end{equation}
Hence $x, y \in \bulk_N(\delta/2)$ when $N \ge N_0$, and we may apply \zcref{l:PR,l:pointwise} with $\delta / 2$ in place of $\delta$.

We first suppose that $|u - v| \ge N^{-1/2}$. Using \eqref{e:CD} and $x - y = (u - v)/\varrho$, we find
\begin{equation}\label{e:Kcalnum}
\mathcal K(u, v) = \sqrt{\frac N2} \, \frac{h_N(x) h_{N - 1}(y) - h_{N - 1}(x) h_N(y)}{u - v} .
\end{equation}
We insert \eqref{e:PR}. The terms involving $\rho_N$ or $\rho_{N - 1}$ contribute to $\mathcal K(u, v)$ at most
\begin{equation}
C N^{1/2} \cdot N^{-1/2} N^{-1} |u - v|^{-1} \le C N^{-1/2} .
\end{equation}
We set $z_1 = \Theta_N(x)$ and $z_2 = \Theta_N(y)$. In the notation of \zcref{l:PR}(iii), the remaining terms in the numerator equal
\begin{equation}
\alpha_N(x) \alpha_N(y) \Big( \mathfrak a(y) \sin z_1 \sin\big(z_2 + \vartheta(y)\big) - \mathfrak a(x) \sin \big( z_1 + \vartheta(x) \big) \sin z_2 \Big) .
\end{equation}

\zcref{l:PR}(iii) implies that
\begin{equation}
|\mathfrak a(y) - \mathfrak a(x)| \le C N^{-3/2} |x - y|
\end{equation}
and
\begin{equation}
|\vartheta(y) - \vartheta(x)| \le C N^{-1/2} |x - y| .
\end{equation}
Replacing $\mathfrak a(y)$ by $\mathfrak a(x)$ and $\vartheta(x)$ by $\vartheta(y)$ therefore changes the numerator by at most $C N^{-1} |x - y|$, and changes $\mathcal K(u, v)$ by at most
\begin{equation}
C N^{1/2} N^{-1} |x - y| / |u - v| = C N^{-1/2} \varrho^{-1} \le C N^{-1} .
\end{equation}
After these replacements, we use the identity
\begin{equation}
\sin z_1 \sin (z_2 + w) - \sin (z_1 + w) \sin z_2 = \sin w \sin (z_1 - z_2) , \qquad z_1, z_2, w \in \R ,
\end{equation}
with $w = \vartheta(y)$, and we find that
\begin{equation}\label{e:Kcalmain}
\mathcal K(u, v) = \sqrt{\frac N2} \, \alpha_N(x) \alpha_N(y) \, \mathfrak a(x) \sin \vartheta(y) \, \frac{\sin(z_1 - z_2)}{u - v} + O(N^{-1/2}) .
\end{equation}

We now evaluate the prefactor. It follows from \zcref{l:PR}(iii) and (i) that
\begin{equation}
\sin \vartheta(y) = \sin \theta_N(y) + O(N^{-1})
\end{equation}
and
\begin{equation}
\sin \theta_N(x) / \sin \theta_N(y) = 1 + O(N^{-3/4}) ,
\end{equation}
since $|x - y| \le C N^{-1/4}$. Using \eqref{e:PRdef}, we have
\begin{equation}
\begin{split}
\sqrt{\frac N2} \, \alpha_N(x) \alpha_N(y) \, \mathfrak a(x) \sin \vartheta(y) & = \frac1\pi \Big( \frac{\sin \theta_N(y)}{\sin \theta_N(x)} \Big)^{1/2} \big( 1 + O(N^{-1}) \big) \\
& = \frac1\pi \big( 1 + O(N^{-3/4}) \big) .
\end{split}
\end{equation}

Next, \zcref{l:PR}(i) and Taylor's theorem give
\begin{equation}
\begin{split}
z_1 - z_2 & = \Theta_N'(x_0)(x - y) + O\big( |x - y| ( |x - x_0| + |y - x_0| ) \big) \\
& = (u - v) \big( 1 + O(N^{-3/4}) \big) ,
\end{split}
\end{equation}
where we used the bound $|x - x_0| + |y - x_0| \le C N^{1/4} / \varrho$ and
\begin{equation}
\Theta_N'(x_0) = \sqrt{\varrho^2 + 1} = \varrho (1 + O(N^{-1})) .
\end{equation}
Using the inequality
\begin{equation}
|\sin(w (1 + w')) - \sin w| \le |w w'| ,
\end{equation}
which holds for all $w, w' \in \R$, we deduce that
\begin{equation}
\sin(z_1 - z_2) / (u - v) = \sin(u - v)/(u - v) + O(N^{-3/4}) .
\end{equation}
Inserting this estimate and the evaluation of the prefactor into \eqref{e:Kcalmain}, we obtain \eqref{e:localsine} when $|u - v| \ge N^{-1/2}$.

Now suppose that $|u - v| < N^{-1/2}$. Let $u' = v - \sgn(v) N^{-1/2}$ if $v \neq 0$, and $u' = N^{-1/2}$ if $v = 0$. Then $|u' - v| = N^{-1/2}$, $|u'| \le 2 N^{1/4}$, and $|u - u'| \le 2 N^{-1/2}$. By \zcref{l:pointwise}(d), we have
\begin{equation}
|\partial_u \mathcal K(u, v)| = \varrho^{-2} |\partial_x K_N(x, y)| \le C ,
\end{equation}
and $|S'| \le 1$. Therefore, by the case already treated,
\begin{equation}
| \mathcal K(u, v) - S(u - v) | \le | \mathcal K(u', v) - S(u' - v) | + (C + 1) |u - u'| \le C N^{-1/2} .
\end{equation}
This completes the proof.
\end{proof}

\section{Oscillatory integrals and global functions}

\begin{lemma}\label{l:oscillatory}
For $n \in \{N - 1, N\}$, all $a < b$ in $\bulk_N(\delta)$, and every continuously differentiable function $f$ on $[a, b]$, we have
\begin{equation}\label{e:oscillatory}
\Big| \int_a^b h_n(x) f(x) \dd x \Big| \le C N^{-3/4} \Big( \sup_{[a, b]} |f| + \int_a^b |f'(x)| \dd x \Big) + C N^{-5/4} \int_a^b |f(x)| \dd x .
\end{equation}
In particular, $\big| \int_a^b \varphi_N \big| + \big| \int_a^b \psi_N \big| \le C N^{-1/2}$.
\end{lemma}

\begin{proof}
By \eqref{e:PR}, the contribution of $\rho_n$ to the integral is at most
\begin{equation}
C N^{-1/4} N^{-1} \int_a^b |f| .
\end{equation}
To bound the main term, we integrate by parts using $\sin \Theta_n = - (\cos \Theta_n)' / \Theta_n'$, and we find
\begin{equation}
\int_a^b \alpha_n f \sin \Theta_n \dd x = \Big[ - \frac{\alpha_n f}{\Theta_n'} \cos \Theta_n \Big]_a^b + \int_a^b \cos \Theta_n \Big( \frac{\alpha_n}{\Theta_n'} \Big)' f \dd x + \int_a^b \cos \Theta_n \frac{\alpha_n}{\Theta_n'} f' \dd x .
\end{equation}
By \zcref{l:PR}, we have $|\alpha_n / \Theta_n'| \le C N^{-3/4}$ and $|(\alpha_n/\Theta_n')'| \le C N^{-5/4}$ on $\bulk_N(\delta)$. Together with the last display, these bounds imply \eqref{e:oscillatory}. The last claim follows by taking $f = 1$ and using $b - a \le C \sqrt N$ and $(N/2)^{1/4} \le N^{1/4}$.
\end{proof}

We now show that the global functions introduced in \zcref{s:exactidentities} are close to their limiting values in the bulk. Recall that $p_N$, $\omega_N$, and $c_N$ were defined in \eqref{e:cNomegadef} and \eqref{e:pNdef}.

\begin{lemma}\label{l:globalfunctions}
For all $y \in \bulk_N(\delta)$, the following estimates hold.
\begin{enumerate}[label=(\alph*)]
\item We have $|p_N(y) - 1| \le C N^{-1/2}$.
\item We have $|(\eps \varphi_N)(y)| + |(\eps \psi_N)(y)| \le C$ and $|(\eps \varphi_N)(y) \, (\eps \psi_N)(y)| \le C N^{-1/2}$. If $N$ is odd, then $|(\eps \psi_N)(y)| \le C N^{-1/2}$.
\item We have $|\omega_N(y)| \le C N^{-1/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
To prove (a), we use \eqref{e:pNderivative}, which gives
\begin{equation}
p_N(y) - p_N(0) = - \Big( \int_\R \varphi_N \Big) \int_0^y \psi_N(x) \dd x - \Big( \int_\R \psi_N \Big) \int_0^y \varphi_N(x) \dd x .
\end{equation}
\zcref{l:pN,l:oscillatory} show that the right side is bounded by $C N^{-1/2}$ in absolute value, since $[0, y] \subset \bulk_N(\delta)$. Recalling that $|p_N(0) - 1| \le 2 N^{-1/2}$, we obtain (a).

For (b), observe that $(\eps f)(0) = 0$ for every even integrable function $f$, so that
\begin{equation}
(\eps f)(y) = \int_0^y f .
\end{equation}
Suppose first that $N$ is even. Then $\varphi_N$ is even, and \zcref{l:oscillatory} implies that $|(\eps \varphi_N)(y)| \le C N^{-1/2}$. Further, \zcref{l:parity}(a), part (a), and $\int \varphi_N \ge 1$ give
\begin{equation}
|(\eps \psi_N)(y)| = p_N(y) / \int \varphi_N \le 2 .
\end{equation}
Now suppose that $N$ is odd. Then $\psi_N$ is even, so $|(\eps \psi_N)(y)| \le C N^{-1/2}$, while \zcref{l:parity}(b) gives
\begin{equation}
|(\eps \varphi_N)(y)| = c_N p_N(y) \le 2 .
\end{equation}
This proves (b).

It remains to prove (c). If $N$ is even, then $\omega_N = \eps \varphi_N$, which was bounded in the proof of (b). If $N$ is odd, then \zcref{l:parity}(b) gives $\omega_N = c_N(1 - p_N)$, and the claim follows from (a) and $c_N \le 1$.
\end{proof}

\section{Integrals of the kernel}

\begin{lemma}\label{l:kernelintegral}
For all $a, y \in \bulk_N(\delta)$ with $a < y$, the following estimates hold.
\begin{enumerate}[label=(\alph*)]
\item We have
\begin{equation}\label{e:kernelhalf}
\Big| \int_a^y K_N(x, y) \dd x - \frac12 \Big| \le \frac{C}{1 + \sqrt N (y - a)} + C N^{-1/4} .
\end{equation}
\item Set $\varrho = \varrho_N(y)$ and $T = \varrho (y - a)$. If $T \le 2 N^{1/4}$, then
\begin{equation}\label{e:kernellocal}
\Big| \int_a^y K_N(x, y) \dd x - \int_0^T S(t) \dd t \Big| \le C (1 + T) N^{-1/2} .
\end{equation}
\end{enumerate}
The same estimates hold for $\int_y^a K_N(x, y) \dd x$ when $a > y$, with $y - a$ replaced by $a - y$.
\end{lemma}

\begin{proof}
The last sentence of the lemma follows from the first two claims and the symmetry $K_N(-x, -y) = K_N(x, y)$, so we may suppose that $a < y$. For (b), the change of variables $x = y - t/\varrho$ gives
\begin{equation}
\int_a^y K_N(x, y) \dd x = \int_0^T \varrho^{-1} K_N(y - t/\varrho, y) \dd t ,
\end{equation}
and \zcref{l:localsine} with $x_0 = y$, $u = -t$, and $v = 0$ shows that the integrand is $S(t) + O(N^{-1/2})$, since $S$ is even. Integrating, we obtain (b).

For (a), suppose first that $T \le N^{1/4}$. We have
\begin{equation}\label{e:sinetail}
\Big| \frac12 - \int_0^T S(t) \dd t \Big| = \Big| \int_T^\infty \frac{\sin t}{\pi t} \dd t \Big| \le \min \Big( \frac12 , \frac{2}{\pi T} \Big) ,
\end{equation}
where we integrated by parts once for the second bound. Combining \eqref{e:sinetail} with (b), and using $T \ge c \sqrt N (y - a)$ and $(1 + T) N^{-1/2} \le 2 N^{-1/4}$, we obtain \eqref{e:kernelhalf}.

Now suppose that $T > N^{1/4}$, and set
\begin{equation}
a' = y - N^{1/4}/\varrho \in (a, y) .
\end{equation}
The case already treated gives
\begin{equation}
\int_{a'}^y K_N(x, y) \dd x = 1/2 + O(N^{-1/4}) ,
\end{equation}
and \eqref{e:CD} yields
\begin{equation}
\int_a^{a'} K_N(x, y) \dd x = \sqrt{\frac N2} \Big( h_{N - 1}(y) \int_a^{a'} \frac{h_N(x)}{x - y} \dd x - h_N(y) \int_a^{a'} \frac{h_{N - 1}(x)}{x - y} \dd x \Big) .
\end{equation}

We apply \zcref{l:oscillatory} with $f(x) = (x - y)^{-1}$ on $[a, a']$. Here $\sup |f| = (y - a')^{-1}$,
\begin{equation}
\int |f'| \le (y - a')^{-1} ,
\end{equation}
and
\begin{equation}
\int |f| \le \log ((y - a)/(y - a')) \le C \log N .
\end{equation}
We also have
\begin{equation}
(y - a')^{-1} = \varrho N^{-1/4} \le C N^{1/4} ,
\end{equation}
so these bounds give
\begin{equation}
|\int_a^{a'} h_n(x) (x - y)^{-1} \dd x| \le C N^{-1/2}
\end{equation}
for $n \in \{N - 1, N\}$. Together with \zcref{l:pointwise}(a), this implies that
\begin{equation}
|\int_a^{a'} K_N(x, y) \dd x| \le C N^{1/2} N^{-1/4} N^{-1/2} = C N^{-1/4} .
\end{equation}
In this case, we have $\sqrt N (y - a) \ge c N^{1/4}$, and \eqref{e:kernelhalf} follows.
\end{proof}

We now apply these estimates to the projection of a step function. For $t \in \R$, we define
\begin{equation}\label{e:gtdef}
g_t = K_N \eps_t - \eps_t ,
\end{equation}
where $\eps_t$ was defined in \eqref{e:epstdef}, and we define the bounded function
\begin{equation}\label{e:gsinedef}
g_\sine(u) = - \sgn(u) \int_{|u|}^\infty S(v) \dd v , \qquad u \in \R .
\end{equation}
The function $g_t$ measures how far the projection $K_N$ is from preserving the step function $\eps_t$. The next corollary shows that it is concentrated near $t$, where it is approximated by $g_\sine$ on the local scale.

\begin{corollary}\label{c:gt}
For all $t, y \in \bulk_N(\delta)$ with $y \neq t$, the following statements hold.
\begin{enumerate}[label=(\alph*)]
\item We have
\begin{equation}\label{e:gtformula}
g_t(y) = (\eps \varphi_N)(y) \, (\eps \psi_N)(y) + \sgn(y - t) \Big( \int_{\min(t, y)}^{\max(t, y)} K_N(x, y) \dd x - \frac12 \Big) .
\end{equation}
\item We have $|g_t(y)| \le C \big( 1 + \sqrt N |y - t| \big)^{-1} + C N^{-1/4}$.
\item Set $\varrho = \varrho_N(t)$, and write $y = t + u/\varrho$. If $0 < |u| \le N^{1/4}$, then $|g_t(y) - g_\sine(u)| \le C (1 + |u|) N^{-1/2}$.
\end{enumerate}
\end{corollary}

\begin{proof}
The identity (a) is a restatement of \eqref{e:Kstep}, since $\eps_t(y) = \sgn(y - t)/2$ and the oriented integral $\int_t^y$ equals $\sgn(y - t) \int_{\min(t, y)}^{\max(t, y)}$. The bound (b) follows from (a), \zcref{l:globalfunctions}(b), and \zcref{l:kernelintegral}(a).

To prove (c), we apply \zcref{l:kernelintegral}(b) with the local scale $\varrho_N(y)$ in place of $\varrho$. Set
\begin{equation}
T = \varrho_N(y) |y - t| = |u| \, \varrho_N(y) / \varrho .
\end{equation}
Since $\varrho \ge c \sqrt N$ and
\begin{equation}
|\varrho_N(y) - \varrho| \le C |y - t| \le C |u| / \varrho ,
\end{equation}
we have
\begin{equation}
|T - |u|| \le C |u|^2 / N \le C N^{-1/2} ,
\end{equation}
and in particular $T \le 2 N^{1/4}$. By \zcref{l:kernelintegral}(b) and $|S| \le 1/\pi$, we find
\begin{equation}
\int_{\min(t, y)}^{\max(t, y)} K_N(x, y) \dd x = \int_0^{|u|} S(v) \dd v + O\big( (1 + |u|) N^{-1/2} \big) .
\end{equation}
Inserting this into \eqref{e:gtformula}, and using \zcref{l:globalfunctions}(b) and the identity
\begin{equation}
\int_0^{|u|} S - 1/2 = - \int_{|u|}^\infty S ,
\end{equation}
we obtain (c).
\end{proof}

\chapter{An inverse bound from the uncertainty principle}\label{s:inverse}

The entries of the matrix $\Mmat_N^\sharp(J)$ in \zcref{c:exact} involve the inverse of $\Id - K_J$. The goal of this section is to show that its norm grows at most exponentially in the length of $J$ measured on the microscopic scale. Given a bounded measurable set $J \subset \R$, we define its \emph{microscopic length}
\begin{equation}\label{e:Ldef}
L(J) = \sqrt{2N} \, |J| .
\end{equation}
In eigenvalue coordinates, we have $L(J) = N |A|$ for $J = \sqrt{N/2} \, A$, so $L(J)$ is comparable to the expected number of eigenvalues in $J$ when $J$ is in the bulk.

Since every eigenvalue of $K_J$ belongs to $[0, 1)$, we have $\| (\Id - K_J)^{-1} \| \le \det(\Id - K_J)^{-1}$. Since $\det(\Id - K_J)$ decays like $e^{-c L(J)^2}$ for an interval, this only gives a bound of the form $\| (\Id - K_J)^{-1} \| \le e^{C L(J)^2}$. However, this is not enough for our purposes. We will take $L(J)$ of order $\sqrt{\log N}$, where $e^{C L(J)^2}$ is a power of $N$ and would overwhelm the polynomially small errors in \zcref{s:bulk}. In this regime, the bound $e^{C L(J)}$ proved below is much smaller than any power of $N$. The main input to its proof is a quantitative uncertainty principle of Nazarov \cite{Nazarov1993}, in the form given by Jaming \cite{Jaming2007}.

\begin{proposition}\label{p:inverse}
There exist absolute constants $C, N_0 > 0$ such that the following holds. Let $N \ge N_0$, and let $J \subset \R$ be measurable with $|J| \le 1$. Then
\begin{equation}\label{e:inverse}
\| (\Id - K_J)^{-1} \|_{L^2(J) \to L^2(J)} \le C e^{C L(J)} .
\end{equation}
Further, for every measurable set $J \subset \R$ of finite measure, the integral operator $S_J$ on $L^2(J)$ with kernel $S(u - v)$, $u, v \in J$, satisfies $\| (\Id - S_J)^{-1} \| \le C e^{C |J|}$.
\end{proposition}

We will use the following one-dimensional form of Nazarov's uncertainty principle \cite{Nazarov1993}, as stated in \cite[Theorem]{Jaming2007}. Recall that $\mathcal F$ denotes the unitary Fourier transform from \eqref{e:fourierdef}.

\begin{lemma}\label{l:nazarov}
There exists an absolute constant $C_0 > 0$ such that for all measurable sets $A, \Sigma \subset \R$ of finite measure and all $f \in L^2(\R)$,
\begin{equation}\label{e:nazarov}
\| f \|_2^2 \le C_0 e^{C_0 |A| |\Sigma|} \Big( \int_{A^c} |f(x)|^2 \dd x + \int_{\Sigma^c} |(\mathcal F f)(\xi)|^2 \dd \xi \Big) .
\end{equation}
\end{lemma}

\begin{proof}
We define
\begin{equation}
\widehat f(\eta) = \int_\R f(x) e^{2 \pi i x \eta} \dd x .
\end{equation}
In \cite{Jaming2007}, the inequality is stated with a Fourier transform of this form, normalized so that it is unitary on $L^2(\R)$; the sign in the exponent is irrelevant, since replacing $\Sigma$ by $- \Sigma$ does not change $|\Sigma|$. In dimension one, the factor $e^{C \min(\cdot)}$ there is bounded by $e^{C |A| |\Sigma|}$, and the result is due to Nazarov \cite{Nazarov1993}. We set
\begin{equation}
\Sigma' = - \Sigma / (2 \pi) .
\end{equation}
Using
\begin{equation}
(\mathcal F f)(\xi) = (2 \pi)^{-1/2} \widehat f(- \xi / (2\pi))
\end{equation}
and changing variables, we have
\begin{equation}
\int_{\Sigma^c} |\mathcal F f|^2 = \int_{\Sigma'^c} |\widehat f|^2 .
\end{equation}
Together with $|\Sigma'| = |\Sigma| / (2\pi)$ and the Plancherel identity $\| \widehat f \|_2 = \| f \|_2$, this gives \eqref{e:nazarov}.
\end{proof}

\begin{proof}[Proof of \zcref{p:inverse}]
Set
\begin{equation}
\Sigma_N = [- 8 \sqrt N, 8 \sqrt N] .
\end{equation}
We first show that every $f \in V_N$ satisfies
\begin{equation}\label{e:VNtail}
\int_{\Sigma_N^c} |f(x)|^2 \dd x \le e^{-N} \| f \|_2^2 .
\end{equation}
Indeed, \eqref{e:KCS} and \zcref{l:hermitetail} imply that
\begin{equation}
|f(x)|^2 \le K_N(x, x) \| f \|_2^2 \le N e^{-x^2/4} \| f \|_2^2
\end{equation}
for $|x| \ge 8 \sqrt N$, and
\begin{equation}
\int_{|x| \ge 8 \sqrt N} N e^{-x^2/4} \dd x \le 2N \int_{8 \sqrt N}^\infty e^{- 2 \sqrt N x} \dd x \le e^{-N} ,
\end{equation}
where we used $x^2 / 4 \ge 2 \sqrt N x$ for $x \ge 8 \sqrt N$ in the first inequality, and $N \ge N_0$ in the second.

Now let $f \in V_N$. It follows from \eqref{e:hermitefourier} that the function $\mathcal F f$ belongs to the complex span of $h_0, \dots, h_{N - 1}$, and $\| \mathcal F f \|_2 = \| f \|_2$. The proof of \eqref{e:VNtail} applies verbatim to this complex span. Applying \zcref{l:nazarov} with $A = J$ and $\Sigma = \Sigma_N$, and then \eqref{e:VNtail} to $\mathcal F f$, we find
\begin{equation}
\| f \|_2^2 \le C_0 e^{16 C_0 \sqrt N |J|} \Big( \int_{J^c} |f|^2 + e^{-N} \| f \|_2^2 \Big) .
\end{equation}

Since $16 \sqrt N |J| \le 12 L(J)$ and $L(J) \le \sqrt{2N}$, we have
\begin{equation}
C_0 e^{16 C_0 \sqrt N |J| - N} \le 1/2
\end{equation}
for $N \ge N_0$. Therefore,
\begin{equation}\label{e:concentration}
\| \1_J f \|_2^2 \le \big( 1 - c \, e^{- C L(J)} \big) \| f \|_2^2 , \qquad f \in V_N ,
\end{equation}
with $c = (2 C_0)^{-1}$ and $C = 12 C_0$. This means that the operator $K_N \1_J K_N$ on $L^2(\R)$ has norm at most $1 - c e^{-C L(J)}$. The operator $K_J$ on $L^2(J)$ equals $(\1_J K_N)(\1_J K_N)^*$, while $K_N \1_J K_N = (\1_J K_N)^* (\1_J K_N)$, so the two operators have the same norm. Since $K_J$ is self-adjoint and nonnegative, we conclude that
\begin{equation}
\| (\Id - K_J)^{-1} \| \le c^{-1} e^{C L(J)} .
\end{equation}

Finally, we consider the sine kernel. Let $P$ denote the orthogonal projection of $L^2(\R)$ onto the functions $f$ with $\mathcal F f$ supported in $[-1, 1]$. Then $S_J = \1_J P \1_J$. Applying \zcref{l:nazarov} with $A = J$ and $\Sigma = [-1, 1]$ to such $f$, we find
\begin{equation}
\| \1_J f \|_2^2 \le (1 - C_0^{-1} e^{- 2 C_0 |J|}) \| f \|_2^2 ,
\end{equation}
and the rest of the argument is the same as above.
\end{proof}

We will use \zcref{p:inverse} through the following consequence for values at single points. For a bounded measurable set $J$ and a bounded function $f$ on $J$, the function $(\Id - K_J)^{-1} f$ is a priori only an element of $L^2(J)$. However, we have
\begin{equation}\label{e:resolventidentity}
(\Id - K_J)^{-1} f = f + K_J (\Id - K_J)^{-1} f ,
\end{equation}
and the second term on the right is the restriction to $J$ of a function in $V_N$. We therefore use the right side of \eqref{e:resolventidentity} to define $(\Id - K_J)^{-1} f$ at every point of the closure of $J$ at which $f$ is defined. In particular, if $J$ is a finite union of open intervals and $f$ is continuous on the closure of each of them, then $(\Id - K_J)^{-1} f$ has one-sided limits at all endpoints.

\begin{lemma}\label{l:pointvalues}
Let $\delta \in (0, 1/2]$. There exist $C, N_0 > 0$ depending only on $\delta$ such that the following holds for $N \ge N_0$. Let $J \subset \bulk_N(\delta)$ be measurable with $|J| \le 1$, let $f$ be a bounded function on $J$, and set $G = (\Id - K_J)^{-1} f$. Then
\begin{equation}\label{e:pointvalues}
\Big| \int_J K_N(t, z) G(z) \dd z \Big| \le C e^{C L(J)} \sup_J |f| , \qquad t \in \bulk_N(\delta) .
\end{equation}
Consequently, $|G(t)| \le C e^{C L(J)} \sup_J |f|$ for every $t \in J$, with $G(t)$ defined through \eqref{e:resolventidentity}. The same bound holds for boundary values obtained as limits from within $J$.
\end{lemma}

\begin{proof}
Using the Cauchy--Schwarz inequality, \zcref{l:pointwise}(b), and \zcref{p:inverse}, we find that the left side of \eqref{e:pointvalues} is bounded by
\begin{equation}
K_N(t, t)^{1/2} \, \| G \|_{L^2(J)} \le C N^{1/4} e^{C L(J)} |J|^{1/2} \sup_J |f| \le C e^{C L(J)} L(J)^{1/2} \sup_J |f| .
\end{equation}
Since $L(J)^{1/2} \le e^{L(J)}$, the last display implies \eqref{e:pointvalues}, and the bound for $G$ on $J$ follows from \eqref{e:resolventidentity}. Passing to limits gives the boundary assertion.
\end{proof}

\chapter{The endpoint matrix}\label{s:endpoint}

In this section, we show that, up to a small error, the determinant of $\Mmat_N^\sharp(J)$ in \zcref{c:exact} is the determinant of an $r \times r$ matrix $\Amat_N(J)$ whose entries are differences of values of $(\Id - K_J)^{-1} g_{a_i}$ at the endpoints of $J$. Recall that $g_{a_i}$ was defined in \eqref{e:gtdef}. We then show that $\Amat_N(J)$ is close to a diagonal matrix when the intervals of $J$ are far apart.

\section{Setting}

Throughout this section, we fix $\delta \in (0, 1/2]$ and an integer $r_0 \ge 1$. The constants $C$, $c$, and $N_0$ depend only on $\delta$ and $r_0$, and all statements hold for $N \ge N_0$. We consider sets $J = \bigcup_{j = 1}^r (a_j, b_j)$ as in \eqref{e:Jdef}, with $r \le r_0$, and we assume that
\begin{equation}\label{e:Jassumption}
\overline J \subset \bulk_N(\delta) , \qquad L(J) \le N^{1/8} ,
\end{equation}
where $L(J)$ is the microscopic length from \eqref{e:Ldef}. In particular, $|J| \le 1$, so that \zcref{p:inverse,l:pointvalues} apply. We also define the \emph{microscopic separation} of the intervals of $J$ by
\begin{equation}\label{e:Ddef}
\operatorname{sep}(J) = \sqrt{2N} \min_{i \neq j} \dist(J_i, J_j)
\end{equation}
when $r \ge 2$, and $\operatorname{sep}(J) = \infty$ when $r = 1$. Given a function $G$ on $J$ that has one-sided limits at the endpoints of $J$, we set
\begin{equation}\label{e:Deltadef}
\Delta_j G = G(b_j^-) - G(a_j^+) , \qquad 1 \le j \le r .
\end{equation}

\begin{definition}\label{d:endpointmatrix}
We define the \emph{endpoint matrix} of $J$ to be the $r \times r$ matrix $\Amat_N(J)$ with entries
\begin{equation}\label{e:Adef}
\Amat_N(J)_{ij} = \1_{i = j} - \Delta_j \Big[ (\Id - K_J)^{-1} \big( \1_J \, g_{a_i} \big) \Big] , \qquad 1 \le i, j \le r .
\end{equation}
\end{definition}

Note that the restriction of $g_{a_i}$ to each interval $J_k$ is bounded and extends continuously to the closure $\overline{J_k}$, where at the point $a_i$ we use the value $\lim_{y \downarrow a_i} g_{a_i}(y)$. In particular, the one-sided limits in \eqref{e:Adef} are defined through \eqref{e:resolventidentity}.

The main result of this section is the following proposition.

\begin{proposition}\label{p:endpoint}
Under the assumptions \eqref{e:Jassumption}, we have
\begin{equation}\label{e:endpoint}
\big| \det \Mmat^\sharp_N(J) - \det \Amat_N(J) \big| \le C e^{C L(J)} N^{-1/2} , \qquad |\det \Amat_N(J)| \le C e^{C L(J)} .
\end{equation}
Consequently, $\Pgoe_N(J)^2 \le C e^{C L(J)} \Dgue_N(J)$.
\end{proposition}

\section{Reduction to local quantities}

The entries of $\Mmat^\sharp_N(J)$ are pairings of bounded functions $Y$ on $\R$ with $Q_N(J)^{-1} X$, where $X \in V_N$. We first show that these pairings depend on $Y$ only through $\ip{Y}{X}$ and the restriction of $K_N Y$ to $J$, and for $X = k_j$ only through the latter.

\begin{lemma}\label{l:local}
Let $Y$ be a bounded measurable function on $\R$, and let $X \in V_N$. Then
\begin{equation}\label{e:local}
\ip{Y}{Q_N(J)^{-1} X} = \ip{Y}{X} + \ip{\1_J K_N Y}{(\Id - K_J)^{-1} (\1_J X)} .
\end{equation}
Moreover, for $1 \le j \le r$, we have $\ip{Y}{Q_N(J)^{-1} k_j} = \Delta_j \big[ (\Id - K_J)^{-1} (\1_J K_N Y) \big]$.
\end{lemma}

\begin{proof}
Let $f \in V_N$, and set
\begin{equation}
G = (\Id - K_J)^{-1} (\1_J f) \in L^2(J) .
\end{equation}
Then $f + K_N(\1_J G) \in V_N$, and
\begin{equation}
\begin{split}
Q_N(J) \big( f + K_N(\1_J G) \big) & = f + K_N(\1_J G) - K_N \big( \1_J f + \1_J K_N(\1_J G) \big) \\
& = f - K_N(\1_J f) + K_N\big( \1_J (\Id - K_J) G \big) = f ,
\end{split}
\end{equation}
where we used $\1_J K_N (\1_J G) = K_J G$ on $J$. Therefore $Q_N(J)^{-1} f = f + K_N(\1_J G)$. Pairing with $Y$ and using the symmetry of $K_N$, we obtain \eqref{e:local} with $f = X$.

To prove the second claim, we take $X = k_j$. Since $K_N Y \in V_N$, we have $\ip{Y}{k_j} = \Delta_j (K_N Y)$. Also, by the symmetry of $(\Id - K_J)^{-1}$,
\begin{equation}
\begin{split}
\ip{\1_J K_N Y}{(\Id - K_J)^{-1} (\1_J k_j)} & = \ip{(\Id - K_J)^{-1} (\1_J K_N Y)}{\1_J k_j} \\
& = \Delta_j \big[ K_N\big( \1_J (\Id - K_J)^{-1} (\1_J K_N Y) \big) \big] .
\end{split}
\end{equation}
Adding the two terms and using \eqref{e:resolventidentity}, we obtain the claim.
\end{proof}

We now compute $\1_J K_N w_i$, where $w_i = \1_{J^c} \eps_{a_i}$ was defined in \eqref{e:kwdef}. This is the step where the sign function becomes local.

\begin{lemma}\label{l:Kw}
For $1 \le i \le r$, we have
\begin{equation}\label{e:Kw}
\1_J K_N w_i = (\Id - K_J)(\1_J \eps_{a_i}) + \1_J g_{a_i} .
\end{equation}
Consequently, $\Mmat_N(J)_{ij} = \Amat_N(J)_{ij}$ for all $1 \le i, j \le r$.
\end{lemma}

\begin{proof}
We have $K_N w_i = K_N \eps_{a_i} - K_N (\1_J \eps_{a_i})$, and $\1_J K_N(\1_J \eps_{a_i}) = K_J (\1_J \eps_{a_i})$. The definition \eqref{e:gtdef} also gives $\1_J K_N \eps_{a_i} = \1_J \eps_{a_i} + \1_J g_{a_i}$. Combining these identities, we obtain \eqref{e:Kw}.

Applying \zcref{l:local} with $Y = w_i$ and $X = k_j$, and using \eqref{e:Kw}, we have
\begin{equation}
\ip{w_i}{Q_N(J)^{-1} k_j} = \Delta_j \big[ \1_J \eps_{a_i} \big] + \Delta_j \big[ (\Id - K_J)^{-1} (\1_J g_{a_i}) \big] .
\end{equation}
The function $\eps_{a_i}$ is constant on each interval $J_j$, with the value $1/2$ on $J_i$ and on the intervals to the right of $J_i$, and the value $-1/2$ on the intervals to the left of $J_i$. Hence $\Delta_j [\1_J \eps_{a_i}] = 0$ for all $j$. Recall that $Y_i = w_i$ and $X_j = k_j$ in \eqref{e:XYdef}. The claim now follows from \eqref{e:Mdef} and \eqref{e:Adef}.
\end{proof}

\begin{remark}\label{r:mechanism}
\zcref{l:Kw} is where the nondecaying sign function in the GOE kernel is removed. The function $w_i$ does not decay, and a direct estimate of the pairing $\ip{w_i}{Q_N(J)^{-1} k_j}$ would require control of the projection $K_N$ on the whole real line. However, $w_i$ is locally constant away from the endpoints of $J$, and \eqref{e:Kw} shows that after discarding the term $(\Id - K_J)(\1_J \eps_{a_i})$, which does not contribute to the endpoint differences, only the function $g_{a_i}$ remains. By \zcref{c:gt}(b), we have
\begin{equation}
|g_{a_i}(y)| \le C (1 + \sqrt N |y - a_i|)^{-1} + C N^{-1/4} ,
\end{equation}
so this function is small away from $a_i$ on the microscopic scale and can be computed in terms of the kernel in the bulk.
\end{remark}

\section{Bounds on the remaining entries}

We now bound the entries of $\Mmat^\sharp_N(J)$, including those that involve the top modes. We will use repeatedly that
\begin{equation}\label{e:kernelL1}
\int_J |K_N(y, z)| \dd z \le C \log \big( 2 + L(J) \big) , \qquad y \in \bulk_N(\delta) .
\end{equation}
To see this, note that the bound $C \sqrt N (1 + \sqrt N |y - z|)^{-1}$ from \zcref{l:pointwise}(c) is a decreasing function of $|y - z|$. So the integral over $J$ is bounded by the integral of this bound over the interval $\{ z : |z - y| \le |J|/2 \}$, which is equal to $2 C \log(1 + \sqrt N |J| / 2)$. Since $\sqrt N |J| \le L(J)$, the claim follows.

\begin{lemma}\label{l:KYbounds}
For $1 \le i \le r$, we have $\sup_J |K_N w_i| \le C \log(2 + L(J))$. Further, with $Y_0 = Y_N(J)$ and $Y^\sharp_N(J)$ as in \eqref{e:Y0def} and \eqref{e:borderdef},
\begin{equation}\label{e:KYbounds}
\sup_J |K_N Y_0| + \sup_J |K_N Y^\sharp_N(J)| \le C \big( 1 + L(J) \big)^2 N^{-1/2} .
\end{equation}
\end{lemma}

\begin{proof}
The first claim follows from \eqref{e:Kw}, \eqref{e:kernelL1}, and \zcref{c:gt}(b).

Next, we observe that for all integrable $f$,
\begin{equation}
\1_{J^c} \eps(\1_J f) = \sum_{k = 1}^r \big( \int_{J_k} f \big) w_k
\end{equation}
almost everywhere. Indeed, $\sgn(x - z) = \sgn(x - a_k)$ for $x \notin \overline{J_k}$ and $z \in J_k$. Therefore
\begin{equation}
Y_0 = \1_{J^c} \omega_N - \sum_{k = 1}^r \Big( \int_{J_k} \varphi_N \Big) w_k , \qquad Y^\sharp_N(J) = - 2 c_N \Big( \1_J \eps \psi_N + \sum_{k = 1}^r \Big( \int_{J_k} \psi_N \Big) w_k \Big) .
\end{equation}

To bound $\sup_J |K_N Y_0|$, we recall from \zcref{l:parity}(c) that $K_N \omega_N = 0$, so that $K_N(\1_{J^c} \omega_N) = - K_N(\1_J \omega_N)$. Then \zcref{l:globalfunctions}(c) and \eqref{e:kernelL1} imply that
\begin{equation}
\sup_J |K_N(\1_J \omega_N)| \le C N^{-1/2} \log(2 + L(J)) .
\end{equation}
Further, \zcref{l:pointwise}(a) gives
\begin{equation}
|\int_{J_k} \varphi_N| \le C |J| \le C L(J) N^{-1/2} .
\end{equation}
Combining these bounds with the first claim, we obtain the desired bound.

For $Y^\sharp_N(J)$, we may assume that $N$ is odd, since otherwise $Y^\sharp_N(J) = 0$. Then \zcref{l:globalfunctions}(b) gives $|\eps \psi_N| \le C N^{-1/2}$ on $J$, and the same argument applies, using $c_N \le 1$.
\end{proof}

\begin{lemma}\label{l:topentries}
The entries of $\Mmat_N^\sharp(J)$ satisfy the following bounds, for $1 \le i, j \le r$ and $0 \le \beta \le r$:
\begin{equation}\label{e:topentries}
\begin{gathered}
|\Mmat_N(J)_{i 0}| + |\Mmat_N(J)_{ij}| \le C e^{C L(J)} , \\
|\Mmat_N(J)_{00} - 1| + |\Mmat_N(J)_{0j}| + |z_N(J)_\beta| + |d_N(J) - 1| + |v_N(J)_0| \le C e^{C L(J)} N^{-1/2} .
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
We first consider the entries in the columns $j \ge 1$. By \zcref{l:local}, for all bounded $Y$, we have
\begin{equation}
\ip{Y}{Q_N(J)^{-1} k_j} = \Delta_j \big[ (\Id - K_J)^{-1}(\1_J K_N Y) \big] ,
\end{equation}
and \zcref{l:pointvalues} bounds this by $C e^{C L(J)} \sup_J |K_N Y|$. Taking $Y = w_i$, $Y = Y_0$, and $Y = Y^\sharp_N(J)$, and using \zcref{l:KYbounds}, we obtain the bounds on $\Mmat_N(J)_{ij}$, $\Mmat_N(J)_{0j}$, and $z_N(J)_j$.

Next, we consider the column $\beta = 0$, where $X_0 = - \psi_N$. \zcref{l:local} also gives, for all bounded $Y$,
\begin{equation}\label{e:column0}
\ip{Y}{Q_N(J)^{-1} \psi_N} = \ip{Y}{\psi_N} + \ip{\1_J K_N Y}{(\Id - K_J)^{-1}(\1_J \psi_N)} .
\end{equation}
Using \zcref{p:inverse} and \zcref{l:pointwise}(a), we bound the second term in \eqref{e:column0} by
\begin{equation}
|J|^{1/2} \sup_J |K_N Y| \cdot C e^{C L(J)} \| \1_J \psi_N \|_2 \le C e^{C L(J)} \sup_J |K_N Y| .
\end{equation}

It remains to bound $\ip{Y}{\psi_N}$ for the three choices of $Y$. For $Y = w_i$, we have
\begin{equation}
\ip{w_i}{\psi_N} = \ip{\eps_{a_i}}{\psi_N} - \ip{\1_J \eps_{a_i}}{\psi_N} = - (\eps \psi_N)(a_i) - \ip{\1_J \eps_{a_i}}{\psi_N} ,
\end{equation}
which \zcref{l:globalfunctions}(b) and \zcref{l:pointwise}(a) bound by $C$ in absolute value. When $Y = Y_0$, we use $\ip{\omega_N}{\psi_N} = 0$ from \zcref{l:parity}(c) and the formula for $Y_0$ in the proof of \zcref{l:KYbounds} to write
\begin{equation}
\ip{Y_0}{\psi_N} = - \ip{\1_J \omega_N}{\psi_N} - \sum_{k = 1}^r \Big( \int_{J_k} \varphi_N \Big) \ip{w_k}{\psi_N} ,
\end{equation}
which is bounded by $C N^{-1/2} |J| + C L(J) N^{-1/2}$ in absolute value. The same computation for $Y = Y^\sharp_N(J)$ with $N$ odd gives
\begin{equation}
|\ip{Y^\sharp_N(J)}{\psi_N}| \le C N^{-1/2} |J| + C |J| \max_k |\ip{w_k}{\psi_N}| ,
\end{equation}
and the right side can be bounded by $C L(J) N^{-1/2}$. Combining these bounds with \zcref{l:KYbounds}, and recalling that $\Mmat_N(J)_{\alpha 0} = \1_{\alpha = 0} + \ip{Y_\alpha}{Q_N(J)^{-1} \psi_N}$ and $z_N(J)_0 = - \ip{Y^\sharp_N(J)}{Q_N(J)^{-1} \psi_N}$, we obtain the bounds for the column $\beta = 0$.

Finally, \zcref{l:pointwise}(a) gives
\begin{equation}
|d_N(J) - 1| = c_N |\int_J \psi_N| \le C |J|
\end{equation}
and $|v_N(J)_0| \le C |J|$. This completes the proof, since $|J| \le C L(J) N^{-1/2}$ and $L(J) \le e^{L(J)}$.
\end{proof}

\begin{proof}[Proof of \zcref{p:endpoint}]
We order the rows and columns of $\Mmat_N^\sharp(J)$ as $0, 1, \dots, r, r + 1$, where the index $r + 1$ corresponds to the last row and column in \eqref{e:Msharpdef}. Let $\mathbf E$ denote the matrix obtained from $\Mmat^\sharp_N(J)$ by replacing the row with index $0$ by the unit vector $e_0$ and the row with index $r + 1$ by the unit vector $e_{r + 1}$. \zcref{l:topentries} implies that every entry of $\Mmat_N^\sharp(J)$ is bounded by $C e^{C L(J)}$ in absolute value, and that the rows with index $0$ and $r + 1$ differ from $e_0$ and $e_{r + 1}$ by vectors with entries bounded by $C e^{C L(J)} N^{-1/2}$. Since the determinant is linear in each row and $r \le r_0$, we find
\begin{equation}
\big| \det \Mmat^\sharp_N(J) - \det \mathbf E \big| \le C e^{C L(J)} N^{-1/2} .
\end{equation}

Expanding $\det \mathbf E$ along the two unit rows, we find that $\det \mathbf E$ is the determinant of the submatrix of $\Mmat_N^\sharp(J)$ with rows and columns indexed by $1, \dots, r$. \zcref{l:Kw} shows that this submatrix coincides with $\Amat_N(J)$, which gives the first bound in \eqref{e:endpoint}. The second bound follows from \zcref{l:topentries} and $r \le r_0$, and the last claim follows from \zcref{c:exact}.
\end{proof}

\section{Separated intervals}

We now show that the endpoint matrix of a union of well-separated intervals is close to the diagonal matrix formed by the endpoint matrices of the individual intervals.

\begin{lemma}\label{l:offdiagonal}
Under the assumptions \eqref{e:Jassumption}, suppose that $r \ge 2$ and $\operatorname{sep}(J) \ge 1$. Then for all $1 \le i, j \le r$ with $i \neq j$,
\begin{equation}\label{e:offdiagonal}
\begin{gathered}
|\Amat_N(J)_{ij}| \le C e^{C L(J)} \big( \operatorname{sep}(J)^{-1} + N^{-1/4} \big) , \\
\big| \Amat_N(J)_{jj} - \Amat_N(J_j) \big| \le C e^{C L(J)} \operatorname{sep}(J)^{-1} ,
\end{gathered}
\end{equation}
where $\Amat_N(J_j)$ is the endpoint matrix of the single interval $J_j$, which is a real number.
\end{lemma}

\begin{proof}
Throughout the proof, we write $L = L(J)$ and $\mathsf d = \operatorname{sep}(J)$. Let $K_0$ denote the operator on $L^2(J) = \bigoplus_k L^2(J_k)$ that acts as $K_{J_k}$ on each $L^2(J_k)$, and set $R = K_J - K_0$. The kernel of this operator is equal to $K_N(x, y)$ for $x$ and $y$ in different intervals of $J$, and to $0$ otherwise. Using \zcref{l:pointwise}(c), we see that $|K_N(x, y)| \le C \sqrt N \mathsf d^{-1}$ when $x$ and $y$ belong to different intervals, so the Hilbert--Schmidt norm of $R$ satisfies
\begin{equation}\label{e:offHS}
\| R \|_2^2 \le \sum_{k \neq l} |J_k| |J_l| \, C N \mathsf d^{-2} \le C L^2 \mathsf d^{-2} .
\end{equation}
By the resolvent identity, we have
\begin{equation}\label{e:blockresolvent}
(\Id - K_J)^{-1} = (\Id - K_0)^{-1} + (\Id - K_J)^{-1} R \, (\Id - K_0)^{-1} .
\end{equation}

Fix $i$. We define
\begin{equation}
G = (\Id - K_J)^{-1}(\1_J g_{a_i})
\end{equation}
and
\begin{equation}
G_0 = (\Id - K_0)^{-1} (\1_J g_{a_i}) .
\end{equation}
By \zcref{c:gt}(b), we have $|g_{a_i}| \le C$ on $J$, and $|g_{a_i}(y)| \le C (\mathsf d^{-1} + N^{-1/4})$ for $y \in J_k$ with $k \neq i$, since then $\sqrt N |y - a_i| \ge \mathsf d / \sqrt 2$. Applying \zcref{p:inverse} to each $J_k$ separately, we have
\begin{equation}\label{e:G0bounds}
\| \1_{J_k} G_0 \|_2 \le C e^{C L} |J|^{1/2} \big( \mathsf d^{-1} + N^{-1/4} \big) , \quad k \neq i , \qquad \| G_0 \|_2 \le C e^{C L} |J|^{1/2} .
\end{equation}
Combining \eqref{e:blockresolvent} and \eqref{e:offHS} with \zcref{p:inverse}, we also have
\begin{equation}\label{e:GminusG0}
\| G - G_0 \|_2 \le C e^{C L} \| R \|_2 \| G_0 \|_2 \le C e^{C L} \mathsf d^{-1} |J|^{1/2} ,
\end{equation}
where in the last inequality we absorbed the factor $L$ from \eqref{e:offHS} into $e^{C L}$.

We now evaluate $G$ at an endpoint $t \in \{a_j, b_j\}$ with $j \neq i$. By \eqref{e:resolventidentity}, we have
\begin{equation}
G(t) = g_{a_i}(t) + \sum_{k = 1}^r \int_{J_k} K_N(t, z) G(z) \dd z .
\end{equation}
The first term is bounded by $C(\mathsf d^{-1} + N^{-1/4})$, since $\sqrt N |t - a_i| \ge \mathsf d / \sqrt 2$. When $k \neq j$, we have $|K_N(t, z)| \le C \sqrt N \mathsf d^{-1}$ for $z \in J_k$. Then the Cauchy--Schwarz inequality, together with \eqref{e:G0bounds} and \eqref{e:GminusG0}, shows that the term with index $k$ is bounded by
\begin{equation}
C \sqrt N \mathsf d^{-1} |J|^{1/2} \| G \|_2 \le C e^{C L} L \mathsf d^{-1} .
\end{equation}
For $k = j$, the Cauchy--Schwarz inequality and \zcref{l:pointwise}(b) give
\begin{equation}
\Big| \int_{J_j} K_N(t, z) G(z) \dd z \Big| \le C N^{1/4} \big( \| \1_{J_j} G_0 \|_2 + \| G - G_0 \|_2 \big) \le C e^{C L} \big( \mathsf d^{-1} + N^{-1/4} \big) ,
\end{equation}
where we used $N^{1/4} |J|^{1/2} \le L^{1/2}$ and $j \neq i$. Taking the difference between $t = b_j$ and $t = a_j$, we obtain the first bound in \eqref{e:offdiagonal}.

To prove the second bound, we define
\begin{equation}
G^{(i)} = (\Id - K_{J_i})^{-1}(\1_{J_i} g_{a_i}) .
\end{equation}
By the definition of the endpoint matrix, $\Amat_N(J_i) = 1 - \Delta_i G^{(i)}$. We also have $\1_{J_i} G_0 = G^{(i)}$. For $t \in \{a_i, b_i\}$, we can then write
\begin{equation}
G(t) - G^{(i)}(t) = \sum_{k \neq i} \int_{J_k} K_N(t, z) G(z) \dd z + \int_{J_i} K_N(t, z) \big( G - G_0 \big)(z) \dd z .
\end{equation}
As above, the first sum is bounded by $C e^{C L} L \mathsf d^{-1}$. Using \eqref{e:GminusG0}, we bound the last term by $C N^{1/4} \| G - G_0 \|_2 \le C e^{C L} \mathsf d^{-1}$. This gives the second bound in \eqref{e:offdiagonal}, after renaming $i$ as $j$.
\end{proof}

\chapter{The hole probability of one interval}\label{s:oneinterval}

In this section, we prove that the GOE hole probability of an interval $(x_0, x_0 + s/(2 \varrho_N(x_0)))$ in the bulk, with $s \le \gamma \sqrt{\log N}$, is asymptotic to its limit $q_1$, with a relative error that is polynomially small in $N$. We first recall the limiting objects.

\section{Sine-kernel determinants}

Recall from \eqref{e:Dpmintro} that $D_\pm(t) = \det( \Id - S_{\pm, t} )$ for $t > 0$, where $S_{\pm, t}$ is the integral operator on $L^2(0, t)$ with kernel $S(u - v) \pm S(u + v)$, and $S$ is the sine kernel \eqref{e:sinedef}. We set $D_\pm(0) = 1$. The operators $S_{\pm, t}$ are the restrictions of the integral operator with kernel $S(u - v)$ on $L^2(-t, t)$ to even and odd functions, respectively, so their eigenvalues lie in $[0, 1)$, and
\begin{equation}\label{e:Dproduct}
D_+(t) D_-(t) = \det \big( \Id - S_{(-t, t)} \big) = \det \big( \Id - S_{(0, 2t)} \big) ,
\end{equation}
where $S_A$ denotes the operator on $L^2(A)$ with kernel $S(u - v)$, and the second equality follows from translation invariance; see \cite[Section~IV]{TracyWidom1996} or \cite[(4)]{Ehrhardt2007}. The functions $D_\pm$ are continuous and positive on $[0, \infty)$, and they are nonincreasing. To see the monotonicity, note that $S_{\pm, t}$ is a compression of $S_{\pm, t'}$ for $t < t'$, so its eigenvalues increase with $t$ by the Courant--Fischer min-max principle. By definition, $q_1(s) = D_+(s/4)$. We define
\begin{equation}\label{e:q1mudef}
\mu(s) = \frac{D_+(s/4)}{D_-(s/4)} , \qquad s \ge 0 ,
\end{equation}
and we set $q_1(0) = 1$. (The interpretation of $q_1$ as a gap probability, recalled in \zcref{s:mainresults}, is not used in our proofs.) Recall from \eqref{e:ehrhardtintro} the asymptotics of $D_\pm(t)$ as $t \to \infty$, which were proved by Ehrhardt \cite[Theorem~4.8]{Ehrhardt2007}.

\begin{lemma}\label{l:q1}
Recall the function $F(s) = s^2/64 + s/8$ and the constant $\kappa_1$ from \eqref{e:kappa1def}. Then the following statements hold.
\begin{enumerate}[label=(\alph*)]
\item We have $q_1(s) = \kappa_1 s^{-1/8} e^{-F(s)} (1 + o(1))$ as $s \to \infty$, and $q_1$ is nonincreasing.
\item We have $\mu(s) = \sqrt 2 \, e^{-s/4} (1 + o(1))$ as $s \to \infty$, and there exists $c > 0$ such that $\mu(s) \ge c \, e^{- s/4}$ for all $s \ge 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Setting $t = s/4$ in \eqref{e:ehrhardtintro} with the upper sign, we find
\begin{equation}
\log q_1(s) = - \frac{s^2}{64} - \frac s8 - \frac18 \log s + \frac14 \log 2 + \frac{7}{24} \log 2 + \frac32 \zeta'(-1) + o(1) ,
\end{equation}
which is the asymptotic formula in (a), since $1/4 + 7/24 = 13/24$. The monotonicity in (a) was shown above. Subtracting the two cases of \eqref{e:ehrhardtintro}, we find
\begin{equation}
\log \mu(s) = - s/4 + (\log 2)/2 + o(1) .
\end{equation}
Since $\mu$ is continuous and positive on $[0, \infty)$, this implies the lower bound in (b).
\end{proof}

Next, we identify the limit of the endpoint matrix of one interval. For $\ell > 0$, we define
\begin{equation}\label{e:Asinedef}
\Amat_\sine(\ell) = 1 - \Big( \big( (\Id - S_{(0, \ell)})^{-1} g_\sine \big)(\ell^-) - \big( (\Id - S_{(0, \ell)})^{-1} g_\sine \big)(0^+) \Big) ,
\end{equation}
where $g_\sine$ was defined in \eqref{e:gsinedef}, and the values at the endpoints are defined through the analogue of \eqref{e:resolventidentity} for $S$, with $g_\sine(0^+) = -1/2$. The following identity is due to Tracy and Widom.

\begin{lemma}\label{l:TW}
For all $\ell > 0$, we have $\Amat_\sine(\ell) = D_+(\ell / 2) / D_-(\ell / 2)$. In particular, $\Amat_\sine(s/2) = \mu(s)$ for all $s > 0$.
\end{lemma}

\begin{proof}
Set $t = \ell / 2$ and $J = (-t, t)$, and define
\begin{equation}
\Delta G = G(t^-) - G((-t)^+) .
\end{equation}
Since the sine kernel is translation invariant and $g_\sine$ is evaluated relative to the left endpoint, we have
\begin{equation}
\Amat_\sine(\ell) = 1 - \Delta \big[ (\Id - S_J)^{-1} \big( \1_J \, g_\sine(\cdot + t) \big) \big] .
\end{equation}
Let $R(x, y)$, $x \in \R$, $y \in \overline J$, denote the kernel of $(\Id - S \1_J)^{-1} S \1_J$. Then
\begin{equation}
R(x, y) = S(x - y) + \int_J S(x - z) R(z, y) \dd z ,
\end{equation}
and $R$ is symmetric on $J \times J$.

Set $w = \1_{J^c} \eps_{-t}$. Tracy and Widom showed \cite[(19), (25), (30)]{TracyWidom1996} that
\begin{equation}\label{e:TW}
1 - \int_{J^c} w(x) \big( R(x, t) - R(x, -t) \big) \dd x = \frac{D_+(t)}{D_-(t)} ,
\end{equation}
where the integral over $J^c$ is the limit as $M \to \infty$ of the integral over $J^c \cap [-M, M]$ (we show below that this limit exists). To deduce this identity from the equations of Tracy and Widom, set
\begin{equation}
a_\pm = \int_{J^c} w(x) R(x, \pm t) \dd x .
\end{equation}
Since $\1_{J^c} \eps_{-t} = \1_{J^c} \eps_t$ almost everywhere, the determinant in \cite[(19)]{TracyWidom1996} with $m = 1$ is
\begin{equation}
\det \begin{pmatrix} 1 + a_- & - a_+ \\ a_- & 1 - a_+ \end{pmatrix} = 1 - (a_+ - a_-) ,
\end{equation}
which is the left side of \eqref{e:TW}. This determinant is computed in \cite[(25)]{TracyWidom1996} and is equal to $D_+(t)/D_-(t)$ by \cite[(30)]{TracyWidom1996}.

It remains to identify the left side of \eqref{e:TW} with $\Amat_\sine(\ell)$. To that end, for $z \in \overline J$, we set
\begin{equation}
\Phi(z) = \lim_{M \to \infty} \int_{J^c \cap [-M, M]} w(x) S(x - z) \dd x .
\end{equation}
A direct computation using $\int_0^\infty S = 1/2$ gives
\begin{equation}
\lim_{M \to \infty} \int_{-M}^M \eps_{-t}(x) S(x - z) \dd x = \int_0^{z + t} S(v) \dd v = \eps_{-t}(z) + g_\sine(z + t) ,
\end{equation}
and the convergence is uniform in $z \in \overline J$, since $|\int_M^\infty S| \le 2/M$. Therefore
\begin{equation}
\Phi = (\Id - S_J)(\1_J \eps_{-t}) + \1_J \, g_\sine(\cdot + t) .
\end{equation}
Inserting the equation for $R$ into the left side of \eqref{e:TW} and exchanging the order of integration over $[-M, M]$ and $J$, we find
\begin{equation}
\int_{J^c} w(x) R(x, y) \dd x = \Phi(y) + \int_J \Phi(z) R(z, y) \dd z = \big( (\Id - S_J)^{-1} \Phi \big) (y) , \qquad y = \pm t .
\end{equation}
Since $\eps_{-t}$ is equal to $1/2$ on $J$, we have
\begin{equation}
\Delta[(\Id - S_J)^{-1} \Phi] = \Delta [ (\Id - S_J)^{-1} (\1_J \, g_\sine(\cdot + t)) ] ,
\end{equation}
which completes the proof.
\end{proof}

\section{The comparison}

\begin{proposition}\label{p:onehole}
Let $\delta \in (0, 1/2]$ and $\gamma > 0$. There exist $C, N_0 > 0$ depending only on $\delta$ and $\gamma$ such that the following holds for $N \ge N_0$. Let $x_0 \in \bulk_N(\delta)$, set $\varrho = \varrho_N(x_0)$, and let $0 < s \le \gamma \sqrt{\log N}$. Then the interval defined by $J = (x_0, x_0 + s/(2\varrho))$ satisfies
\begin{equation}\label{e:onehole}
\Big| \frac{\Pgoe_N(J)}{q_1(s)} - 1 \Big| \le C e^{C s} N^{-1/2} , \qquad \Big| \frac{\Dgue_N(J)}{D_+(s/4) D_-(s/4)} - 1 \Big| \le C e^{C s} N^{-1/2} .
\end{equation}
\end{proposition}

Before giving the proof, we record a standard bound for determinants. We let $\| Z \|_1$ and $\| Z \|_2$ denote the trace norm and the Hilbert--Schmidt norm of a trace class operator $Z$.

\begin{lemma}\label{l:detbound}
Let $Z$ be a trace class operator on a Hilbert space with $\| Z \|_2 \le 1/2$, and let $(y_k)$ denote its eigenvalues, repeated according to algebraic multiplicity. We define $\log \det(\Id - Z) = \sum_k \log(1 - y_k)$, where $\log$ denotes the principal branch of the logarithm. Then
\begin{equation}\label{e:detbound}
\big| \log \det(\Id - Z) + \Tr Z \big| \le \| Z \|_2^2 .
\end{equation}
\end{lemma}

\begin{proof}
Recall that, by Lidskii's theorem,
\begin{equation}
\Tr Z = \sum_k y_k
\end{equation}
and
\begin{equation}
\det(\Id - Z) = \prod_k (1 - y_k) ,
\end{equation}
and that, by Weyl's inequality (see \cite{Simon2005}),
\begin{equation}
\sum_k |y_k|^2 \le \| Z \|_2^2 .
\end{equation}
In particular, $|y_k| \le 1/2$ for all $k$. The claim now follows from the elementary inequality $|\log(1 - y) + y| \le |y|^2$ for complex $y$ with $|y| \le 1/2$.
\end{proof}

\begin{proof}[Proof of \zcref{p:onehole}]
Set $\ell = s/2$. Then $J = (x_0, x_0 + \ell/\varrho)$ and
\begin{equation}
L(J) = \sqrt{2N} \ell / \varrho \le C s .
\end{equation}
Since $s \le \gamma \sqrt{\log N}$, we may assume that $\overline J \subset \bulk_N(\delta/2)$, $L(J) \le N^{1/8}$, and $C e^{C s} N^{-1/2} \le N^{-1/4}$ for every fixed $C$, by taking $N_0$ large. We use the results of \zcref{s:bulk,s:inverse,s:endpoint} with $\delta / 2$ in place of $\delta$.

We define a map from $L^2(J)$ to $L^2(0, \ell)$ by
\begin{equation}
(U f)(u) = \varrho^{-1/2} f(x_0 + u/\varrho) .
\end{equation}
This map is unitary. Let $\mathcal K_\ell$ denote the integral operator on $L^2(0, \ell)$ with kernel
\begin{equation}
\mathcal K(u, v) = \varrho^{-1} K_N(x_0 + u/\varrho, x_0 + v/\varrho) .
\end{equation}
Note that $U K_J U^{-1}$ coincides with this operator. We abbreviate $S_\ell = S_{(0, \ell)}$, and we set $\Xi = \mathcal K_\ell - S_\ell$. By \zcref{l:localsine}, we have $|\Xi(u, v)| \le C N^{-1/2}$ for $u, v \in [0, \ell]$. Further, \zcref{p:inverse} implies that $\| (\Id - \mathcal K_\ell)^{-1} \|$ and $\| (\Id - S_\ell)^{-1} \|$ are bounded by $C e^{C s}$.

We first prove the second bound in \eqref{e:onehole}. By \eqref{e:Dproduct}, we have $D_+(s/4) D_-(s/4) = \det(\Id - S_\ell)$, and $\Dgue_N(J) = \det(\Id - \mathcal K_\ell)$. Set $Z = (\Id - S_\ell)^{-1} \Xi$. Then
\begin{equation}
\det(\Id - \mathcal K_\ell) = \det(\Id - S_\ell) \det(\Id - Z) .
\end{equation}

We have $\| \Xi \|_2 \le C \ell N^{-1/2}$ and $\| Z \|_2 \le C e^{C s} N^{-1/2}$. The operators $\mathcal K_\ell$ and $S_\ell$ are positive and have continuous kernels, so their traces are the integrals of their kernels over the diagonal. Therefore, $|\Tr \Xi| \le C \ell N^{-1/2}$. Writing $(\Id - S_\ell)^{-1} = \Id + S_\ell (\Id - S_\ell)^{-1}$, we also have
\begin{equation}
\begin{split}
|\Tr Z| & \le |\Tr \Xi| + |\Tr( S_\ell (\Id - S_\ell)^{-1} \Xi )| \\
& \le |\Tr \Xi| + \| S_\ell \|_2 \| (\Id - S_\ell)^{-1} \| \| \Xi \|_2 \le C e^{C s} N^{-1/2} ,
\end{split}
\end{equation}
where we used $\| S_\ell \|_2 \le \ell / \pi$. Then \zcref{l:detbound} implies that $|\log \det(\Id - Z)| \le C e^{C s} N^{-1/2}$, which gives the second bound in \eqref{e:onehole}.

Next, we compare the endpoint matrices. We define
\begin{equation}
G = (\Id - K_J)^{-1} (\1_J g_{x_0}) .
\end{equation}
The endpoint matrix of $J$ is then the number $\Amat_N(J) = 1 - \Delta_1 G$. Set
\begin{equation}
\widetilde g(u) = g_{x_0}(x_0 + u/\varrho)
\end{equation}
and
\begin{equation}
\widetilde G(u) = G(x_0 + u/\varrho)
\end{equation}
for $u \in (0, \ell)$. Using \eqref{e:resolventidentity} and the change of variables $z = x_0 + v/\varrho$, we find that
\begin{equation}
\widetilde G = \widetilde g + \mathcal K_\ell \widetilde G ,
\end{equation}
and this identity extends to $u \in \{0, \ell\}$.

Let $G_\sine = (\Id - S_\ell)^{-1} g_\sine$. By \zcref{c:gt}(c), we have $|\widetilde g(u) - g_\sine(u)| \le C (1 + \ell) N^{-1/2}$ for $u \in (0, \ell)$. Note that
\begin{equation}
\widetilde G - G_\sine = (\Id - \mathcal K_\ell)^{-1} \big( (\widetilde g - g_\sine) + \Xi G_\sine \big)
\end{equation}
and that $\| G_\sine \|_2 \le C e^{C s} \ell^{1/2}$. Therefore,
\begin{equation}
\| \widetilde G - G_\sine \|_2 \le C e^{C s} N^{-1/2} .
\end{equation}
For $u \in \{0, \ell\}$, we then have
\begin{equation}
\begin{split}
\big| \widetilde G(u) - G_\sine(u) \big| & \le |\widetilde g(u) - g_\sine(u)| + \int_0^\ell |\Xi(u, v)| |\widetilde G(v)| \dd v \\
& \quad + \int_0^\ell |S(u - v)| |\widetilde G(v) - G_\sine(v)| \dd v \\
& \le C e^{C s} N^{-1/2} ,
\end{split}
\end{equation}
by the Cauchy--Schwarz inequality. Therefore, by \zcref{l:TW},
\begin{equation}\label{e:Acompare}
\big| \Amat_N(J) - \mu(s) \big| = \big| \Amat_N(J) - \Amat_\sine(\ell) \big| \le C e^{C s} N^{-1/2} .
\end{equation}

We now conclude. By \zcref{c:exact}, \zcref{p:endpoint}, \eqref{e:Acompare}, and \zcref{l:q1}(b), we have
\begin{equation}
\frac{\Pgoe_N(J)^2}{\Dgue_N(J)} = \det \Mmat_N^\sharp(J) = \mu(s) + O\big( e^{C s} N^{-1/2} \big) = \mu(s) \big( 1 + O(e^{C s} N^{-1/2}) \big) .
\end{equation}
Combining this with the second bound in \eqref{e:onehole} and $D_+(s/4) D_-(s/4) \mu(s) = q_1(s)^2$, we find that $\Pgoe_N(J)^2 = q_1(s)^2 (1 + O(e^{C s} N^{-1/2}))$. Taking square roots, we obtain the first bound in \eqref{e:onehole}.
\end{proof}

We now translate \zcref{p:onehole} to eigenvalue coordinates. Recall from the introduction that $E_{1, N}(A)$ denotes the probability that $H_N$ has no eigenvalue in $A$, and that $\sigma(y) = \sqrt{4 - y^2}$.

\begin{corollary}\label{c:onehole}
Let $\delta \in (0, 1)$ and $\gamma > 0$. There exist $C, N_0 > 0$ depending only on $\delta$ and $\gamma$ such that for $N \ge N_0$, all $y \in [-2 + \delta, 2 - \delta]$, and all $0 < s \le \gamma \sqrt{\log N}$,
\begin{equation}\label{e:oneholelambda}
\Big| E_{1, N} \Big( \Big( y, y + \frac{s}{N \sigma(y)} \Big) \Big) - q_1(s) \Big| \le C e^{C s} N^{-1/2} q_1(s) .
\end{equation}
\end{corollary}

\begin{proof}
Set $x_0 = \sqrt{N/2} \, y$. Then $x_0 \in \bulk_N(\delta/2)$, $\varrho_N(x_0) = \sqrt{N/2} \, \sigma(y)$, and the image of the interval $(y, y + s/(N \sigma(y)))$ under $\lambda \mapsto \sqrt{N/2} \, \lambda$ is $(x_0, x_0 + s/(2 \varrho_N(x_0)))$. The claim therefore follows from \zcref{p:onehole}.
\end{proof}

\chapter{Several intervals}\label{s:severalintervals}

In this section, we prove two estimates for unions of intervals, which are used in the proof of \zcref{t:main}. The first states that the hole probability of a union of well-separated intervals factorizes. The second states that the hole probability of an arbitrary union of disjoint intervals is bounded by $e^{C L}$ times the product of the individual hole probabilities. For the GUE, the second estimate holds without the factor $e^{C L}$, by the negative association of determinantal point processes \cite[Lemma~3.8]{BenArousBourgade2013}. For the GOE, the factor $e^{C L}$ comes from the endpoint matrix. This factor is harmless, since $L$ is of order $\sqrt{\log N}$ in our application.

Throughout this section, we fix $\delta \in (0, 1/2]$, an integer $r_0 \ge 1$, and $\gamma > 0$, and we consider sets $J = \bigcup_{j = 1}^r J_j$ as in \eqref{e:Jdef} with
\begin{equation}\label{e:severalassumption}
r \le r_0 , \qquad \overline J \subset \bulk_N(\delta) , \qquad L(J) \le \gamma \sqrt{\log N} .
\end{equation}
The constants $C$, $c$, and $N_0$ depend only on $\delta$, $r_0$, and $\gamma$, and all statements hold for $N \ge N_0$.

\section{The determinantal part}

\begin{lemma}\label{l:fischer}
Let $J', J'' \subset \R$ be disjoint bounded measurable sets. Then
\begin{equation}\label{e:fischer}
\Dgue_N(J' \cup J'') \le \Dgue_N(J') \, \Dgue_N(J'') .
\end{equation}
Moreover, if $J'$ and $J''$ satisfy the assumptions of \zcref{p:inverse} and $\| K_{J' J''} \|_2 \le c e^{-C (L(J') + L(J''))}$, where $K_{J' J''}$ denotes the operator from $L^2(J'')$ to $L^2(J')$ with kernel $K_N(x, y)$, then
\begin{equation}\label{e:Dsplit}
\Big| \log \frac{\Dgue_N(J' \cup J'')}{\Dgue_N(J') \, \Dgue_N(J'')} \Big| \le C e^{C (L(J') + L(J''))} \| K_{J' J''} \|_2^2 .
\end{equation}
\end{lemma}

\begin{proof}
With respect to the decomposition $L^2(J' \cup J'') = L^2(J') \oplus L^2(J'')$, we write
\begin{equation}
\Id - K_{J' \cup J''} = \begin{pmatrix} \Id - K_{J'} & - K_{J' J''} \\ - K_{J'' J'} & \Id - K_{J''} \end{pmatrix} .
\end{equation}
Factoring this operator into block triangular operators whose diagonal blocks are $\Id - K_{J'}$ and the Schur complement, and using the multiplicativity of Fredholm determinants, we have
\begin{equation}\label{e:schur}
\frac{\Dgue_N(J' \cup J'')}{\Dgue_N(J') \, \Dgue_N(J'')} = \det(\Id - Z) ,
\end{equation}
where we define
\begin{equation}
Z = (\Id - K_{J''})^{-1/2} K_{J'' J'} (\Id - K_{J'})^{-1} K_{J' J''} (\Id - K_{J''})^{-1/2} .
\end{equation}

Note that the operator $Z$ is trace class and nonnegative. Since $\Id - K_{J' \cup J''}$ is nonnegative, so is its Schur complement $\Id - K_{J''} - K_{J'' J'} (\Id - K_{J'})^{-1} K_{J' J''}$, and therefore $Z \le \Id$. Hence the eigenvalues of $Z$ lie in $[0, 1]$, and $\det(\Id - Z) \le 1$, which proves \eqref{e:fischer}.

We now prove the second claim. Under the additional assumptions, \zcref{p:inverse} gives
\begin{equation}
\| Z \|_1 \le C e^{C (L(J') + L(J''))} \| K_{J' J''} \|_2^2 \le 1/2 .
\end{equation}
Therefore, \eqref{e:Dsplit} follows from
\begin{equation}
|\log \det(\Id - Z)| \le \sum_k |\log (1 - z_k)| \le 2 \| Z \|_1 ,
\end{equation}
where we let $z_k \in [0, 1/2]$ denote the eigenvalues of $Z$.
\end{proof}

\section{Factorization and the quasi-product bound}

We first record a lower bound for the endpoint matrix of a single interval.

\begin{lemma}\label{l:singlelower}
Let $J'$ be an interval satisfying \eqref{e:severalassumption}. Then $\det \Mmat^\sharp_N(J') \ge c \, e^{- C L(J')}$ and $\Amat_N(J') \ge c \, e^{- C L(J')}$.
\end{lemma}

\begin{proof}
We write
\begin{equation}
J' = (x_0, x_0 + s/(2\varrho))
\end{equation}
with $\varrho = \varrho_N(x_0)$, so that $s \le 2 L(J')$. By \zcref{c:exact} and \zcref{p:onehole}, we have
\begin{equation}
\det \Mmat^\sharp_N(J') = \Pgoe_N(J')^2 / \Dgue_N(J') = \mu(s) (1 + O(e^{C s} N^{-1/2}))
\end{equation}
and \zcref{l:q1}(b) gives $\mu(s) \ge c e^{-s/4}$. This yields the first claim for $N \ge N_0$, since $e^{C s} N^{-1/2} \le N^{-1/4}$. The second claim follows from the first and \zcref{p:endpoint}.
\end{proof}

\begin{proposition}\label{p:factorization}
Assume \eqref{e:severalassumption}, and suppose that $\operatorname{sep}(J) \ge \sqrt N$. Then
\begin{equation}\label{e:factorization}
\Big| \frac{\Pgoe_N(J)}{\prod_{j = 1}^r \Pgoe_N(J_j)} - 1 \Big| \le C e^{C L(J)} N^{-1/4} .
\end{equation}
\end{proposition}

\begin{proof}
We write $L = L(J)$ and $\mathsf d = \operatorname{sep}(J)$. We first consider the determinantal part. Set
\begin{equation}
J'_k = J_1 \cup \dots \cup J_{k - 1}
\end{equation}
for $2 \le k \le r$. By \zcref{l:pointwise}(c), we have $|K_N(x, y)| \le C \sqrt N \mathsf d^{-1}$ for $x \in J'_k$ and $y \in J_k$, which implies that
\begin{equation}
\| K_{J'_k J_k} \|_2^2 \le C N \mathsf d^{-2} |J|^2 \le C L^2 \mathsf d^{-2} \le C L^2 N^{-1} .
\end{equation}
Applying \eqref{e:Dsplit} for $k = r, r - 1, \dots, 2$, we find
\begin{equation}\label{e:Dfactor}
\Dgue_N(J) = \Big( \prod_{j = 1}^r \Dgue_N(J_j) \Big) \big( 1 + O(e^{C L} N^{-1}) \big) .
\end{equation}

Next, we consider the endpoint matrices. Let $\Amat_0$ denote the diagonal matrix with entries $\Amat_N(J_j)$, and write $\Amat_N(J) = \Amat_0 + E$. It follows from \zcref{l:offdiagonal} and $\mathsf d \ge \sqrt N$ that the entries of $E$ are bounded by $C e^{C L} N^{-1/4}$ in absolute value. By \zcref{l:singlelower}, the diagonal entries of $\Amat_0$ are at least $c e^{-C L}$. Therefore, we have
\begin{equation}
\det \Amat_N(J) = \det \Amat_0 \det(\Id + \Amat_0^{-1} E) = \Big( \prod_{j = 1}^r \Amat_N(J_j) \Big) \big( 1 + O(e^{C L} N^{-1/4}) \big) .
\end{equation}
In particular, $\det \Amat_N(J) \ge c e^{-C L}$.

We now apply \zcref{p:endpoint} to $J$ and to each $J_j$. Together with \zcref{l:singlelower}, this gives
\begin{equation}
\det \Mmat^\sharp_N(J) = \det \Amat_N(J) (1 + O(e^{C L} N^{-1/2}))
\end{equation}
and
\begin{equation}
\det \Mmat^\sharp_N(J_j) = \Amat_N(J_j)(1 + O(e^{C L} N^{-1/2})) .
\end{equation}
Hence
\begin{equation}\label{e:Mfactor}
\det \Mmat^\sharp_N(J) = \Big( \prod_{j = 1}^r \det \Mmat^\sharp_N(J_j) \Big) \big( 1 + O(e^{C L} N^{-1/4}) \big) .
\end{equation}
Combining \eqref{e:Dfactor} and \eqref{e:Mfactor} with \zcref{c:exact}, we find
\begin{equation}
\Pgoe_N(J)^2 = \prod_j \Pgoe_N(J_j)^2 \, (1 + O(e^{C L} N^{-1/4})) .
\end{equation}
Taking square roots completes the proof.
\end{proof}

\begin{proposition}\label{p:quasi}
Assume \eqref{e:severalassumption}. Then
\begin{equation}\label{e:quasi}
\Pgoe_N(J) \le C e^{C L(J)} \prod_{j = 1}^r \Pgoe_N(J_j) .
\end{equation}
\end{proposition}

\begin{proof}
Combining \zcref{p:endpoint}, \zcref{l:fischer}, \zcref{c:exact}, and \zcref{l:singlelower}, we have
\begin{equation}
\begin{split}
\Pgoe_N(J)^2 & \le C e^{C L(J)} \Dgue_N(J) \le C e^{C L(J)} \prod_{j = 1}^r \Dgue_N(J_j) \\
& = C e^{C L(J)} \prod_{j = 1}^r \frac{\Pgoe_N(J_j)^2}{\det \Mmat^\sharp_N(J_j)} \le C e^{C L(J)} \prod_{j = 1}^r \Pgoe_N(J_j)^2 .
\end{split}
\end{equation}
Taking square roots, we obtain \eqref{e:quasi}.
\end{proof}

We now translate these results to eigenvalue coordinates.

\begin{corollary}\label{c:several}
Let $\delta \in (0, 1)$, $r_0 \ge 1$, and $\gamma > 0$. There exist $C, N_0 > 0$ depending only on $\delta$, $r_0$, and $\gamma$ such that the following holds for $N \ge N_0$. Let $A_1, \dots, A_r \subset [-2 + \delta, 2 - \delta]$ be open intervals with disjoint closures, where $r \le r_0$, and suppose that $L \le \gamma \sqrt{\log N}$, where we set $L = N \sum_j |A_j|$. Then
\begin{equation}\label{e:quasilambda}
E_{1, N} \Big( \bigcup_{j = 1}^r A_j \Big) \le C e^{C L} \prod_{j = 1}^r E_{1, N}(A_j) .
\end{equation}
If, in addition, $\dist(A_i, A_j) \ge N^{-1/2}$ for all $i \neq j$, then
\begin{equation}\label{e:factorlambda}
\Big| E_{1, N} \Big( \bigcup_{j = 1}^r A_j \Big) - \prod_{j = 1}^r E_{1, N}(A_j) \Big| \le C e^{C L} N^{-1/4} \prod_{j = 1}^r E_{1, N}(A_j) .
\end{equation}
\end{corollary}

\begin{proof}
Let $J_j$ denote the image of $A_j$ under $\lambda \mapsto \sqrt{N/2} \, \lambda$, and set $J = \bigcup_j J_j$. These images are intervals, and their union satisfies \eqref{e:severalassumption} with $\delta / 2$ in place of $\delta$. Moreover, we have $L(J) = L$ and
\begin{equation}
\operatorname{sep}(J) = N \min_{i \neq j} \dist(A_i, A_j) .
\end{equation}
So \eqref{e:quasilambda} follows from \zcref{p:quasi}. Under the additional assumption that $\dist(A_i, A_j) \ge N^{-1/2}$ for all $i \neq j$, we have $\operatorname{sep}(J) \ge \sqrt N$, and \eqref{e:factorlambda} follows from \zcref{p:factorization}.
\end{proof}

\chapter{The first moment}\label{s:firstmoment}

In this section, we compute the integral of the one-interval hole probability over the starting point of the interval, at the threshold relevant for the largest gaps. This calculation determines the centering, the scaling, and the constant $\Lambda_I$ in \zcref{t:main}. We work in eigenvalue coordinates, with the notation of \zcref{s:mainresults}. Recall the quantities $\ell_N(x)$ and $\chi_N$ from \eqref{e:overviewell}. For $x \in \R$, we also define $s_N(x) = N \sigma_I \ell_N(x)$, so that
\begin{equation}\label{e:sNdef}
s_N(x) = b_N + \frac{x - \frac98 \log b_N}{a_N} , \qquad \ell_N(x) = \frac{s_N(x)}{N \sigma_I} , \qquad \chi_N = a_N N \sigma_I .
\end{equation}
These definitions are chosen so that, for $i \in \mathcal G_N(I)$,
\begin{equation}\label{e:taushift}
\tau_{i, N} - x = \chi_N \big( \lambda_{i + 1} - \lambda_i - \ell_N(x) \big) .
\end{equation}
Note that $s_N(x) = b_N + O_x(\log \log N / \sqrt{\log N})$, where $O_x$ indicates that the implicit constant depends on $x$.

\begin{proposition}\label{p:firstmoment}
For every $x \in \R$, we have
\begin{equation}\label{e:firstmoment}
\lim_{N \to \infty} \chi_N \int_{y_-}^{y_+ - \ell_N(x)} E_{1, N} \big( (y, y + \ell_N(x)) \big) \dd y = \Lambda_I e^{-x} .
\end{equation}
Moreover, there exist $C_x, N_x > 0$ such that for all $N \ge N_x$,
\begin{equation}\label{e:firstsup}
\sup_{y \in [y_-, y_+ - \ell_N(x)]} \chi_N \, E_{1, N} \big( (y, y + \ell_N(x)) \big) \le C_x \log N .
\end{equation}
\end{proposition}

\begin{proof}
Throughout the proof, $x$ is fixed, and we abbreviate $s_N = s_N(x)$ and $\ell_N = \ell_N(x)$. We begin with the value of $q_1$ at $s_N$. Recall that $F(b_N) = \log N$, $F'(b_N) = a_N$, and $F'' = 1/32$. Taylor's theorem then gives
\begin{equation}\label{e:FsN}
F(s_N) = \log N + x - \frac98 \log b_N + \frac{1}{64} \Big( \frac{x - \frac98 \log b_N}{a_N} \Big)^2 = \log N + x - \frac98 \log b_N + o(1) ,
\end{equation}
where we used $a_N \ge c \sqrt{\log N}$. Using \zcref{l:q1}(a), \eqref{e:FsN}, and $s_N / b_N \to 1$, we have
\begin{equation}\label{e:q1sN}
q_1(s_N) = \kappa_1 s_N^{-1/8} e^{-F(s_N)} (1 + o(1)) = \frac{\kappa_1 b_N e^{-x}}{N} (1 + o(1)) .
\end{equation}

For $y \in I$, we set
\begin{equation}
\Psi(y) = \sigma(y) / \sigma_I \ge 1 ,
\end{equation}
and for $y \in [y_-, y_+ - \ell_N]$, we set
\begin{equation}
s(y) = N \sigma(y) \ell_N = s_N \Psi(y) ,
\end{equation}
so that
\begin{equation}
(y, y + \ell_N) = (y, y + s(y)/(N \sigma(y))) .
\end{equation}
Since $I \subset (-2, 2)$ is compact and $s(y) \le C \sqrt{\log N}$, \zcref{c:onehole} gives
\begin{equation}\label{e:Ereplace}
E_{1, N}\big( (y, y + \ell_N) \big) = q_1\big( s_N \Psi(y) \big) (1 + o(1))
\end{equation}
uniformly in $y \in [y_-, y_+ - \ell_N]$.

Next, \eqref{e:Ereplace} and \eqref{e:q1sN} imply that
\begin{equation}
\chi_N E_{1, N}((y, y + \ell_N)) \le C \chi_N q_1(s_N) \le C_x a_N b_N ,
\end{equation}
where we used that $q_1$ is nonincreasing and $\Psi \ge 1$. This implies \eqref{e:firstsup}, since $a_N b_N \le 2 \log N$ by \eqref{e:abdef}.

We now prove \eqref{e:firstmoment}. Let $d_0 \in (0, |I|/2)$ be a small constant, which will be chosen below depending only on $I$, and let $\mathcal U$ denote the set of $y \in I$ with $\dist(y, \partial_* I) < d_0$. Since $\Psi$ is continuous on $I$ and attains the value $1$ only on $\partial_* I$, there exists $c_0 > 0$ such that $\Psi \ge 1 + c_0$ on $I \setminus \mathcal U$. It follows from \zcref{l:q1}(a) and \eqref{e:FsN} that
\begin{equation}
q_1\big( (1 + c_0) s_N \big) \le C e^{- (1 + c_0)^2 s_N^2 / 64} \le N^{-(1 + c_0)^2 + o(1)} ,
\end{equation}
so \eqref{e:Ereplace} and the monotonicity of $q_1$ imply that the contribution of $I \setminus \mathcal U$ to the left side of \eqref{e:firstmoment} is bounded by $C \chi_N N^{-(1 + c_0)^2 + o(1)} \to 0$.

Fix $\xi \in \partial_* I$. Recall that
\begin{equation}
|\xi| = \max(|y_-|, |y_+|) > 0 ,
\end{equation}
since $I$ is nondegenerate. We parametrize the points of $\mathcal U$ near $\xi$ as $y = \xi - \sgn(\xi) t$ with $t \in [0, d_0)$, so that $t$ is the distance from $y$ to $\xi$, and $y$ moves into the interior of $I$ as $t$ increases. Note that $\sigma'(\xi) = - \xi / \sigma_I$, which gives
\begin{equation}
\Psi\big( \xi - \sgn(\xi) t \big) = 1 + \frac{|\xi|}{\sigma_I^2} \, t + O(t^2) .
\end{equation}
We choose $d_0$ so small that the function $t \mapsto \Psi(\xi - \sgn(\xi) t)$ is increasing on $[0, d_0)$, with derivative between $|\xi| / (2 \sigma_I^2)$ and $2 |\xi| / \sigma_I^2$.

We now change variables by setting
\begin{equation}\label{e:zdef}
z = (\log N) \big( \Psi(y) - 1 \big) ,
\end{equation}
so that $s(y) = s_N (1 + z / \log N)$, and $\dd t = \sigma_I^2 (|\xi| \log N)^{-1} (1 + O(t)) \dd z$. In the integral, $t$ ranges over $[0, d_0)$ if $\xi = y_-$, and over $[\ell_N, d_0)$ if $\xi = y_+$. In both cases, we let $[\underline z_N, \overline z_N)$ denote the corresponding range of $z$. We have
\begin{equation}
0 \le \underline z_N \le C \ell_N \log N \to 0
\end{equation}
and $\overline z_N \ge c \log N$.

Setting $w = z / \log N \ge 0$, we have
\begin{equation}\label{e:Fincrement}
F\big( s_N (1 + w) \big) - F(s_N) = \frac{s_N^2}{64} (2 w + w^2) + \frac{s_N}{8} w .
\end{equation}
By \eqref{e:FsN}, we have $s_N^2 / 64 = \log N + O(\sqrt{\log N})$. Therefore, the right side of \eqref{e:Fincrement} equals $2z + o(1)$ uniformly for $z$ in compact sets. Further, it is at least $z$ for all $z \ge 0$ when $N$ is large. Combining this with \zcref{l:q1}(a), which shows that the ratio $q_1(s) / (\kappa_1 s^{-1/8} e^{-F(s)})$ takes values in $[1/2, 2]$ for $s \ge s_N$ and $N$ large, we find
\begin{equation}\label{e:qratio}
\lim_{N \to \infty} \frac{q_1(s_N(1 + z/\log N))}{q_1(s_N)} = e^{-2z} , \qquad \frac{q_1(s_N(1 + z/\log N))}{q_1(s_N)} \le 4 e^{-z} ,
\end{equation}
where the limit is locally uniform in $z \ge 0$, and the bound holds for all $z \ge 0$ and $N$ large.

It follows from \eqref{e:Ereplace} that the contribution of the part of $\mathcal U$ near $\xi$ to the left side of \eqref{e:firstmoment} is
\begin{equation}
(1 + o(1)) \, \chi_N \, q_1(s_N) \, \frac{\sigma_I^2}{|\xi| \log N} \int_{\underline z_N}^{\overline z_N} \frac{q_1(s_N(1 + z/\log N))}{q_1(s_N)} \big( 1 + O(t) \big) \dd z .
\end{equation}
By \eqref{e:qratio} and dominated convergence, the integral converges to
\begin{equation}
\int_0^\infty e^{-2z} \dd z = 1/2 .
\end{equation}
Using \eqref{e:q1sN} and $\chi_N = a_N N \sigma_I$, we find that the contribution converges to
\begin{equation}
\lim_{N \to \infty} \frac{a_N b_N}{2 \log N} \cdot \kappa_1 \frac{\sigma_I^3}{|\xi|} e^{-x} = \kappa_1 \frac{\sigma_I^3}{|\xi|} e^{-x} ,
\end{equation}
where we used that $a_N b_N / (2 \log N) \to 1$, which follows from \eqref{e:abdef}. Summing over $\xi \in \partial_* I$, we obtain \eqref{e:firstmoment}.
\end{proof}

\begin{remark}\label{r:heuristic}
The proof of \zcref{p:firstmoment} explains the form of the centering in \zcref{t:main}. Heuristically, the integral of $E_{1, N}((y, y + \ell))$ over $y$ is the expected value of $\sum_i (\lambda_{i + 1} - \lambda_i - \ell)_+$, so the expected number of gaps longer than $\ell$ is minus its derivative in $\ell$. With $\ell = s / (N \sigma_I)$, the proof shows that the integral is approximately $q_1(s) \sigma_I^2 / (2 |\xi| \log N)$ for each $\xi \in \partial_* I$, and differentiating $q_1(s) \approx \kappa_1 s^{-1/8} e^{-F(s)}$ produces a factor $F'(s) \approx s/32$. So the expected number of gaps longer than $s/(N \sigma_I)$ is of order $N s \, q_1(s) / \log N$, which is of order $N q_1(s) / s$ since $s^2 \approx 64 \log N$. This number is of order one when $N q_1(s) \approx s \approx b_N$, or equivalently when $F(s) \approx \log N - (9/8) \log b_N$. The linear term $s/8$ in $F$, which comes from the term $\mp t/2$ in \eqref{e:ehrhardtintro}, produces the constant $-4$ in \eqref{e:firstorder}. By contrast, for the GUE the corresponding exponent $s^2/32$ has no linear term.
\end{remark}

\chapter{Factorial moments and the proof of \texorpdfstring{\zcref{t:main}}{Theorem 1.1}}\label{s:factorial}

In this section, we complete the proofs of \zcref{t:main} and \zcref{c:ordered}. We follow the approach of Feng and Wei \cite{FengWei2025}, who reduced the Poisson convergence to the convergence of the moments in \eqref{e:positivemoments} below; we state and prove this reduction as \zcref{l:poisson} in \zcref{s:poisson}. The new input is the use of the estimates for several intervals from \zcref{s:severalintervals} in place of the negative association of determinantal processes used in \cite{FengWei2025}.

\section{The positive-part moments}

Fix $k \ge 1$ and $\mathbf x = (x_1, \dots, x_k) \in \R^k$, and set $\ell_j = \ell_N(x_j)$, with $\ell_N(x)$ as in \eqref{e:sNdef}. We work with $N$ sufficiently large that $0 < \ell_j < |I|$ for every $j$. We define
\begin{equation}\label{e:positivemoments}
M_{N, k}(\mathbf x) = \E \sum_{\substack{i_1, \dots, i_k \in \mathcal G_N(I) \\ \text{distinct}}} \prod_{j = 1}^k \big( \tau_{i_j, N} - x_j \big)_+ ,
\end{equation}
where we write $(t)_+ = \max(t, 0)$. For a realization of the eigenvalues, we let $\mathcal Y_N$ denote the set of $\mathbf y = (y_1, \dots, y_k) \in \prod_{j = 1}^k [y_-, y_+ - \ell_j]$ for which there exist distinct $i_1, \dots, i_k \in \mathcal G_N(I)$ such that
\begin{equation}\label{e:inside}
[y_j, y_j + \ell_j] \subset (\lambda_{i_j}, \lambda_{i_j + 1}) , \qquad 1 \le j \le k .
\end{equation}

\begin{lemma}\label{l:volume}
We have
\begin{equation}\label{e:volume}
M_{N, k}(\mathbf x) = \chi_N^k \int_{\prod_j [y_-, y_+ - \ell_j]} \Prob(\mathbf y \in \mathcal Y_N) \dd \mathbf y .
\end{equation}
\end{lemma}

\begin{proof}
Consider a gap $(\lambda_i, \lambda_{i + 1})$ and $\ell > 0$. The set of $y$ such that $[y, y + \ell] \subset (\lambda_i, \lambda_{i + 1})$ is an interval of length $(\lambda_{i + 1} - \lambda_i - \ell)_+$. When $i \in \mathcal G_N(I)$, this interval is a subset of $[y_-, y_+ - \ell]$. Given $\mathbf y \in \mathcal Y_N$, the indices $i_1, \dots, i_k$ in \eqref{e:inside} are determined by $\mathbf y$, since the gaps are disjoint. Therefore, $\mathcal Y_N$ is the disjoint union, over ordered $k$-tuples of distinct indices in $\mathcal G_N(I)$, of products of such intervals, and
\begin{equation}
|\mathcal Y_N| = \sum_{\substack{i_1, \dots, i_k \in \mathcal G_N(I) \\ \text{distinct}}} \prod_{j = 1}^k \big( \lambda_{i_j + 1} - \lambda_{i_j} - \ell_j \big)_+ .
\end{equation}
By \eqref{e:taushift}, the right side equals $\chi_N^{-k}$ times the sum in \eqref{e:positivemoments}. Taking expectations and using Fubini's theorem, we obtain \eqref{e:volume}.
\end{proof}

Note that the event $\{ \mathbf y \in \mathcal Y_N \}$ implies that the set $\bigcup_j (y_j, y_j + \ell_j)$ contains no eigenvalue. The converse holds when the intervals are separated, provided that every interval of moderate length in $I$ contains an eigenvalue. To make this precise, we set
\begin{equation}\label{e:etaN}
\eta_N = N^{-1/3} ,
\end{equation}
and we let $\mathcal R_N$ denote the event that every closed interval $B \subset I$ with $|B| \ge \eta_N$ contains an eigenvalue of $H_N$.

\begin{lemma}\label{l:bridges}
For every $D > 0$, there exists $N_0 > 0$ such that $\Prob(\mathcal R_N^c) \le N^{-D}$ for $N \ge N_0$.
\end{lemma}

\begin{proof}
Let $\gamma > 0$ be a parameter, which will be chosen at the end of the proof. Let $\delta > 0$ be such that $I \subset [-2 + \delta, 2 - \delta]$, and set $s = \gamma \sqrt{\log N}$. We define
\begin{equation}
B_m = [y_- + m \eta_N / 2, y_- + (m + 1) \eta_N/2]
\end{equation}
for the integers $m \ge 0$ with $B_m \subset I$; there are at most $2 |I| N^{1/3}$ of them. Every closed interval $B \subset I$ with $|B| \ge \eta_N$ contains one of the $B_m$.

Let $y$ denote the left endpoint of $B_m$. Since $s / (N \sigma(y)) \le \eta_N / 2$ for $N \ge N_0$, the interval $(y, y + s/(N \sigma(y)))$ contains no eigenvalue whenever $B_m$ contains none. Using \zcref{c:onehole} and \zcref{l:q1}(a), we find that the hole probability of this interval is bounded by
\begin{equation}
2 q_1(s) \le C e^{-F(s)} \le C N^{-\gamma^2/64} .
\end{equation}
A union bound over $m$ gives $\Prob(\mathcal R_N^c) \le C N^{1/3 - \gamma^2/64}$, and we choose $\gamma$ so that $\gamma^2 / 64 > D + 1$.
\end{proof}

\begin{remark}
\zcref{l:bridges} also follows from the rigidity of eigenvalues proved in \cite[Theorem~2.2]{ErdosYauYin2012}, after a rescaling of the GOE by the factor $(1 + 1/N)^{-1/2}$ that makes the row sums of the variance matrix equal to one. However, the argument above requires only the one-interval estimate.
\end{remark}

\begin{proposition}\label{p:moments}
For every $k \ge 1$ and $\mathbf x \in \R^k$, we have
\begin{equation}\label{e:momentslimit}
\lim_{N \to \infty} M_{N, k}(\mathbf x) = \prod_{j = 1}^k \Lambda_I e^{-x_j} .
\end{equation}
\end{proposition}

\begin{proof}
We define
\begin{equation}
\mathcal H_j(y) = E_{1, N}\big( (y, y + \ell_j) \big) , \qquad \mathcal H(\mathbf y) = E_{1, N} \Big( \bigcup_{j = 1}^k (y_j, y_j + \ell_j) \Big) .
\end{equation}
By \zcref{p:firstmoment}, we have
\begin{equation}\label{e:EjAj}
\lim_{N \to \infty} \chi_N \int_{y_-}^{y_+ - \ell_j} \mathcal H_j(y) \dd y = \Lambda_I e^{-x_j} , \qquad \sup_{y \in [y_-, y_+ - \ell_j]} \chi_N \mathcal H_j(y) \le C \log N .
\end{equation}
Here, and for the rest of this proof, the constants $C$ may depend on $k$, $\mathbf x$, and $I$. Let $\mathcal S_N$ denote the set of $\mathbf y \in \prod_j [y_-, y_+ - \ell_j]$ such that
\begin{equation}\label{e:separated}
|y_i - y_j| \ge 4 \eta_N \quad (i \neq j) , \qquad y_j - y_- \ge 4 \eta_N , \qquad y_+ - (y_j + \ell_j) \ge 4 \eta_N ,
\end{equation}
and let $\mathcal S_N^c$ denote its complement in $\prod_j [y_-, y_+ - \ell_j]$. We may assume that $\ell_j \le \eta_N$ for all $j$, since $\ell_j \le C \sqrt{\log N} / N$.

We first bound the integral of the product of the $\mathcal H_j$ over $\mathcal S_N^c$. The set $\mathcal S_N^c$ is covered by the sets where $|y_i - y_j| < 4 \eta_N$ for some $i \neq j$, and the sets where $y_j$ lies within $4 \eta_N$ of $y_-$ or of $y_+ - \ell_j$ for some $j$. To bound the integral over the set where $|y_i - y_j| < 4 \eta_N$, we integrate first in $y_i$, bound $\mathcal H_i$ by its supremum, and integrate the remaining factors over their full ranges. Using \eqref{e:EjAj}, we see that the contribution of this set to $\chi_N^k \int_{\mathcal S_N^c} \prod_j \mathcal H_j(y_j) \dd \mathbf y$ is bounded by $C \eta_N \log N$. The boundary sets are treated in the same way. Summing these contributions, we have
\begin{equation}\label{e:badmass}
\chi_N^k \int_{\mathcal S_N^c} \prod_{j = 1}^k \mathcal H_j(y_j) \dd \mathbf y \le C \eta_N \log N .
\end{equation}

We now prove the upper bound in \eqref{e:momentslimit}. Suppose first that two of the intervals $[y_j, y_j + \ell_j]$ intersect. Then they cannot be contained in two disjoint gaps, so $\Prob(\mathbf y \in \mathcal Y_N) = 0$. Otherwise, we have
\begin{equation}
\Prob(\mathbf y \in \mathcal Y_N) \le \mathcal H(\mathbf y) ,
\end{equation}
and the intervals $(y_j, y_j + \ell_j)$ have disjoint closures and lie in $I$. Set
\begin{equation}
L = N \sum_j \ell_j \le C \sqrt{\log N} .
\end{equation}
By \eqref{e:quasilambda}, we have
\begin{equation}
\mathcal H(\mathbf y) \le C e^{C \sqrt{\log N}} \prod_j \mathcal H_j(y_j) .
\end{equation}
When moreover $\mathbf y \in \mathcal S_N$, the intervals are separated by at least $3 \eta_N \ge N^{-1/2}$, and \eqref{e:factorlambda} gives
\begin{equation}
\mathcal H(\mathbf y) = (1 + O(e^{C \sqrt{\log N}} N^{-1/4})) \prod_j \mathcal H_j(y_j) .
\end{equation}

Inserting these bounds into \eqref{e:volume} and using \eqref{e:badmass}, we find
\begin{equation}
M_{N, k}(\mathbf x) \le \big( 1 + O(e^{C \sqrt{\log N}} N^{-1/4}) \big) \prod_{j = 1}^k \Big( \chi_N \int_{y_-}^{y_+ - \ell_j} \mathcal H_j \Big) + C e^{C \sqrt{\log N}} \eta_N \log N .
\end{equation}
By \eqref{e:EjAj}, the right side converges to $\prod_j \Lambda_I e^{-x_j}$.

To prove the lower bound, suppose that $\mathbf y \in \mathcal S_N$, that the set $\bigcup_j (y_j, y_j + \ell_j)$ contains no eigenvalue, and that $\mathcal R_N$ holds. We order the intervals from left to right. The interval between $y_-$ and the first prescribed interval, the intervals between consecutive prescribed intervals, and the interval between the last prescribed interval and $y_+$ all have length at least $3 \eta_N$ and lie in $I$, so each contains an eigenvalue. Further, the points $y_j$ and $y_j + \ell_j$ are almost surely not eigenvalues. Hence each prescribed interval $[y_j, y_j + \ell_j]$ is contained in a gap $(\lambda_i, \lambda_{i + 1})$ with $\lambda_i, \lambda_{i + 1} \in I$, and different prescribed intervals belong to different gaps. This shows that $\mathbf y \in \mathcal Y_N$, and therefore
\begin{equation}
\Prob(\mathbf y \in \mathcal Y_N) \ge \mathcal H(\mathbf y) - \Prob(\mathcal R_N^c) , \qquad \mathbf y \in \mathcal S_N .
\end{equation}

Using \eqref{e:volume}, \eqref{e:factorlambda}, \zcref{l:bridges} with $D = k + 1$, and $\chi_N \le C N \sqrt{\log N}$, we have
\begin{equation}
M_{N, k}(\mathbf x) \ge \big( 1 - O(e^{C \sqrt{\log N}} N^{-1/4}) \big) \chi_N^k \int_{\mathcal S_N} \prod_{j = 1}^k \mathcal H_j(y_j) \dd \mathbf y - C (N \sqrt{\log N})^k N^{-k - 1} .
\end{equation}
Finally, \eqref{e:badmass} implies that $\chi_N^k$ times the difference between the integrals of $\prod_j \mathcal H_j(y_j)$ over $\mathcal S_N$ and over $\prod_j [y_-, y_+ - \ell_j]$ is $o(1)$. By \eqref{e:EjAj}, the latter integral, multiplied by $\chi_N^k$, converges to $\prod_j \Lambda_I e^{-x_j}$. This completes the proof.
\end{proof}

\section{Proofs of the main results}

\begin{proof}[Proof of \zcref{t:main}]
\zcref{p:moments} shows that the point processes $\mathcal X_N$ satisfy the hypothesis of \zcref{l:poisson} with $\Lambda = \Lambda_I$. Hence \zcref{t:main} follows from \zcref{l:poisson}.
\end{proof}

\begin{proof}[Proof of \zcref{c:ordered}]
For $x \in \R$, let $\mathcal X_N((x, \infty))$ denote the number of $i \in \mathcal G_N(I)$ with $\tau_{i, N} > x$. Then
\begin{equation}
\{ \tau^\downarrow_{k, N} \le x \} = \{ \mathcal X_N((x, \infty)) \le k - 1 \} ,
\end{equation}
with the convention that $\tau^{\downarrow}_{k, N} = - \infty$ if $|\mathcal G_N(I)| < k$. By \zcref{t:main}, $\mathcal X_N((x, \infty))$ converges in distribution to a Poisson random variable with mean $\Lambda_I e^{-x}$, which gives \eqref{e:ordered}. Taking $k = 1$, we obtain \eqref{e:gumbel}.

We now prove \eqref{e:firstorder}. Let $\mathcal E_N = \{ \mathcal G_N(I) \neq \varnothing \}$. By \eqref{e:ordered} with $k = 1$, we have $\limsup_{N \to \infty} \Prob(\mathcal E_N^c) \le \exp(- \Lambda_I e^{-x})$ for every $x \in \R$. Letting $x \to -\infty$ shows that $\Prob(\mathcal E_N) \to 1$. Let $\widetilde \tau_{1, N}$ equal $\tau^\downarrow_{1, N}$ on $\mathcal E_N$ and $0$ on its complement. Then \eqref{e:gumbel} implies that $\widetilde \tau_{1, N}$ is tight. On $\mathcal E_N$, the definition \eqref{e:taudef} gives
\begin{equation}
N \sigma_I m_{1, N} = b_N + a_N^{-1} \big( \widetilde \tau_{1, N} - (9/8) \log b_N \big) .
\end{equation}
From \eqref{e:abdef}, we have
\begin{equation}
\begin{gathered}
b_N = 8 \sqrt{\log N} - 4 + O\big( (\log N)^{-1/2} \big) , \\
\frac{1}{a_N} = \frac{4}{\sqrt{\log N + 1/4}} = \frac{4}{\sqrt{\log N}} + O\big( (\log N)^{-3/2} \big) ,
\end{gathered}
\end{equation}
and $\log b_N = (1/2) \log \log N + \log 8 + o(1)$. Inserting these expansions on $\mathcal E_N$ and using $\Prob(\mathcal E_N) \to 1$, we obtain \eqref{e:firstorder}.
\end{proof}

\begin{proof}[Proof of the claims in \zcref{r:universality}]
Given a real symmetric $N \times N$ matrix $M$ with eigenvalues $\mu_1 \le \dots \le \mu_N$, a set $I' \subset \R$, and $k \ge 1$, we let $T_k(M; I')$ denote the $k$-th largest of the gaps $\mu_{i + 1} - \mu_i$ with $\mu_i \in I'$, with $T_k(M; I') = 0$ if there are fewer than $k$ such gaps. We also set
\begin{equation}\label{e:tauhat}
\widehat \tau_k(M; I') = a_N \big( N \sigma_I \, T_k(M; I') - b_N \big) + \frac98 \log b_N ,
\end{equation}
so that the quantity $\widehat \tau_{k, N}$ in \zcref{r:universality} is $\widehat \tau_k(W_N; I)$. Throughout the proof, we fix $k \ge 1$, and we let $F_k(x)$ denote the right side of \eqref{e:ordered}.

We first compare $W_N$ with a Gaussian matrix. Set
\begin{equation}
\theta_N = (1 + 1/N)^{-1/2}
\end{equation}
and $G_N = \theta_N H_N$. The entries $(G_N)_{ij}$, $i \le j$, are independent centered Gaussian random variables with variance $(1 + \1_{i = j})/(N + 1)$. Hence every row of the variance matrix of $G_N$ sums to $1$, and $G_N$ is the GOE matrix in the normalization of \cite[Definition~1.1]{LandonLopattoMarcinek2020}.

Let $\Phi \in C_c^\infty(\R)$, and set $\nu = N / \sqrt{\log N}$ and
\begin{equation}
S_N(t) = \Phi\Big( a_N \sigma_I \sqrt{\log N} \, t - a_N b_N + \frac98 \log b_N \Big) , \qquad t \in \R ,
\end{equation}
so that
\begin{equation}
\Phi(\widehat \tau_k(M; I)) = S_N(\nu \, T_k(M; I)) .
\end{equation}
The derivatives of $S_N$ of order at most five are bounded by $C (\log N)^5$, since $a_N \sigma_I \sqrt{\log N} \le C \log N$. Using \cite[Corollary~1.6]{LandonLopattoMarcinek2020}, whose error term involves derivatives of the test function of order at most five, we find
\begin{equation}\label{e:LLMcompare}
\big| \E \Phi\big( \widehat \tau_k(W_N; I) \big) - \E \Phi\big( \widehat \tau_k(G_N; I) \big) \big| \le C N^{-c} (\log N)^5 .
\end{equation}

Next, we show that $\Prob(\widehat \tau_k(G_N; I) \le x) \to F_k(x)$ for all $x \in \R$. Set $I_N = \theta_N^{-1} I$. The matrix $G_N$ has eigenvalues $\theta_N \lambda_i$, so $T_k(G_N; I) = \theta_N T_k(H_N; I_N)$. Fix $x \in \R$ and $\eta > 0$. By \eqref{e:tauhat} and \eqref{e:sNdef}, the events $\{ \widehat \tau_k(G_N; I) > x \}$ and $\{ T_k(H_N; I_N) > \ell_N(x) / \theta_N \}$ coincide for $N$ large. Note that $\ell_N(x + \eta) - \ell_N(x) = \eta / \chi_N$ is much larger than $\ell_N(x) (\theta_N^{-1} - 1) \le C \sqrt{\log N} / N^2$. Hence, for $N$ large, we have
\begin{equation}
\ell_N(x) \le \ell_N(x) / \theta_N \le \ell_N(x + \eta) ,
\end{equation}
and therefore
\begin{equation}\label{e:tausandwich}
\Prob\big( \widehat \tau_k(H_N; I_N) > x + \eta \big) \le \Prob\big( \widehat \tau_k(G_N; I) > x \big) \le \Prob\big( \widehat \tau_k(H_N; I_N) > x \big) .
\end{equation}

It remains to compare $\widehat \tau_k(H_N; I_N)$ with $\tau^\downarrow_{k, N}$. Let $x' \in \R$. The events $\{ \widehat \tau_k(H_N; I_N) > x' \}$ and $\{ \tau^\downarrow_{k, N} > x' \}$ can differ only if there exists a gap $(\lambda_i, \lambda_{i + 1})$ of length at least $\ell_N(x')$ such that exactly one of the conditions $\lambda_i \in I_N$ and $i \in \mathcal G_N(I)$ holds. The closure of such a gap contains a point within distance $2/N$ of $y_-$ or of $y_+$, since $|\theta_N^{-1} y_\pm - y_\pm| \le 2/N$. A gap of length at least $\ell_N(x')$ whose closure contains a point within distance $2/N$ of $y_\pm$ contains one of the intervals
\begin{equation}
\Big( y_\pm - \frac{\ell_N(x')}{2} + \frac2N , \, y_\pm - \frac2N \Big) , \qquad \Big( y_\pm + \frac2N , \, y_\pm + \frac{\ell_N(x')}{2} - \frac2N \Big) .
\end{equation}

These four intervals lie in $[-2 + \delta, 2 - \delta]$ for some $\delta > 0$ depending on $I$. Further, $\sigma(y) \ge \sigma_I - C \ell_N(x')$ on them, so each has the form $(y, y + s/(N \sigma(y)))$ with $s \ge s_N(x')/2 - C$, where we recall that
\begin{equation}
s_N(x') = N \sigma_I \ell_N(x') .
\end{equation}
Using \zcref{c:onehole}, \zcref{l:q1}(a), and the monotonicity of $q_1$, we see that the probability that one of them contains no eigenvalue is bounded by $C q_1(s_N(x')/2 - C) \le N^{-1/4 + o(1)}$. Therefore,
\begin{equation}
|\Prob(\widehat \tau_k(H_N; I_N) > x') - \Prob(\tau^\downarrow_{k, N} > x')| \le N^{-1/4 + o(1)}
\end{equation}
for every fixed $x'$. Inserting this with $x' = x$ and $x' = x + \eta$ into \eqref{e:tausandwich} and using \eqref{e:ordered}, we find that every limit point of $\Prob(\widehat \tau_k(G_N; I) \le x)$ belongs to $[F_k(x), F_k(x + \eta)]$. Letting $\eta \downarrow 0$ and using the continuity of $F_k$, we have
\begin{equation}
\Prob(\widehat \tau_k(G_N; I) \le x) \to F_k(x) .
\end{equation}

Since $F_k$ is the distribution function of a probability measure on $\R$, it follows that
\begin{equation}
\E \Phi(\widehat \tau_k(G_N; I)) \to \int \Phi \dd F_k
\end{equation}
for all $\Phi \in C_c^\infty(\R)$. Then \eqref{e:LLMcompare} implies that the same holds for $W_N$ in place of $G_N$. Convergence of $\E \Phi$ for all $\Phi \in C_c^\infty(\R)$ to the integral against a probability measure implies convergence in distribution, so
\begin{equation}
\Prob(\widehat \tau_k(W_N; I) \le x) \to F_k(x)
\end{equation}
for all $x \in \R$.
\end{proof}

\appendix

\chapter{A criterion for Poisson convergence}\label{s:poisson}

In this appendix, we prove the criterion used in the proof of \zcref{t:main}. It is a variant of \cite[Lemma~1]{FengWei2025}, where the conclusion is stated for half-lines.

\begin{lemma}\label{l:poisson}
Let $\Lambda > 0$, and for each $N$, let $\mathcal X_N = \sum_{i \in \mathcal I_N} \delta_{X_{i, N}}$ be a point process on $\R$ with an almost surely finite index set $\mathcal I_N$. Suppose that for every $k \ge 1$ and $\mathbf x = (x_1, \dots, x_k) \in \R^k$,
\begin{equation}\label{e:poissonhyp}
\lim_{N \to \infty} \E \sum_{\substack{i_1, \dots, i_k \in \mathcal I_N \\ \text{distinct}}} \prod_{j = 1}^k \big( X_{i_j, N} - x_j \big)_+ = \prod_{j = 1}^k \Lambda e^{-x_j} .
\end{equation}
Let $A_1, \dots, A_m \subset \R$ be disjoint intervals, each of the form $(a, b]$ with $a < b$ or $(a, \infty)$. Then $(\mathcal X_N(A_1), \dots, \mathcal X_N(A_m))$ converges in distribution to a vector of independent Poisson random variables with means $\Lambda \int_{A_l} e^{-x} \dd x$, $1 \le l \le m$. Consequently, $\mathcal X_N$ converges in distribution to $\PPP(\Lambda e^{-x} \dd x)$ with respect to the vague topology.
\end{lemma}

\begin{proof}
For $\mathbf x \in \R^k$, we define
\begin{equation}
\mathcal I_N(\mathbf x) = \E \sum_{\substack{i_1, \dots, i_k \in \mathcal I_N \\ \text{distinct}}} \prod_{j = 1}^k \1\{ X_{i_j, N} > x_j \} , \qquad f(x) = \Lambda e^{-x} .
\end{equation}
We first show that $\mathcal I_N(\mathbf x) \to \prod_j f(x_j)$. Given $h > 0$ and $x \in \R$, we set
\begin{equation}
u_{x, h}(t) = h^{-1} \big( (t - x)_+ - (t - x - h)_+ \big) ,
\end{equation}
so that
\begin{equation}\label{e:sandwich}
\1\{ t > x + h \} \le u_{x, h}(t) \le \1\{ t > x \} .
\end{equation}

Expanding the product $\prod_j u_{x_j, h}(X_{i_j, N})$ into $2^k$ terms and applying \eqref{e:poissonhyp} to each of them, we find
\begin{equation}
\lim_{N \to \infty} \E \sum_{\text{distinct}} \prod_{j = 1}^k u_{x_j, h}(X_{i_j, N}) = \prod_{j = 1}^k \frac{f(x_j) - f(x_j + h)}{h} .
\end{equation}
Combining this with \eqref{e:sandwich}, we find
\begin{equation}
\limsup_{N \to \infty} \mathcal I_N(\mathbf x) \le \prod_{j = 1}^k \frac{f(x_j - h) - f(x_j)}{h} , \qquad \liminf_{N \to \infty} \mathcal I_N(\mathbf x) \ge \prod_{j = 1}^k \frac{f(x_j) - f(x_j + h)}{h} ,
\end{equation}
where in the first bound we used \eqref{e:sandwich} with $x_j - h$ in place of $x_j$. Letting $h \downarrow 0$, we conclude that
\begin{equation}
\mathcal I_N(\mathbf x) \to \prod_j (- f'(x_j)) = \prod_j f(x_j) .
\end{equation}

Next, let $k_1, \dots, k_m \ge 0$. We define the falling factorial by
\begin{equation}
(n)_k = n (n - 1) \cdots (n - k + 1) .
\end{equation}
Since the intervals $A_l$ are disjoint, $\E \prod_l (\mathcal X_N(A_l))_{k_l}$ is the expected number of families of distinct indices $(i_{l, p})_{1 \le l \le m, 1 \le p \le k_l}$ with $X_{i_{l, p}, N} \in A_l$ for all $l$ and $p$. To compute this expectation, we write
\begin{equation}
\1\{ t \in (a, b] \} = \1\{ t > a \} - \1\{ t > b \}
\end{equation}
and
\begin{equation}
\1\{ t \in (a, \infty) \} = \1\{ t > a \} ,
\end{equation}
and we expand the product of these indicators. This expresses $\E \prod_l (\mathcal X_N(A_l))_{k_l}$ as a finite linear combination of the quantities $\mathcal I_N(\mathbf x)$, with $\mathbf x$ having coordinates among the endpoints of the $A_l$. Using the first part of the proof, we have
\begin{equation}
\lim_{N \to \infty} \E \prod_{l = 1}^m (\mathcal X_N(A_l))_{k_l} = \prod_{l = 1}^m \Big( \Lambda \int_{A_l} e^{-x} \dd x \Big)^{k_l} ,
\end{equation}
which is the corresponding factorial moment of the claimed Poisson vector. The method of moments then gives the convergence in distribution of $(\mathcal X_N(A_1), \dots, \mathcal X_N(A_m))$, since a vector of independent Poisson random variables is determined by its moments, and moments are finite linear combinations of factorial moments.

Finally, let $\mathcal X$ be a Poisson point process on $\R$ with intensity $\Lambda e^{-x} \dd x$. It is simple and has a nonatomic intensity measure. The convergence of count vectors proved above implies that $\mathcal X_N(B)$ converges in distribution to $\mathcal X(B)$ for every finite union $B$ of disjoint bounded intervals of the form $(a, b]$. This implies local tightness of the counts, convergence of the void probabilities, and convergence of the probabilities of at least two points. The one-dimensional version of Kallenberg's criterion \cite{Kallenberg1983}, as stated in \cite[Theorem~2.2]{BenArousBourgade2013} for point processes on $\R^2$, therefore gives the convergence in distribution of $\mathcal X_N$ to $\mathcal X$ with respect to the vague topology. Intervals of other types are handled by approximation using the expected-count limits above, since the limiting intensity has no atoms; see also \cite[Proposition~2.1]{BenArousBourgade2013} for the same deduction. This completes the proof.
\end{proof}

\backmatter

\setlength{\bibsep}{3pt plus 1pt minus 1pt}
\bibliographystyle{plainnat}
\bibliography{references}

@article{BenArousBourgade2013,
  author        = {Ben Arous, G{\'e}rard and Bourgade, Paul},
  title         = {Extreme gaps between eigenvalues of random matrices},
  journal       = {Ann. Probab.},
  volume        = {41},
  number        = {4},
  pages         = {2648--2681},
  year          = {2013},
  doi           = {10.1214/11-AOP710},
  eprint        = {1010.1294},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{FengWei2025,
  author        = {Feng, Renjie and Wei, Dongyi},
  title         = {Large gaps of {CUE} and {GUE}},
  journal       = {Ann. Probab.},
  volume        = {53},
  number        = {5},
  pages         = {1668--1702},
  year          = {2025},
  doi           = {10.1214/24-AOP1747},
  eprint        = {1807.02149},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{FengWei2021,
  author        = {Feng, Renjie and Wei, Dongyi},
  title         = {Small gaps of circular {$\beta$}-ensemble},
  journal       = {Ann. Probab.},
  volume        = {49},
  number        = {2},
  pages         = {997--1032},
  year          = {2021},
  doi           = {10.1214/20-AOP1468},
  eprint        = {1806.01555},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{FengTianWei2019,
  author        = {Feng, Renjie and Tian, Gang and Wei, Dongyi},
  title         = {Small gaps of {GOE}},
  journal       = {Geom. Funct. Anal.},
  volume        = {29},
  number        = {6},
  pages         = {1794--1827},
  year          = {2019},
  doi           = {10.1007/s00039-019-00520-5},
  eprint        = {1901.01567},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@misc{FengLiYao2024,
  author        = {Feng, Renjie and Li, Jiaming and Yao, Dong},
  title         = {Small gaps of {GSE}},
  howpublished  = {Preprint, arXiv:2409.03324},
  year          = {2024},
  eprint        = {2409.03324},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@misc{Charlier2026,
  author        = {Charlier, Christophe},
  title         = {Largest gaps between bulk eigenvalues of unitary-invariant random {H}ermitian matrices},
  howpublished  = {Preprint, arXiv:2602.07524},
  year          = {2026},
  eprint        = {2602.07524},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@phdthesis{Vinson2001,
  author        = {Vinson, Jade P.},
  title         = {Closest spacing of eigenvalues},
  school        = {Princeton University},
  year          = {2001},
  note          = {Posted 2011 as arXiv:1111.2743},
  eprint        = {1111.2743},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{Soshnikov2005,
  author        = {Soshnikov, Alexander},
  title         = {Statistics of extreme spacing in determinantal random point processes},
  journal       = {Mosc. Math. J.},
  volume        = {5},
  number        = {3},
  pages         = {705--719},
  year          = {2005},
  eprint        = {math/0506286},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{ValkoVirag2010,
  author        = {Valk{\'o}, Benedek and Vir{\'a}g, B{\'a}lint},
  title         = {Large gaps between random eigenvalues},
  journal       = {Ann. Probab.},
  volume        = {38},
  number        = {3},
  pages         = {1263--1279},
  year          = {2010},
  doi           = {10.1214/09-AOP508},
  eprint        = {0811.0007},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{ValkoVirag2009,
  author        = {Valk{\'o}, Benedek and Vir{\'a}g, B{\'a}lint},
  title         = {Continuum limits of random matrices and the {B}rownian carousel},
  journal       = {Invent. Math.},
  volume        = {177},
  number        = {3},
  pages         = {463--508},
  year          = {2009},
  doi           = {10.1007/s00222-009-0180-z},
  eprint        = {0712.2000},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{Bourgade2022,
  author        = {Bourgade, Paul},
  title         = {Extreme gaps between eigenvalues of {W}igner matrices},
  journal       = {J. Eur. Math. Soc. (JEMS)},
  volume        = {24},
  number        = {8},
  pages         = {2823--2873},
  year          = {2022},
  doi           = {10.4171/JEMS/1141},
  eprint        = {1812.10376},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{LandonLopattoMarcinek2020,
  author        = {Landon, Benjamin and Lopatto, Patrick and Marcinek, Jake},
  title         = {Comparison theorem for some extremal eigenvalue statistics},
  journal       = {Ann. Probab.},
  volume        = {48},
  number        = {6},
  pages         = {2894--2919},
  year          = {2020},
  doi           = {10.1214/20-AOP1439},
  eprint        = {1812.10022},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{FigalliGuionnet2016,
  author        = {Figalli, Alessio and Guionnet, Alice},
  title         = {Universality in several-matrix models via approximate transport maps},
  journal       = {Acta Math.},
  volume        = {217},
  number        = {1},
  pages         = {81--176},
  year          = {2016},
  doi           = {10.1007/s11511-016-0142-4},
  eprint        = {1407.2759},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{NguyenTaoVu2017,
  author        = {Nguyen, Hoi and Tao, Terence and Vu, Van},
  title         = {Random matrices: tail bounds for gaps between eigenvalues},
  journal       = {Probab. Theory Related Fields},
  volume        = {167},
  number        = {3-4},
  pages         = {777--816},
  year          = {2017},
  doi           = {10.1007/s00440-016-0693-5},
  eprint        = {1504.00396},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{Zhang2025,
  author        = {Zhang, Albert},
  title         = {Quantitative gap universality for {W}igner matrices},
  journal       = {Electron. J. Probab.},
  volume        = {31},
  pages         = {Paper No. 150},
  year          = {2026},
  doi           = {10.1214/26-EJP1601},
  eprint        = {2507.20442},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{ErdosYauYin2012,
  author        = {Erd{\H{o}}s, L{\'a}szl{\'o} and Yau, Horng-Tzer and Yin, Jun},
  title         = {Rigidity of eigenvalues of generalized {W}igner matrices},
  journal       = {Adv. Math.},
  volume        = {229},
  number        = {3},
  pages         = {1435--1515},
  year          = {2012},
  doi           = {10.1016/j.aim.2011.12.010},
  eprint        = {1007.4652},
  archivePrefix = {arXiv},
  primaryClass  = {math-ph}
}

@misc{LandonSosoe2022,
  author        = {Landon, Benjamin and Sosoe, Philippe},
  title         = {Almost-optimal bulk regularity conditions in the {CLT} for {W}igner matrices},
  howpublished  = {Preprint, arXiv:2204.03419},
  year          = {2022},
  eprint        = {2204.03419},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{LopattoMeeker2026,
  author        = {Lopatto, Patrick and Meeker, Matthew},
  title         = {Smallest gaps between eigenvalues of real {G}aussian matrices},
  journal       = {Bernoulli},
  volume        = {32},
  number        = {1},
  pages         = {325--349},
  year          = {2026},
  doi           = {10.3150/25-BEJ1860},
  eprint        = {2403.09521},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@misc{LopattoOtto2025,
  author        = {Lopatto, Patrick and Otto, Moritz},
  title         = {Maximum gap in complex {G}inibre matrices},
  howpublished  = {Preprint, arXiv:2501.04611},
  year          = {2025},
  eprint        = {2501.04611},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@misc{Moreillon2026,
  author        = {Moreillon, Philippe},
  title         = {Largest bulk gap of the complex {G}inibre ensemble},
  howpublished  = {Preprint, arXiv:2608.20101},
  year          = {2026},
  eprint        = {2608.20101},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@misc{FengMuirhead2026,
  author        = {Feng, Renjie and Muirhead, Stephen},
  title         = {Poisson approximation of the largest gaps between zeros of a stationary {G}aussian process},
  howpublished  = {Preprint, arXiv:2605.22146},
  year          = {2026},
  eprint        = {2605.22146},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{DesCloizeauxMehta1973,
  author        = {des Cloizeaux, J. and Mehta, M. L.},
  title         = {Asymptotic behavior of spacing distributions for the eigenvalues of random matrices},
  journal       = {J. Math. Phys.},
  volume        = {14},
  pages         = {1648--1650},
  year          = {1973},
  doi           = {10.1063/1.1666239}
}

@article{Dyson1976,
  author        = {Dyson, F. J.},
  title         = {Fredholm determinants and inverse scattering problems},
  journal       = {Comm. Math. Phys.},
  volume        = {47},
  pages         = {171--183},
  year          = {1976},
  doi           = {10.1007/BF01608375}
}

@article{Widom1994,
  author        = {Widom, H.},
  title         = {The asymptotics of a continuous analogue of orthogonal polynomials},
  journal       = {J. Approx. Theory},
  volume        = {77},
  number        = {1},
  pages         = {51--64},
  year          = {1994},
  doi           = {10.1006/jath.1994.1033}
}

@article{Krasovsky2004,
  author        = {Krasovsky, I. V.},
  title         = {Gap probability in the spectrum of random matrices and asymptotics of polynomials orthogonal on an arc of the unit circle},
  journal       = {Int. Math. Res. Not.},
  volume        = {2004},
  number        = {25},
  pages         = {1249--1272},
  year          = {2004},
  doi           = {10.1155/S1073792804140221},
  eprint        = {math/0401258},
  archivePrefix = {arXiv},
  primaryClass  = {math.CA}
}

@article{Ehrhardt2006,
  author        = {Ehrhardt, Torsten},
  title         = {{D}yson's constant in the asymptotics of the {F}redholm determinant of the sine kernel},
  journal       = {Comm. Math. Phys.},
  volume        = {262},
  number        = {2},
  pages         = {317--341},
  year          = {2006},
  doi           = {10.1007/s00220-005-1493-4},
  eprint        = {math/0401205},
  archivePrefix = {arXiv},
  primaryClass  = {math.FA}
}

@article{DeiftItsKrasovskyZhou2007,
  author        = {Deift, P. and Its, A. and Krasovsky, I. and Zhou, X.},
  title         = {The {W}idom--{D}yson constant for the gap probability in random matrix theory},
  journal       = {J. Comput. Appl. Math.},
  volume        = {202},
  number        = {1},
  pages         = {26--47},
  year          = {2007},
  doi           = {10.1016/j.cam.2005.12.040},
  eprint        = {math/0601535},
  archivePrefix = {arXiv},
  primaryClass  = {math.FA}
}

@article{Ehrhardt2007,
  author        = {Ehrhardt, Torsten},
  title         = {{D}yson's constants in the asymptotics of the determinants of {W}iener--{H}opf--{H}ankel operators with the sine kernel},
  journal       = {Comm. Math. Phys.},
  volume        = {272},
  number        = {3},
  pages         = {683--698},
  year          = {2007},
  doi           = {10.1007/s00220-007-0239-x},
  eprint        = {math/0605003},
  archivePrefix = {arXiv},
  primaryClass  = {math.FA}
}

@article{TracyWidom1996,
  author        = {Tracy, Craig A. and Widom, Harold},
  title         = {On orthogonal and symplectic matrix ensembles},
  journal       = {Comm. Math. Phys.},
  volume        = {177},
  number        = {3},
  pages         = {727--754},
  year          = {1996},
  doi           = {10.1007/BF02099545},
  eprint        = {solv-int/9509007},
  archivePrefix = {arXiv},
  primaryClass  = {solv-int}
}

@article{TracyWidom1998,
  author        = {Tracy, Craig A. and Widom, Harold},
  title         = {Correlation functions, cluster functions and spacing distributions for random matrices},
  journal       = {J. Stat. Phys.},
  volume        = {92},
  number        = {5-6},
  pages         = {809--835},
  year          = {1998},
  doi           = {10.1023/A:1023084324803},
  eprint        = {solv-int/9804004},
  archivePrefix = {arXiv},
  primaryClass  = {solv-int}
}

@article{Widom1999,
  author        = {Widom, Harold},
  title         = {On the relation between orthogonal, symplectic and unitary matrix ensembles},
  journal       = {J. Stat. Phys.},
  volume        = {94},
  number        = {3-4},
  pages         = {347--363},
  year          = {1999},
  doi           = {10.1023/A:1004536018336},
  eprint        = {solv-int/9804005},
  archivePrefix = {arXiv},
  primaryClass  = {solv-int}
}

@article{AdlerForresterNagaoVanMoerbeke2000,
  author        = {Adler, M. and Forrester, P. J. and Nagao, T. and van Moerbeke, P.},
  title         = {Classical skew orthogonal polynomials and random matrices},
  journal       = {J. Stat. Phys.},
  volume        = {99},
  number        = {1-2},
  pages         = {141--170},
  year          = {2000},
  doi           = {10.1023/A:1018644606835},
  eprint        = {solv-int/9907001},
  archivePrefix = {arXiv},
  primaryClass  = {solv-int}
}

@book{Forrester2010,
  author        = {Forrester, Peter J.},
  title         = {Log-gases and random matrices},
  series        = {London Mathematical Society Monographs Series},
  volume        = {34},
  publisher     = {Princeton University Press},
  address       = {Princeton, NJ},
  year          = {2010}
}

@book{Mehta2004,
  author        = {Mehta, M. L.},
  title         = {Random matrices},
  edition       = {Third},
  series        = {Pure and Applied Mathematics (Amsterdam)},
  volume        = {142},
  publisher     = {Elsevier/Academic Press},
  address       = {Amsterdam},
  year          = {2004}
}

@book{Szego1975,
  author        = {Szeg{\H{o}}, G.},
  title         = {Orthogonal polynomials},
  edition       = {Fourth},
  series        = {American Mathematical Society Colloquium Publications},
  volume        = {XXIII},
  publisher     = {American Mathematical Society},
  address       = {Providence, RI},
  year          = {1975}
}

@article{PlancherelRotach1929,
  author        = {Plancherel, M. and Rotach, W.},
  title         = {Sur les valeurs asymptotiques des polynomes d'{H}ermite},
  journal       = {Comment. Math. Helv.},
  volume        = {1},
  number        = {1},
  pages         = {227--254},
  year          = {1929},
  doi           = {10.1007/BF01208365}
}

@article{DeiftGioev2007a,
  author        = {Deift, Percy and Gioev, Dimitri},
  title         = {Universality at the edge of the spectrum for unitary, orthogonal and symplectic ensembles of random matrices},
  journal       = {Comm. Pure Appl. Math.},
  volume        = {60},
  number        = {6},
  pages         = {867--910},
  year          = {2007},
  doi           = {10.1002/cpa.20164},
  eprint        = {math-ph/0507023},
  archivePrefix = {arXiv},
  primaryClass  = {math-ph}
}

@article{DeiftGioev2007b,
  author        = {Deift, Percy and Gioev, Dimitri},
  title         = {Universality in random matrix theory for orthogonal and symplectic ensembles},
  journal       = {Int. Math. Res. Pap. IMRP},
  volume        = {2007},
  pages         = {Art. ID rpm004, 116 pp.},
  year          = {2007},
  doi           = {10.1093/imrp/rpm004},
  eprint        = {math-ph/0411075},
  archivePrefix = {arXiv},
  primaryClass  = {math-ph}
}

@book{DeiftGioev2009,
  author        = {Deift, Percy and Gioev, Dimitri},
  title         = {Random matrix theory: invariant ensembles and universality},
  series        = {Courant Lecture Notes in Mathematics},
  volume        = {18},
  publisher     = {Courant Institute of Mathematical Sciences, New York; American Mathematical Society, Providence, RI},
  year          = {2009}
}

@article{Nazarov1993,
  author        = {Nazarov, F. L.},
  title         = {Local estimates for exponential polynomials and their applications to inequalities of the uncertainty principle type},
  journal       = {Algebra i Analiz},
  volume        = {5},
  number        = {4},
  pages         = {3--66},
  year          = {1993},
  note          = {In Russian; English translation in St. Petersburg Math. J. 5 (1994), no. 4, 663--717}
}

@article{Jaming2007,
  author        = {Jaming, Philippe},
  title         = {{N}azarov's uncertainty principles in higher dimension},
  journal       = {J. Approx. Theory},
  volume        = {149},
  number        = {1},
  pages         = {30--41},
  year          = {2007},
  doi           = {10.1016/j.jat.2007.04.005},
  eprint        = {math/0612367},
  archivePrefix = {arXiv},
  primaryClass  = {math.CA}
}

@book{AndersonGuionnetZeitouni2010,
  author        = {Anderson, Greg W. and Guionnet, Alice and Zeitouni, Ofer},
  title         = {An introduction to random matrices},
  series        = {Cambridge Studies in Advanced Mathematics},
  volume        = {118},
  publisher     = {Cambridge University Press},
  address       = {Cambridge},
  year          = {2010},
  doi           = {10.1017/CBO9780511801334}
}

@book{Simon2005,
  author        = {Simon, Barry},
  title         = {Trace ideals and their applications},
  edition       = {Second},
  series        = {Mathematical Surveys and Monographs},
  volume        = {120},
  publisher     = {American Mathematical Society},
  address       = {Providence, RI},
  year          = {2005}
}

@article{deBruijn1955,
  author        = {de Bruijn, N. G.},
  title         = {On some multiple integrals involving determinants},
  journal       = {J. Indian Math. Soc. (N.S.)},
  volume        = {19},
  pages         = {133--151},
  year          = {1955}
}

@article{BaikRains2001,
  author        = {Baik, Jinho and Rains, Eric M.},
  title         = {Algebraic aspects of increasing subsequences},
  journal       = {Duke Math. J.},
  volume        = {109},
  number        = {1},
  pages         = {1--65},
  year          = {2001},
  doi           = {10.1215/S0012-7094-01-10911-3},
  eprint        = {math/9905083},
  archivePrefix = {arXiv},
  primaryClass  = {math.CO}
}

@article{Sinclair2009,
  author        = {Sinclair, Christopher D.},
  title         = {Correlation functions for {$\beta = 1$} ensembles of matrices of odd size},
  journal       = {J. Stat. Phys.},
  volume        = {136},
  number        = {1},
  pages         = {17--33},
  year          = {2009},
  doi           = {10.1007/s10955-009-9771-8},
  eprint        = {0811.1276},
  archivePrefix = {arXiv},
  primaryClass  = {math-ph}
}

@book{Kallenberg1983,
  author        = {Kallenberg, Olav},
  title         = {Random measures},
  edition       = {Third},
  publisher     = {Akademie-Verlag},
  address       = {Berlin},
  year          = {1983}
}

@article{ErdosYau2015,
  author        = {Erd{\H{o}}s, L{\'a}szl{\'o} and Yau, Horng-Tzer},
  title         = {Gap universality of generalized {W}igner and $\beta$-ensembles},
  journal       = {J. Eur. Math. Soc. (JEMS)},
  volume        = {17},
  number        = {8},
  pages         = {1927--2036},
  year          = {2015},
  doi           = {10.4171/JEMS/548},
  eprint        = {1211.3786},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{LopattoLuh2021,
  author        = {Lopatto, Patrick and Luh, Kyle},
  title         = {Tail bounds for gaps between eigenvalues of sparse random matrices},
  journal       = {Electron. J. Probab.},
  volume        = {26},
  pages         = {Paper No. 130},
  year          = {2021},
  doi           = {10.1214/21-EJP669},
  eprint        = {1901.05948},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{ForresterMays2009,
  author        = {Forrester, Peter J. and Mays, Anthony},
  title         = {A method to calculate correlation functions for $\beta = 1$ random matrices of odd size},
  journal       = {J. Stat. Phys.},
  volume        = {134},
  number        = {3},
  pages         = {443--462},
  year          = {2009},
  doi           = {10.1007/s10955-009-9684-6},
  eprint        = {0809.5116},
  archivePrefix = {arXiv},
  primaryClass  = {math-ph}
}

@article{FengGotzeYao2024,
  author        = {Feng, Renjie and G{\"o}tze, Friedrich and Yao, Dong},
  title         = {Smallest gaps between zeros of stationary {G}aussian processes},
  journal       = {J. Funct. Anal.},
  volume        = {287},
  number        = {4},
  pages         = {Paper No. 110493},
  year          = {2024},
  doi           = {10.1016/j.jfa.2024.110493},
  eprint        = {2607.19660},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{FengYao2026,
  author        = {Feng, Renjie and Yao, Dong},
  title         = {Smallest distances between zeros of {G}aussian analytic functions},
  journal       = {Adv. Math.},
  volume        = {496},
  pages         = {Paper No. 110999},
  year          = {2026},
  doi           = {10.1016/j.aim.2026.110999},
  eprint        = {2604.26316},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@misc{ShiJiang2012,
  author        = {Shi, Dai and Jiang, Yunjiang},
  title         = {Smallest gaps between eigenvalues of random matrices with complex {G}inibre, {W}ishart and universal unitary ensembles},
  howpublished  = {Preprint, arXiv:1207.4240},
  year          = {2012},
  eprint        = {1207.4240},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}

@article{Dyson1962,
  author        = {Dyson, Freeman J.},
  title         = {Statistical theory of the energy levels of complex systems. {I}},
  journal       = {J. Math. Phys.},
  volume        = {3},
  pages         = {140--156},
  year          = {1962},
  doi           = {10.1063/1.1703773}
}

@article{Soshnikov2000,
  author        = {Soshnikov, Alexander},
  title         = {Determinantal random point fields},
  journal       = {Russian Math. Surveys},
  volume        = {55},
  number        = {5},
  pages         = {923--975},
  year          = {2000},
  doi           = {10.1070/rm2000v055n05ABEH000321},
  eprint        = {math/0002099},
  archivePrefix = {arXiv},
  primaryClass  = {math.PR}
}
\end{document}